\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{lmodern,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{qink}{RGB}{28,39,54}
\definecolor{qaccent}{RGB}{22,73,124}
\definecolor{qguide}{RGB}{78,87,95}
\tikzset{
  qdiagram/.style={font=\small,text=qink,line cap=round,line join=round},
  qvertex/.style={circle,draw=qink,fill=white,line width=.6pt,inner sep=1pt,minimum size=5.8mm},
  qroot/.style={qvertex,minimum size=7.1mm,inner sep=.8pt},
  qoffset/.style={rounded corners=2.7pt,draw=qink,fill=white,line width=.6pt,minimum height=6mm,inner xsep=4pt},
  qarrow/.style={draw=qink,line width=.67pt,-{Stealth[length=5.0pt,width=4.3pt]},shorten >=1pt,shorten <=1pt},
  qblue/.style={qarrow,draw=qaccent,line width=.95pt},
  qdash/.style={qblue,dash pattern=on 3pt off 2pt},
  qtag/.style={font=\small,inner sep=1.3pt,fill=white,text=qink},
  qtitle/.style={font=\small,inner sep=1pt},
  qaxis/.style={draw=qguide,line width=.45pt,-{Stealth[length=4pt,width=3pt]}}
}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=true]{caption}

\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Equivariant Shuffles and Defining Relations for Critical Cohomological Hall Algebras in Quiver Models of Local del Pezzo Surfaces},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{prop}{Proposition}[section]
\newtheorem{mainthm}[prop]{Theorem}

\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[prop]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\newcommand{\sph}{\mathcal S}
\newcommand{\PP}{\mathbb P}
\newcommand{\rr}{\mathbf r}
\newcommand{\dd}{\mathbf d}
\newcommand{\aaV}{\mathbf a}
\newcommand{\bbV}{\mathbf b}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cT}{\mathcal E}
\newcommand{\sh}{\star_w}
\newcommand{\zst}{Z^\circ}
\newcommand{\diff}{\mathrm d}
\newcommand{\eK}{\kappa}
\newcommand{\fr}{\operatorname{Frac}}
\newcommand{\evec}{\mathbf e}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coh}{\operatorname{Coh}}
\newcommand{\Weyl}{\mathfrak S}

\newcommand{\minus}{\smallsetminus}
\newcommand{\oo}{\mathcal O}
\newcommand{\degp}{\deg_{\rm pol}}

\newcommand{\Zpt}{Z_{\mathrm{pt}}}
\newcommand{\Rel}{\mathcal R}
\newcommand{\cG}{\mathcal G}

\newcommand{\Wh}{\mathcal W}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\ideal}{\mathfrak a}
\newcommand{\FF}{\mathbb F}
\newcommand{\dP}{\mathrm{dP}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\Rc}{\overline R}
\newcommand{\Jc}{\overline J}
\newcommand{\Sc}{\overline{\mathcal S}}
\newcommand{\ordS}{\sph^{\mathrm{ord}}}
\newcommand{\Uell}{U_{\ell}}
\newcommand{\av}{\mathsf a}
\newcommand{\fb}{\mathfrak f}
\title{Equivariant Shuffles and Defining Relations\\
for Critical Cohomological Hall Algebras\\
in Quiver Models of Local del Pezzo Surfaces}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle
\vspace{-22pt}
\begin{abstract}
Let a torus act diagonally on a quiver associated with a directed tilting bundle $\mathcal E$ on a del Pezzo surface $S$. Assume that the action preserves the potential and that $\Ext^j_S(\mathcal E,\mathcal E\otimes K_S^{-1})=0$ for $j>0$. We embed the critical cohomological Hall algebra in a polynomial shuffle algebra, compute the exact parameter annihilator of the quotient by vertex products, and give two presentations by generators and relations. Transverse Taylor coefficients characterize the image. For five toric quivers, vanishing along the faces of the potential suffices when the two periods of the weights are rationally independent. At arbitrary weights we recover the missing derivatives by perturbing the face equations. In surface degrees one through five every diagonal scaling preserving the potential comes from the vertices. For five initial three-block quivers we recover the point class modulo vertex products, up to scalar, from a single linear form. Exact rank computations then give differential tests in all dimensions using only arrow multiplicities, ranks and weights.
\end{abstract}

\section{The problem and the main results}\label{sec:intro}

Let $S$ be a del Pezzo surface. The quivers with potential considered here come from tilting bundles on $S$ and describe the local surface $\operatorname{Tot}(K_S)$, the total space of its canonical line bundle. In the absence of an auxiliary torus, the shuffle embedding of~\cite[Theorems~1.1 and~1.2]{X} has two kinds of generators. Classes supported at individual vertices give the spherical subalgebra. A family of representations parametrized by the points of $S$ supplies the remaining generators. We ask how an action on the arrows changes the need for the second family, how to recognize a polynomial in the image, and how to recover all relations among the generators.

The first question already depends on the weights for $S=\PP^2$. Its quiver has three arrows on each edge of the cycle $1\to2\to3\to1$. Let $\C^\times$ act with weights $(1,1,-2)$ on each triple, and write $z$ for the first Chern class of the standard character. In dimension $(m,m,m)$, $m\ge1$, multiplication by $z^{3m}$ carries every class into the spherical subalgebra, and no smaller power works. With weights $(1,-1,0)$ no power works. Both actions preserve the potential. The difference comes from the characters of the canonical line at the fixed points.

Theorems~\ref{thm:shuffle}--\ref{thm:power} construct the comparison and determine the exact obstruction over the polynomial parameter ring. Theorem~\ref{thm:jets} replaces membership in the image by a finite collection of linear conditions on Taylor coefficients. Theorem~\ref{thm:present} gives defining relations. These two questions are related by specialization, but the spherical subalgebra requires care. As~\eqref{eq:examplelift} shows, even a relation involving only vertices at zero parameters may require a point generator in every equivariant lift.

For a toric example one can ask a more concrete question. Each monomial of the potential gives a cycle. Choose one root at each vertex of the cycle and set each successive difference equal to the negative of the corresponding arrow weight. Does vanishing on these configurations suffice? Theorem~\ref{thm:ordinary} gives an affirmative answer for the five initial toric quivers when the two periods of the weights are rationally independent. Theorem~\ref{thm:collision} treats specializations to arbitrary domains by extracting derivatives from the same configurations. In Example~\ref{ex:counter} two faces impose a derivative together although each test on a proper block requires only values.

For a non-toric del Pezzo surface every allowed arrow weighting can be removed by a change of variables. Consequently a perturbation preserving the potential cannot separate coincident triangles. It also reduces the problem to finding the ordinary point class. In five initial presentations we recover its line by multiplying by one linear form and testing whether the product is spherical. Theorems~\ref{th:rigid}--\ref{th:jets} explain why this suffices to determine the full image from the arrows and ranks.

\subsection{The surface and the arrow action}

We work over $\C$ and use rational cohomology. Write $\N=\Z_{\ge0}$.
Let $S$ be a smooth connected projective surface with ample anticanonical bundle $K_S^{-1}$, where $K_S=\bigwedge^2\Omega^1_S$. Fix a basic directed tilting bundle $\cT=\bigoplus_{i\in I}\cT_i$ on $S$. Thus $I=\{1,\dots,n\}$, $n\ge2$, the summands are pairwise nonisomorphic indecomposable bundles, the Gabriel quiver of $B=\End_S(\cT)^{\rm op}$ is acyclic, and the first two conditions below hold. The third condition is an additional vanishing hypothesis.
\begin{equation}\label{eq:surface}
 \begin{gathered}
 \operatorname{thick}(\cT)=D^b(\coh S),\qquad
 \Ext^j_S(\cT,\cT)=0\quad(j>0),\\
 \Ext^j_S(\cT,\cT\otimes K_S^{-1})=0\quad(j>0).
 \end{gathered}
\end{equation}
Here $\operatorname{thick}(\cT)$ is the smallest full triangulated subcategory containing $\cT$ and closed under direct summands. Put $r_i=\rk\cT_i$ and $\rr=(r_i)_{i\in I}$.

We recall the presentation in~\cite[\S1.1]{X}. Write $e_i$ for the idempotent of $B$ attached to $\cT_i$ and $Q'$ for its Gabriel quiver. An arrow $\alpha:i\to j$ has source $s(\alpha)=i$ and target $t(\alpha)=j$. Choose the arrows from $i$ to $j$ as lifts of a basis of $e_j(\operatorname{rad}B/(\operatorname{rad}B)^2)e_i$, where $\operatorname{rad}B$ is the Jacobson radical. Compose paths from right to left. For the arrow ideal $\mathfrak m\subset\C Q'$ put
\[
 \mathfrak a=\ker(\C Q'\twoheadrightarrow B)\subseteq\mathfrak m^2 .
\]
Choose generators $R_c$ of $\mathfrak a$ with fixed endpoints whose images form a basis of $\mathfrak a/(\mathfrak m\mathfrak a+\mathfrak a\mathfrak m)$. For each relation from $j$ to $i$ adjoin an arrow $c:i\to j$. Let $Q$ be the resulting quiver, $Q_1$ its set of arrows and $C_0=Q_1\setminus Q'_1$. The potential is the cyclic class
\[
 W=\sum_{c\in C_0} cR_c\ \in\ \C Q/[\C Q,\C Q].
\]
Here the denominator is the vector space of commutators. For a cycle $p=\alpha_l\cdots\alpha_1$ let $m_\alpha(p)=\#\{k:\alpha_k=\alpha\}$ and extend
\[
 \partial_c p=\sum_{\substack{1\le k\le l\\\alpha_k=c}}
 \alpha_{k-1}\cdots\alpha_1\alpha_l\cdots\alpha_{k+1}
\]
linearly. Empty subpaths are identities. A cut $C\subset Q_1$ satisfies $\sum_{c\in C}m_c(p)=1$ for each cyclic monomial $p$ with nonzero coefficient in $W$. In particular $C_0$ is a cut. For any chosen cut write $R_c=\partial_cW$ for $c\in C$. All cycles of $W$ have length at least three. As $Q'$ is acyclic and the relations are paths of length at least two or sums of such paths, $Q$ has no loops.

Let $T=(\C^\times)^{s_T}$ with $s_T=\dim T\in\N$ act on the arrows by characters $\chi_\alpha\in X^*(T)=\Hom_{\rm alg.grp}(T,\C^\times)$. With $BT$ the classifying space of $T$, put
\begin{equation}\label{eq:weights}
 \begin{gathered}
 A=H^*(BT)=\Sym_\Q(X^*(T)\otimes_\Z\Q),\qquad
 A_j=H^{2j}(BT),\qquad w_\alpha=c_1(\chi_\alpha)\in A_1,\\
 \sum_{\alpha\in Q_1}m_\alpha(p)w_\alpha=0
 \qquad\text{for each cyclic monomial $p$ of $W$}.
 \end{gathered}
\end{equation}
The last condition is our hypothesis on the action. We use the weights of arrow values, so that $W$ is invariant and $R_c$ has weight $-w_c$. We require neither faithfulness nor genericity. Put $A_+=\bigoplus_{j>0}A_j$ and $V^0=V\otimes_A(A/A_+)$ for an $A$-module $V$. Unless marked otherwise, tensor products of $A$-modules are over $A$.

\subsection{Hall groups and shuffles}

For $\dd=(d_i)_{i\in I}\in\N^I$ write $|\dd|=\sum_i d_i$ and $V_i=\C^{d_i}$. Put $G_{\dd}=\prod_i\GL(V_i)$ and $\cG_{\dd}=G_{\dd}\times T$. We use all representations, without a nilpotence condition. In dimension $\dd$ the space of representations, action and trace function are
\[
 \begin{gathered}
 Y_{\dd}=\bigoplus_{\alpha:i\to j}\Hom(V_i,V_j),\qquad
 ((g,\tau)y)_\alpha=\chi_\alpha(\tau)g_j y_\alpha g_i^{-1},\\
 f_{\dd}:Y_{\dd}\longrightarrow\C,\qquad
 f_{\dd}(y)=\Tr W(y).
 \end{gathered}
\]
The sum runs over $Q_1$, including parallel arrows separately. A path acts by the ordered product of the corresponding matrices. For a cut $C$ write
\begin{equation}\label{eq:cut}
 \begin{aligned}
 F_{\dd}&=\bigoplus_{c:i\to j,\ c\in C}\Hom(V_i,V_j),&
 X_{\dd}&=\bigoplus_{\alpha:i\to j,\ \alpha\notin C}\Hom(V_i,V_j),\\
 \Rel_{\dd}: X_{\dd}&\longrightarrow F_{\dd}^{\vee},&
 x&\longmapsto (R_c(x))_{c\in C},\\
 Z_{\dd}&=\Rel_{\dd}^{-1}(0),&
 f_{\dd}(x,z)&=\sum_{c\in C}\Tr(z_cR_c(x)).
 \end{aligned}
\end{equation}
Here $Y_{\dd}=X_{\dd}\oplus F_{\dd}$ and the trace pairing identifies $\Hom(V_i,V_j)^\vee$ with $\Hom(V_j,V_i)$. We take the scheme-theoretic zero fiber in~\eqref{eq:cut} and use the underlying analytic spaces for constructible sheaves. The weights in~\eqref{eq:weights} make $\Rel_{\dd}$ equivariant.

\paragraph{Shifts and coefficients.}
For an invariant function $f:Y\to\C$, write $i:f^{-1}(0)\hookrightarrow Y$. We use shifted vanishing cycles $\phi_f$ with the triangle
\[
 \phi_f\longrightarrow i_*\Q_{f^{-1}(0)}
 \longrightarrow i_*\psi_f\Q_Y\longrightarrow\phi_f[1],
 \qquad \phi_0=\Q_Y ,
\]
where $\psi_f$ denotes nearby cycles. Our $\phi_f$ is $\varphi_f$ in~\cite[(1.1)]{X}. For a complex algebraic group $G$ and a $G$-space $Z$, we write $H^*_G(Z)=H^*([Z/G],\Q)$. For a constructible complex $\mathcal L$ on $[Z/G]$ our conventions are
\[
 H^k_{c,G}(Z,\mathcal L)=H_c^k([Z/G],\mathcal L),\qquad
 H_j^{\BM,G}(Z)=H^{j-2\dim G}_{c,G}(Z,\Q)^\vee .
\]
The dual is taken separately in each degree. We use complex Thom orientations and omit Tate twists and virtual shifts. Define the critical cohomological Hall algebra (CoHA) as a dimension-graded space by
\begin{equation}\label{eq:hall}
 \HH=\bigoplus_{\dd\in\N^I}\HH_{\dd},\qquad
 \HH_{\dd}=\bigoplus_{k\in\Z}H^k_{c,\cG_{\dd}}(Y_{\dd},\phi_{f_{\dd}})^\vee .
\end{equation}
We will prove that forgetting $T$ amounts to reduction modulo $A_+$.

Let $x_{iu}$ be the universal Chern roots of the standard representation at $i$ and put
\[
 \Omega_{\dd}=\{(i,u): i\in I,\ 1\le u\le d_i\},\quad
 \Weyl_{\dd}=\prod_{i\in I}\Weyl_{d_i},\quad
 R_{\dd}=H^*(B\cG_{\dd})=A[x_{iu}:(i,u)\in\Omega_{\dd}]^{\Weyl_{\dd}} .
\]
Permutations act within each vertex, also called a color. Classes of $R_{\dd}$ act by cap product via the map to $B\cG_{\dd}$. Set $g_{\dd}=\dim\cG_{\dd}$ and $c_{\dd}=\dim F_{\dd}$. With $i_{\dd}:Z_{\dd}\hookrightarrow X_{\dd}$, dimensional reduction and the inverse Thom map give the comparison
\begin{equation}\label{eq:comparison}
 \begin{aligned}
 H^k_{c,\cG_{\dd}}(Y_{\dd},\phi_{f_{\dd}})^\vee
 &\xrightarrow[\sim]{\operatorname{red}_C}H_j^{\BM,\cG_{\dd}}(Z_{\dd})
 \xrightarrow{(i_{\dd})_*}H_j^{\BM,\cG_{\dd}}(X_{\dd})
 \simeq H^{2\dim X_{\dd}-j}(B\cG_{\dd}),\\
 j&=k+2g_{\dd}-2c_{\dd},\qquad
 \degp=\dim X_{\dd}-j/2=\dim Y_{\dd}-g_{\dd}-k/2 .
 \end{aligned}
\end{equation}
The last identification inverts cap product with $[X_{\dd}]$. Write $\lambda_{\dd}:\HH_{\dd}\to R_{\dd}$ for the composite over all $k$. The construction of $\operatorname{red}_C$ is given in Section~\ref{sec:shuffle}. The component degree in~\eqref{eq:comparison} assigns degree one to each Chern root and each character class.

\paragraph{Order and product.}
Put $\mathfrak M_{\dd}=[Y_{\dd}/\cG_{\dd}]$. For $\aaV+\bbV=\dd$, let $\mathfrak E_{\aaV,\bbV}$ classify sequences $0\to U\to V\to V/U\to0$ of representations with $\dim U=\aaV$, $\dim(V/U)=\bbV$, modulo change of basis and a common $T$. We take the subobject first, with no sign twist. The correspondence and product are
\begin{equation}\label{eq:correspondence}
 \begin{gathered}
 \mathfrak M_{\aaV}\times_{BT}\mathfrak M_{\bbV}
 \xleftarrow{\ p\ }\mathfrak E_{\aaV,\bbV}\xrightarrow{\ \pi\ }\mathfrak M_{\dd},
 \qquad p(U\subset V)=(U,V/U),\qquad \pi(U\subset V)=V,\\
 *:\HH_{\aaV}\otimes_A\HH_{\bbV}\longrightarrow\HH_{\dd},
 \qquad u*v=\pi_*p^*(u\boxtimes_{BT}v).
 \end{gathered}
\end{equation}
Here the relative exterior product includes the Thom--Sebastiani identification. The smooth pullback and proper pushforward with potentials are recalled in Section~\ref{sec:shuffle}. The unit is $1\in\HH_0=A$.

For $p_1\in R_{\aaV}$ and $p_2\in R_{\bbV}$ sum once over all decompositions
$\{x_{iu}:1\le u\le d_i\}=X_i\sqcup Y_i$ with $|X_i|=a_i$ and $|Y_i|=b_i$ at every $i$. Define
\begin{equation}\label{eq:shuffle}
 p_1\sh p_2=\sum_{X,Y}p_1(X)p_2(Y)
 \frac{\displaystyle\prod_{\alpha:i\to j}\prod_{x\in X_i,\,y\in Y_j}(y-x+w_\alpha)}
 {\displaystyle\prod_i\prod_{x\in X_i,\,y\in Y_i}(y-x)}\in R_{\dd}.
\end{equation}
After multiplying by $\prod_i\prod_{1\le u<v\le d_i}(x_{iv}-x_{iu})$ the sum is polynomial and alternating at each vertex, hence divisible by that product. Both parenthesizations of a triple product use the same ordered partitions and the same factors from earlier to later blocks. Thus $\sh$ is associative. For nonzero products of homogeneous inputs,
\begin{equation}\label{eq:degree}
 \degp(p_1\sh p_2)=\degp p_1+\degp p_2-\chi_Q(\aaV,\bbV),\qquad
 \chi_Q(\aaV,\bbV)=\sum_i a_i b_i-\sum_{\alpha:i\to j}a_i b_j .
\end{equation}

\subsection{The point polynomial}

Order the vertices so that~$Q'$ ascends. In the notation of~\cite[\S1.1]{X}, $T_i=\cT_i$ and $E_i=\cT_i^\vee$. A rotation moves the last vertex~$i$ to the front. It replaces $E_i$ by $E_i\otimes K_S$, hence $\cT_i$ by $\cT_i\otimes K_S^{-1}$. The descending arrows form the new cut. By~\cite[Lemmas~2.3--2.4, Proposition~3.1 and Theorem~5.1]{X}, one can choose such a rotated presentation in which all point modules~$P_p=\Hom_S(\cT,k(p))$ are stable, where~$k(p)$ is the skyscraper sheaf at~$p\in S$. Precomposition makes~$P_p$ a left module over the rotated algebra, with vertex spaces~$\cT_i^\vee|_p$. Use~$B,Q',\cT,C$ for this presentation from now on. The quiver with potential and~$\rr$ stay fixed. Choose a real linear form~$\theta$ on~$\mathbb R^I$ with
\begin{equation*}
 \ker\theta\cap\Z^I=\Z\rr,\qquad
 \theta(\dim N)<0\quad(0\ne N\subsetneq P_p,\ p\in S)\,.
\end{equation*}
The strict inequalities involve only finitely many subdimensions. In the hyperplane of forms vanishing on~$\rr$, perturb a stabilizing form to avoid the countably many proper hyperplanes from integral vectors outside~$\Q\rr$. This gives the stated kernel since~$\rr$ is primitive~\cite[(3.6) and the following paragraph]{X}. For $x\in X_{\rr}$ let $V(x)$ be the representation of the noncut quiver defined by $x$. The stable open and its equation locus are
\[
 U=\{x\in X_{\rr}:\theta(\dim N)<0\ \text{for all }0\ne N\subsetneq V(x)\},
 \qquad \zst=U\cap Z_{\rr}.
\]
Here $N$ ranges over subrepresentations. The scheme $\zst$ consists of the point modules in all bases by~\cite[Proposition~3.2]{X}. Arrow scaling preserves submodules and the equations of~$Z_{\rr}$. Hence the reduced closure~$\Zpt=(\overline{\zst})_{\rm red}$ is invariant and defines
\begin{equation}\label{eq:point}
 q=(\Zpt\hookrightarrow X_{\rr})_*[\Zpt]_{G_{\rr}\times T}\in R_{\rr},\qquad
 c=c_{\rr},\qquad \degp q=c-1\,.
\end{equation}
Write $q^0$ for the image of $q$ in $R_{\rr}^0$. The degree is the codimension computed in~\cite[proof of Proposition~5.3]{X}. Write $\evec_i=(\delta_{ij})_{j\in I}$ for the unit dimension at $i$, with $\delta_{ij}$ the Kronecker delta. Since there are no loops, $\HH_{\evec_i}=A[x_{i1}]$. Define the spherical subalgebra by
\[
 \sph=\langle\HH_{\evec_i}:i\in I\rangle_*\subseteq\HH ,
\]
where the brackets denote unital $A$-algebra generation. A vertex word is a Hall product of elements of these spaces. Thus $\sph_{\dd}=\sph\cap\HH_{\dd}$ is the $A$-linear span of vertex words of dimension $\dd$, including the empty word in dimension zero. Call~$\HH$ spherical if~$\sph=\HH$.

\begin{mainthm}[Polynomial realization]\label{thm:shuffle}
For the surface and presentation above, assume~\eqref{eq:surface} and~\eqref{eq:weights}. The maps~$\lambda_{\dd}$ are cut independent and give an injective dimension-graded~$A$-algebra map
\begin{equation}\label{eq:image}
 \lambda:\HH\hookrightarrow\Big(\bigoplus_{\dd}R_{\dd},\sh\Big),\qquad
 \im\lambda=\big\langle R_{\evec_i}\ (i\in I),\ R_{\rr}q\big\rangle_{\sh}\,.
\end{equation}
The brackets generate a unital~$A$-subalgebra and $R_{\rr}q=\{pq:p\in R_{\rr}\}$ uses ordinary polynomial multiplication. In every dimension~$\lambda_{\dd}$ is~$R_{\dd}$-linear, preserves component degree and has free source and cokernel over~$A$. In particular the inclusion splits over~$A$ and remains injective after any change of coefficients~$A\to A'$ to a commutative algebra.
\end{mainthm}
The proof in Section~\ref{sec:shuffle} uses the zero-parameter theorem to lift a basis of the image and a complementary basis at the same time.
\subsection{The obstruction to spherical generation}

The action of~$T$ on~$\zst$ induces one on the space~$S$ of point modules by~\cite[Proposition~3.2]{X}. For $p\in S$ and $\tau\in T$ the point $\tau p$ is defined by $P_{\tau p}\simeq\tau P_p$, where $(\tau P_p)_\alpha=\chi_\alpha(\tau)(P_p)_\alpha$. We give $K_S$ its cotangent linearization, namely $\bigwedge^2((\diff\tau_p)^{-1})^*:K_S|_p\to K_S|_{\tau p}$, using the inverse of the tangent map at $p$. Write
\begin{equation*}
 M=H_T^*(S),\qquad \eK=c_1^T(K_S)\in M,\qquad
 \Delta=\det_A(m_\eK:M\to M),\qquad m_\eK(v)=\eK v\,.
\end{equation*}
Here~$M$ is finite free over~$A$ by evenness (Section~\ref{sec:rank}), with~$H_T^{2j}(S)$ in polynomial degree~$j$. Let~$t$ be a variable of polynomial degree one. For each~$\dd\ne0$ define the module of indecomposables
\begin{equation*}
 P_{\dd}=\HH_{\dd}\Big/\sum_{\substack{\aaV+\bbV=\dd\\\aaV,\bbV\ne0}}
 \HH_{\aaV}*\HH_{\bbV}\,.
\end{equation*}
Products in the sum denote $A$-linear spans. Use $V\langle l\rangle_j=V_{j-l}$ for graded shifts. Put
\[
 S^T=\{p\in S:\tau p=p\text{ for all }\tau\in T\}.
\]
For $F$ in the set $\pi_0(S^T)$ of connected components and $p\in F$, set
\[
 \lambda_F=c_1^T(K_S|_p)\in A_1,\qquad
 h(F)=\sum_{j=0}^{2\dim F}\dim_\Q H^j(F).
\]
The character of a linearized line is locally constant on the fixed locus, so $\lambda_F$ is independent of $p$.

\begin{mainthm}[Rank quotient and fibers]\label{thm:rank}
Under the assumptions of Theorem~\ref{thm:shuffle}, the only possible nonzero indecomposables are the vertex spaces~$P_{\evec_i}=A[x_{i1}]$ and
\begin{equation}\label{eq:rank}
 P_{\rr}=\HH_{\rr}/\sph_{\rr}
 \ \simeq\ (M/\eK M)[t]\langle c-1\rangle\,.
\end{equation}
This is an isomorphism of graded~$A$-modules. The point class with polynomial~$q$ corresponds to~$1$. Moreover
\begin{equation}\label{eq:fixed}
 \Delta=\prod_{F\in\pi_0(S^T)}\lambda_F^{h(F)}\,.
\end{equation}
For every homomorphism~$A\to K$ to a field, the algebra~$\HH\otimes_A K$ is generated by its vertex spaces if and only if the image of~$\Delta$ in~$K$ is nonzero.
\end{mainthm}
The proof in Section~\ref{sec:rank} identifies the line that controls restriction to simple modules. For an isolated fixed point with tangent weights~$\alpha,\beta$, its factor in~\eqref{eq:fixed} is~$-\alpha-\beta$. A zero sum at even one such point prevents spherical generation over the fraction field.

The determinant decides where vertex generation fails. To measure how many parameter factors are actually required, write~$\Ann_A V=\{a\in A:aV=0\}$ for the annihilator of an~$A$-module~$V$. We take quotients by the vertex subalgebra as modules, without forming the two-sided ideal it generates.

\begin{mainthm}[Exact annihilator]\label{thm:power}
Under the hypotheses of Theorem~\ref{thm:shuffle}, let~$b$ generate the ideal~$\Ann_A(M/\eK M)$, which is principal. For every dimension vector~$\dd$, put~$k(\dd)=\min_{i\in I}\lfloor d_i/r_i\rfloor$. Then
\begin{equation}\label{eq:ann}
 \Ann_A(\HH_{\dd}/\sph_{\dd})=(b^{k(\dd)})\,,
\end{equation}
where~$b^0=1$ even for~$b=0$.
\end{mainthm}

Section~\ref{sec:power} proves the lower bound by separating a prescribed partition of the roots and computing the denominators of a pure tensor.

\subsection{Which polynomials occur?}\label{sec:jetintro}

We now give a membership test that uses finitely many Taylor coefficients, independently of the degree of the input. The centers and the orders can change when weights coincide. All results below use the hypotheses of Theorem~\ref{thm:shuffle}.

For $l=(i,u)\in\Omega_{\dd}$ write $x_l=x_{iu}$ and $\operatorname{col}(l)=i$. For an arrow $\alpha:\operatorname{col}(l)\to\operatorname{col}(m)$ the matrix entry from $l$ to $m$ has full weight $x_m-x_l+w_\alpha$. A block is a subset $\varnothing\ne L\subseteq\Omega_{\dd}$. Its dimension $\bbV$ and mean $\tau_L$ are given by
\[
 b_i=\#\{l\in L:\operatorname{col}(l)=i\},\qquad
 \tau_L=\frac1{|L|}\sum_{l\in L}x_l .
\]
Form a multigraph with vertices $L$. Its edges are the triples $(l,\alpha,m)$ for which $\alpha:\operatorname{col}(l)\to\operatorname{col}(m)$ is a noncut arrow. For each spanning tree of the underlying undirected graph solve for $\nu\in A_1^L$ with $\sum_{l\in L}\nu_l=0$ by imposing

\begin{equation}\label{eq:centre}
 \nu_m-\nu_l+w_\alpha=0\qquad\text{for each tree edge }(l,\alpha,m).
\end{equation}
The equations determine differences along paths. The zero sum then fixes a unique solution. Denote by $\mathcal C_L$ the set of distinct solutions, called centers. A singleton has the zero center and a disconnected graph has none. At $\nu\in\mathcal C_L$ the transverse variables are
\[
 y_l=x_l-\tau_L-\nu_l\quad(l\in L),\qquad \sum_{l\in L}y_l=0.
\]

\paragraph{The quiver at a center.}
Put $n_{i,\eta}=\#\{l\in L:\operatorname{col}(l)=i,\ \nu_l=\eta\}$ for $i\in I$ and $\eta\in A_1$. Define a quiver $Q_\nu$ with
\[
 \begin{aligned}
 (Q_\nu)_0&=\{(i,\eta):n_{i,\eta}>0\},\\
 (Q_\nu)_1&=\{\alpha_\eta:(i,\eta)\to(j,\eta-w_\alpha):
      \alpha:i\to j\text{ in }Q,\quad n_{i,\eta}n_{j,\eta-w_\alpha}>0\}.
 \end{aligned}
\]
This rule includes cut arrows. Write $W=\sum_p a_p p$ with one path representative for each cyclic monomial. Given $p=\alpha_l\cdots\alpha_1$, lift from offset $\eta_0$ using $\eta_k=\eta_{k-1}-w_{\alpha_k}$ for $1\le k\le l$. The lift $p_{\eta_0}$ is defined when every indicated vertex occurs, and then $\eta_l=\eta_0$ by~\eqref{eq:weights}. Put
\[
 W_\nu=\sum_p a_p\!\!\sum_{\eta_0:\,p_{\eta_0}\ \mathrm{defined}}\!\!p_{\eta_0},
 \qquad C_\nu=\{\alpha_\eta\in (Q_\nu)_1:\alpha\in C\}.
\]
After rotation past the first $k$ arrows, $\eta_0\mapsto\eta_k$ bijects the two sets of admissible starting offsets. Hence $W_\nu$ is well defined as a cyclic class and $C_\nu$ is a cut.

Figure~\ref{fig:split} illustrates the construction for the plane quiver of Section~\ref{sec:plane}. Take $C=\{g,h,i\}$ as in Section~\ref{sec:weights} and give each successive triple of arrows weights $(z,z,-2z)$, where $z$ is the first Chern class of the standard character of $\C^\times$. With one label per vertex, the tree $a,d$ gives $\nu_2=\nu_1-z$ and $\nu_3=\nu_2-z$. The zero sum forces $\nu=(z,0,-z)$. To return from $(3,-z)$ to $(1,z)$ requires weight $-2z$, so only $i$ survives among the cut arrows. Lifting the two terms through $i$ gives
\[
 W_\nu=i_{-z}(e_0a_z-d_0b_z),\qquad C_\nu=\{i_{-z}\}.
\]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[qdiagram]
 \node[qroot] (P1) at (0,0) {$1$};
 \node[qroot] (P2) at (2.35,2.7) {$2$};
 \node[qroot] (P3) at (4.7,0) {$3$};
 \draw[qarrow] (P1) to[bend left=25] node[qtag] {$a$} (P2);
 \draw[qarrow] (P1) -- node[qtag] {$b$} (P2);
 \draw[qarrow] (P1) to[bend right=20] node[qtag] {$c$} (P2);
 \draw[qarrow] (P2) to[bend left=25] node[qtag] {$d$} (P3);
 \draw[qarrow] (P2) -- node[qtag] {$e$} (P3);
 \draw[qarrow] (P2) to[bend right=20] node[qtag] {$f$} (P3);
 \draw[qdash] (P3) to[bend left=21] node[qtag] {$g$} (P1);
 \draw[qdash] (P3) -- node[qtag] {$h$} (P1);
 \draw[qdash] (P3) to[bend right=16] node[qtag] {$i$} (P1);
 \node[qtitle] at (2.35,-1.18) {(a) The plane quiver $Q$};
 \begin{scope}[xshift=7.15cm]
  \node[qoffset] (N1) at (0,0) {$(1,z)$};
  \node[qoffset] (N2) at (2.35,2.7) {$(2,0)$};
  \node[qoffset] (N3) at (4.7,0) {$(3,-z)$};
  \draw[qarrow] (N1) to[bend left=16] node[qtag] {$a_z$} (N2);
  \draw[qarrow] (N1) to[bend right=16] node[qtag] {$b_z$} (N2);
  \draw[qarrow] (N2) to[bend left=16] node[qtag] {$d_0$} (N3);
  \draw[qarrow] (N2) to[bend right=16] node[qtag] {$e_0$} (N3);
  \draw[qdash] (N3) -- node[qtag] {$i_{-z}$} (N1);
  \node[qtitle] at (2.35,-1.18) {(b) The quiver $Q_\nu$};
 \end{scope}
\end{tikzpicture}
\caption{A center for the plane quiver. The triples $(a,b,c)$, $(d,e,f)$ and $(g,h,i)$ each have weights $(z,z,-2z)$ with $z\ne0$. Dashed arrows form the cut. In (b) the subscript on $\alpha_\eta$ gives the source offset $\eta$. The target offset is $\eta-w_\alpha$.}\label{fig:split}
\end{figure}

Use the construction of~\eqref{eq:cut} for $(Q_\nu,W_\nu,C_\nu)$ in dimension $(n_{i,\eta})$. Denote the resulting spaces by $Y_\nu=X_\nu\oplus F_\nu$ and $Z_\nu\subseteq X_\nu$, and set
\[
 \begin{gathered}
 G_\nu=\prod_{(i,\eta)\in(Q_\nu)_0}\GL_{n_{i,\eta}}(\C),\qquad
 \Gamma_\nu=\prod_{(i,\eta)\in(Q_\nu)_0}\Weyl_{n_{i,\eta}},\\
 B_\nu=\big(\Q[y_l:l\in L]/(\textstyle\sum_{l\in L}y_l)\big)^{\Gamma_\nu},
 \qquad \mathfrak n_\nu=(B_\nu)_{>0}.
 \end{gathered}
\]
Here $\Gamma_\nu$ is the stabilizer of $\nu$ under permutations within each original color. Let $z_l$ be the Chern roots of $G_\nu$ and let $\operatorname{cen}_\nu:\Q[z_l:l\in L]^{\Gamma_\nu}\to B_\nu$ send a symmetric polynomial $a(z)$ to $a(y)$. This sets the mean of the $z_l$ to zero. Define the ordinary centered image ideal, without the auxiliary torus, by
\begin{equation}\label{eq:template}
 L_\nu=\im\left(
 H_*^{\BM,G_\nu}(Z_\nu)\xrightarrow{\,(\text{inclusion})_*\,}
 H_*^{\BM,G_\nu}(X_\nu)\simeq H^*(BG_\nu)
 \xrightarrow{\operatorname{cen}_\nu} B_\nu\right).
\end{equation}
Section~\ref{sec:jets} computes this ideal by finite polynomial operations on the arrow data and $q$. In particular the test does not require a description of generators for the Hall algebra of the split quiver.

For ideals write $(L:N)=\{g:gN\subseteq L\}$. Define the top socle degree and a numerical bound by
\begin{equation}\label{eq:orders}
 s_\nu=\max\{k\in\N:((L_\nu:\mathfrak n_\nu)/L_\nu)_k\ne0\},\qquad
 M_\nu=\left\lfloor\frac{\dim Y_\nu-\dim G_\nu}{2}\right\rfloor ,
\end{equation}
with empty maximum $-1$. The socle is finite dimensional since it is finitely generated and killed by $\mathfrak n_\nu$. With the mean and all outside roots independent, put $E_L=A[\tau_L,x_j:j\in\Omega_{\dd}\setminus L]$. For $f\in R_{\dd}$ define the transverse Taylor coefficients by the identity in the indeterminate $u$
\begin{equation}\label{eq:taylor}
 f\big|_{x_l=\tau_L+\nu_l+u y_l,\ l\in L}
   =\sum_{k\ge0}u^k f_{L,\nu,k},\qquad
 f_{L,\nu,k}\in(B_\nu)_k\otimes_\Q E_L .
\end{equation}
Here $k$ counts only the total degree in the $y_l$. The parameters, the mean and the outside roots belong to the coefficient ring $E_L$.

\begin{mainthm}[Shifted diagonal tests]\label{thm:jets}
Under the assumptions of Theorem~\ref{thm:shuffle}, for every $\dd$ and $f\in R_{\dd}$ one has
\begin{equation}\label{eq:jets}
 f\in\lambda_{\dd}(\HH_{\dd})
 \quad\Longleftrightarrow\quad
 f_{L,\nu,k}\in (L_\nu)_k\otimes_\Q E_L
 \quad(L\ne\varnothing,\ \nu\in\mathcal C_L,\ 0\le k\le s_\nu).
\end{equation}
One block per dimension and one center per orbit under color-preserving permutations suffice. Whenever $s_\nu\ge0$ one has $s_\nu\le M_\nu$. Thus testing through the numerical bound $M_\nu$ also gives an equivalent criterion. For $L=\Omega_{\dd}\ne\varnothing$ and each orbit with $s_\nu\ge0$, the order $s_\nu$ is necessary even if one tests every order on proper blocks and at all other full-block orbits.
\end{mainthm}

The proof is in Section~\ref{sec:jets}. For zero weights the only possible center is zero, as in~\cite[Theorem~14.5]{X}. At the split vertices we use the arbitrary-cut version~\cite[Theorem~14.6]{X}. For a subtorus recompute the coincidences in~\eqref{eq:centre} with the restricted weights.
\subsection{Defining relations}

We give two presentations. The first recovers all relations from local rules by one ideal quotient per dimension. The second gives an irredundant family of ordinary two-sided relations on fewer generators.

By Theorem~\ref{thm:shuffle} we may identify $\HH$ with its polynomial image. For an $A$-module $V$ let $T_A(V)=\bigoplus_{l\ge0}V^{\otimes_A l}$ be the tensor algebra with concatenation. Set
\[
 \mathcal F=T_A\left(\bigoplus_{i\in I}U_i[A[x]]\ \oplus\ Y[R_{\rr}]\right),
 \qquad
 \begin{aligned}
 \operatorname{ev}_{\mathcal F}:\mathcal F&\longrightarrow(\HH,\sh),\\
 U_i[p]&\longmapsto p(x_{i1}),\\
 Y[p]&\longmapsto pq.
 \end{aligned}
\]
The brackets denote $A$-linear copies of the indicated modules. Vertex letters have dimension $\evec_i$, and point letters have dimension $\rr$. A word has shape $\mathbf s=(\dd^1,\dots,\dd^l)$ if its successive letters have these dimensions. Number roots of a color in order of occurrence, using consecutive labels inside a point letter. In total dimension $\dd=\sum_a\dd^a$, the coefficient space for this shape is
\[
 \bigotimes_{a=1}^l R_{\dd^a}
   =A[x_{iu}:(i,u)\in\Omega_{\dd}]^{\prod_{a=1}^l\Weyl_{\dd^a}} .
\]
An elementary tensor decorates the successive letters. For an undecorated vertex word $\tau$, the notation $a\tau$ permits any labeled polynomial $a$. Write $[ij]=U_i[1]U_j[1]$. For instance, $x^k y^{k'}[ij]=U_i[x^k]U_j[y^{k'}]$ for $k,k'\in\N$ when $x,y$ label those positions. This operation precedes evaluation. Multiplication by a symmetric output polynomial defines the $R_{\dd}$-action on $\mathcal F_{\dd}$.

Fix a total order $\prec$ on $I$. Write $\tau_{\dd}^{\rm ord}=\prod_{i\in I}^{\prec}U_i[1]^{d_i}$ in increasing order. Put
\[
 \begin{aligned}
 K_{ij}(x,y)&=\prod_{\alpha:i\to j}(y-x+w_\alpha),&
 \Phi_{\dd}&=\prod_{i\prec j}\prod_{u=1}^{d_i}\prod_{v=1}^{d_j}K_{ij}(x_{iu},x_{jv}),\\
 V_{\dd}&=\prod_i\prod_{1\le u<v\le d_i}(x_{iv}-x_{iu}),&
 h_{\dd}&=|\Weyl_{\dd}|=\prod_i d_i! .
 \end{aligned}
\]
Let $\mathcal K\subset\mathcal F$ be the two-sided ideal generated by the differences of the two sides of the following rules. In the second rule $x$ stays with color $i$ and $y$ with color $j$ even after the transposition.
\begin{equation}\label{eq:rules}
 \begin{aligned}
 U_i[p]U_i[p']&=-U_i[p']U_i[p] &&(p,p^\prime\in A[x]),\\
 a(x,y)K_{ji}(y,x)[ij]&=a(x,y)K_{ij}(x,y)[ji]
       &&(i\ne j,\ a\in A[x,y]),\\
 Y[\Phi_{\rr}p]&=\frac{V_{\rr}qp}{h_{\rr}}\,\tau_{\rr}^{\rm ord}
       &&(p\in R_{\rr}).
 \end{aligned}
\end{equation}

\paragraph{The smaller generating set.}
Fix a homogeneous rational basis $\mathcal B$ of $H^*(S)/(c_1(K_S))$ containing $1$. For $j\in\N$ and $\alpha\in\mathcal B$, let $|\alpha|$ denote half its cohomological degree and choose
\[
 p_{j,\alpha}\in (R_{\rr}^0)_{j+|\alpha|},\qquad
 [p_{j,\alpha}q^0]\longleftrightarrow t^j\alpha
 \quad\text{in }P_{\rr}^0\simeq (H^*(S)/(c_1(K_S)))[t]\langle c-1\rangle .
\]
Existence follows from Theorems~\ref{thm:shuffle} and~\ref{thm:rank} in dimension $\rr$. Lift these root polynomials with rational coefficients unchanged. Let
\[
 \begin{gathered}
 \mathcal P=A\langle u_{i,k},\,y_{j,\alpha}:
   i\in I,\ k,j\in\N,\ \alpha\in\mathcal B\rangle,\qquad
 \operatorname{ev}_{\mathcal P}:\mathcal P\longrightarrow\HH,\\
 u_{i,k}\longmapsto x_{i1}^k,\qquad
 y_{j,\alpha}\longmapsto p_{j,\alpha}q .
 \end{gathered}
\]
The free generators have the respective dimensions $\evec_i,\rr$ and degrees $k,j+|\alpha|+c-1$. For a word $v=v_1\cdots v_l$ of shape $\mathbf s$ set
\begin{equation}\label{eq:shift}
 \deg_{\rm sh} v=\sum_{a=1}^l\deg_{\rm sh} v_a
   -\sum_{1\le a<b\le l}\chi_Q(\dd^a,\dd^b).
\end{equation}
The empty word has dimension zero and degree zero. A homogeneous coefficient in $A_j$ adds $j$ to the degree. We use \emph{bidegree} for the pair (dimension vector, shuffle degree).

Let $\mathcal P_+$ be the span of nonempty words. Write $\operatorname{ev}_{\mathcal P}^0:\mathcal P^0\to\HH^0$ for evaluation at zero parameters and put
\[
 I_0=\ker\operatorname{ev}_{\mathcal P}^0,\qquad
 N_0=I_0/(\mathcal P_+^0 I_0+ I_0\mathcal P_+^0).
\]
In each bidegree $(\dd,l)$ choose representatives $r\in (I_0)_{\dd,l}$ of a rational basis of $(N_0)_{\dd,l}$. In particular each representative is homogeneous in both gradings. Order all words of that bidegree as $v_1,\ldots,v_N$ and take the pivot words
\[
 \mathcal U_{\dd,l}=\{v_i:\operatorname{ev}_{\mathcal P}^0(v_i)\notin
          \operatorname{span}_\Q\{\operatorname{ev}_{\mathcal P}^0(v_j):1\le j<i\}\}.
\] Regard words and rational combinations of them as elements of $\mathcal P$. We call a family of generators or relations minimal if none can be omitted.

\begin{mainthm}[Two presentations]\label{thm:present}
Under the assumptions of Theorem~\ref{thm:shuffle}, the evaluation on $\mathcal F$ is surjective and in every dimension
\begin{equation}\label{eq:onefactor}
 (\ker\operatorname{ev}_{\mathcal F})_{\dd}
   =(\mathcal K_{\dd}:\Phi_{\dd})
   =\{v\in\mathcal F_{\dd}:\Phi_{\dd}v\in\mathcal K_{\dd}\}.
\end{equation}
The generators of $\mathcal P$ map to a minimal generating set of $\HH$. Each representative $r\in(I_0)_{\dd,l}$ chosen above admits a unique correction
\[
 c(r)\in\bigoplus_{j\ge1}\bigoplus_{v\in\mathcal U_{\dd,l-j}}A_j v,
 \qquad \operatorname{ev}_{\mathcal P}(c(r))=\operatorname{ev}_{\mathcal P}(r).
\]
The elements $r-c(r)$ form a minimal family of two-sided defining relations. Thus, with $(\,\cdot\,)$ denoting two-sided ideal generation,
\begin{equation}\label{eq:presented}
 \HH\simeq\mathcal P/\big(r-c(r):r\text{ as above}\big).
\end{equation}
The construction is finite in each bidegree. Both presentations remain presentations after arbitrary change of coefficients from $A$ to a commutative algebra. Minimality is asserted over $A$.
\end{mainthm}

Section~\ref{sec:relations} specifies all matrices and proves the assertions. Formula~\eqref{eq:onefactor} extends the vertex sorting argument of~\cite[Theorem~19.1]{X} to words containing point classes. For the smaller alphabet, Corollary~\ref{cor:width} shows that two point letters per word cannot suffice. Corollary~\ref{cor:three} transports the upper bound of three in~\cite[Theorem~1.4]{X} to all actions coming from vertex weights.
\subsection{Face wheel conditions}\label{sec:faces}

For the five toric presentations of~\cite[Figure~2]{X} we can test membership using just the monomials of $W$. These are the initial models of $\PP^2$, $\FF_0=\PP^1\times\PP^1$ and the blow-ups $\FF_1,\dP_2,\dP_3$ of $\PP^2$ at one, two and three distinct points, noncollinear in the last case. Section~\ref{sec:wheels} gives the quivers and potentials explicitly. Each cyclic monomial traces a \emph{face} and visits each of its vertices once. The faces tile a two-dimensional torus. By~\eqref{eq:weights}, the signed sum of the weights along a closed walk depends only on its homology class. We call the sums on an integral basis of the first homology the two \emph{periods}. This tiling torus is topological and is distinct from the acting algebraic torus $T$.

We allow specialization of the weights. Let $\Lambda$ be the ring of universal parameters
\[
 \Lambda=\Q[\omega_\alpha:\alpha\in Q_1]\big/
   \big(\textstyle\sum_{\alpha\in F}\omega_\alpha:F\text{ a face}\big).
\]
It is a polynomial ring, since the equations are linear. An integral basis for the lattice of solutions realizes the universal weights on an algebraic torus. For a domain $P$ containing $\Q$ with a map $\Lambda\to P$, write $w_\alpha$ for the images of the weights and put
\[
 D_{\dd}(P)=P[x_l:l\in\Omega_{\dd}],\qquad
 R_{\dd}(P)=D_{\dd}(P)^{\Weyl_{\dd}}.
\]
Write $J_{\dd}(P)$ for the image in $R_{\dd}(P)$ obtained by extending the universal comparison of Theorem~\ref{thm:shuffle} to $P$. For $P=A$ and the action of~\eqref{eq:weights}, this is $\lambda_{\dd}(\HH_{\dd})$. Indeed the arrow characters define a homomorphism to the universal torus. Restricting the equivariant point class along this map and substituting in~\eqref{eq:shuffle} gives exactly the generators of~\eqref{eq:image}.

A labeled face $\gamma$ chooses one label at each vertex of a face $F$. We call $F$ available if this is possible, and let $r_{\dd}$ count available faces without labels. For an arrow $\alpha$ of $\gamma$ write $l,m$ for its chosen source and target labels. Set
\begin{equation}\label{eq:weval}
 \begin{gathered}
 \ideal_\gamma(w)=(x_m-x_l+w_\alpha:(l,\alpha,m)\in\gamma)\subset D_{\dd}(P),\\
 E_{\dd,P}:R_{\dd}(P)\longrightarrow\bigoplus_\gamma D_{\dd}(P)/\ideal_\gamma(w),
 \qquad \Wh_{\dd}(P)=\ker E_{\dd,P}.
 \end{gathered}
\end{equation}
The sum runs over all labeled faces, and $E_{\dd,P}(f)=(f\bmod\ideal_\gamma(w))_\gamma$. Thus the ordinary wheel condition is vanishing after translating the selected roots along the arrows of the face. One root and all unselected roots remain free. For membership in the kernel, symmetry lets us test one labeling per face.

\begin{mainthm}[Ordinary face wheels]\label{thm:ordinary}
For the five presentations above and every dimension vector $\dd$, if the two periods in $P$ are linearly independent over $\Q$, then
\[
 J_{\dd}(P)=\Wh_{\dd}(P).
\]
For arbitrary periods, with $\mathcal C_{\dd}^{\rm ev}=\coker E_{\dd,\Lambda}$, one has
\begin{equation}\label{eq:defect}
 \begin{gathered}
 \Wh_{\dd}(P)^{r_{\dd}}\subseteq J_{\dd}(P)\subseteq
 \Wh_{\dd}(P)=\sqrt{J_{\dd}(P)},\\
 \Wh_{\dd}(P)/J_{\dd}(P)\simeq\Tor^\Lambda_1(\mathcal C_{\dd}^{\rm ev},P).
 \end{gathered}
\end{equation}
In particular $r_{\dd}\le6$ regardless of the multiplicities. If $r_{\dd}=0$ both ideals are the unit ideal.
\end{mainthm}

\paragraph{When wheels meet.}
Even if the two periods are dependent, the face equations determine which derivatives are needed. Choose a generic solution $\xi=(\xi_\alpha)$ of the face sum equations by taking independent indeterminates over $\fr P$ as coefficients in a rational basis of the solution space. Put $K=(\fr P)(\xi)$. All occurrences of an arrow use the same perturbation $\xi_\alpha$.

Take any nonempty collection of labeled faces connected by common labels, and let $L$ be the set of labels used. Retain the collection if there exist offsets $\nu_l\in P$ satisfying
\begin{equation}\label{eq:active}
 \nu_m-\nu_l+w_\alpha=0\qquad\text{on every edge }(l,\alpha,m)
 \text{ of the collection}.
\end{equation}
Fix one offset at zero to determine the rest. This differs from the zero-sum normalization in~\eqref{eq:centre} by a common translation. Write $\mathcal A_{L,\nu}$ for \emph{all} labeled faces supported on $L$ satisfying~\eqref{eq:active}. We call these faces active. For $f\in R_{\dd}(P)$ expand
\[
 f\big|_{x_l=\zeta+\nu_l+y_l,\ l\in L}
   =\sum_{j\ge0}h_j(\zeta,x_{\rm out};y),
 \qquad h_j\text{ homogeneous of degree }j\text{ in }y .
\]
Here $x_{\rm out}$ denotes the roots outside $L$. In this expansion $\zeta$ and all $y_l$ are independent. We return to the mean-zero convention of~\eqref{eq:taylor} in Section~\ref{sec:bound}.

\begin{mainthm}[Confluent face wheels]\label{thm:collision}
In the setting of Theorem~\ref{thm:ordinary}, a polynomial $f$ belongs to $J_{\dd}(P)$ if and only if the following test holds for every retained collection and each degree $j$. For each coefficient $h(y)$ of $h_j$ in $\zeta,x_{\rm out}$ there is a polynomial $p\in K[y_l:l\in L]$ of degree $<j$ such that
\begin{equation}\label{eq:confluent}
 \left.(h+p)\right|_{\,y_m-y_l+\xi_\alpha=0,\ (l,\alpha,m)\in\gamma}=0
 \qquad(\gamma\in\mathcal A_{L,\nu}).
\end{equation}
The same $p$ must work for all the active faces. For $j=0$ take $p=0$. For nonzero $f$ it suffices to test $j\le\deg_x f$.
\end{mainthm}

The common correction records how the faces approach one another. For example, the form $y$ has no constant correction vanishing at both $1$ and $-1$, whereas $y^2-1$ vanishes at both. As the points $t,-t$ merge, their equation $y^2-t^2=0$ therefore retains a first derivative at the origin. Section~\ref{sec:bound} identifies the spaces in~\eqref{eq:confluent} with the centered ideals of Theorem~\ref{thm:jets} after imposing the mean-zero constraint. This gives a bound independent of $\deg_x f$.
\subsection{Vertex weights and non-toric surfaces}\label{sec:ntintro}
Write $J_{\dd}=\lambda_{\dd}(\HH_{\dd})$ and identify $\sph_{\dd}$ with its image in $R_{\dd}$. Reduction gives
\[
 J_{\dd}^0\subset R_{\dd}^0=\Q[x_l:l\in\Omega_{\dd}]^{\Weyl_{\dd}},
 \qquad \ordS_{\dd}=\im(\sph_{\dd}\longrightarrow R_{\dd}^0).
\]
Here $J_{\dd}^0$ embeds by Theorem~\ref{thm:shuffle}, and $\ordS_{\dd}$ is the $\Q$-linear span of vertex words at zero parameters. We take the image in the latter definition since reduction need not preserve the inclusion of the spherical subalgebra. For $s=(s_i)_{i\in I}\in A_1^I$ use the translation
\[
 \mathsf T_s:R_{\dd}\longrightarrow R_{\dd},\qquad
  (\mathsf T_s f)(x)=f((x_{iu}+s_i)_{i,u}) .
\]

\begin{mainthm}[Rigidity]\label{th:rigid}
Assume~\eqref{eq:surface} and $K_S^2\le5$. The group of diagonal scalings of the arrows preserving $W$ is exactly the image of
\[
 (\C^\times)^I/\C^\times_{\rm diag}
   \longrightarrow(\C^\times)^{Q_1},
 \qquad (c_i)_i\longmapsto(c_j/c_i)_{a:i\to j}.
\]
For every action satisfying~\eqref{eq:weights} there are characters $\rho_i$ of $T$ with $s_i=c_1(\rho_i)$ and $w_a=s_j-s_i$ for $a:i\to j$. Translation intertwines the unweighted and weighted shuffle products, and
\begin{equation}\label{eq:translate}
 J_{\dd}=\mathsf T_s(A\otimes_\Q J_{\dd}^0),\qquad
 \sph_{\dd}=\mathsf T_s(A\otimes_\Q\ordS_{\dd}),\qquad q=\mathsf T_s q^0.
\end{equation}
\end{mainthm}
Section~\ref{sec:nt} proves the group assertion even for finite-order scalings. It also shows how the translation controls the number of point letters in defining relations.

We next specialize to the five initial presentations of~\cite[Proposition~2.2, Theorem~10.1 and Table~1]{X}. For $4\le h\le8$, let $\dP_h$ be the blow-up of $\PP^2$ at $h$ points in del Pezzo position, so $K_S^2=9-h$. The subscript counts blow-ups. There are three vertex blocks $X,Y,Z$ and the only arrows are
\[
 X\xrightarrow{\ m\ }Y\xrightarrow{\ 1\ }Z\xrightarrow{\ \beta\ }X,
\]
with the indicated multiplicity for every pair of vertices. The following table gives the block lengths and the rank of each vertex in a block, in the order $X,Y,Z$.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Surface & Lengths & Ranks & $(m,1,\beta)$ & $c$\\
\midrule
$\dP_4$ & $(1,1,5)$ & $(1,2,1)$ & $(5,1,2)$ & 10\\
$\dP_5$ & $(2,2,4)$ & $(1,1,1)$ & $(2,1,1)$ & 8\\
$\dP_6$ & $(3,3,3)$ & $(1,1,1)$ & $(1,1,1)$ & 9\\
$\dP_7$ & $(1,1,8)$ & $(2,2,1)$ & $(4,1,1)$ & 16\\
$\dP_8$ & $(1,2,8)$ & $(4,2,1)$ & $(2,1,1)$ & 32\\
\bottomrule
\end{tabular}
\end{center}

Write $X,Y,Z$ also for the lists of roots, with $N_B=\sum_{i\in B}r_i$ roots in block $B$ at dimension $\rr$. Counting each arrow with the product of its endpoint ranks gives the cut dimension for each of the three families~\cite[\S10, Table~1]{X},
\[
 mN_XN_Y=N_YN_Z=\beta N_ZN_X=c
 =\sum_i r_i^2=-\chi_Q(\rr,\rr)/2 .
\]
Thus $N_Y=\beta N_X$ in every row. For $\dP_4$ we get $(N_X,N_Y,N_Z)=(1,2,5)$ and $c=10$.

In Figure~\ref{fig:ranklabels} the seven vertices give eight labels $x,y_1,y_2,z_1,\ldots,z_5$. For every arrow, including those of the initial cut $Z\to X$, join each source label to each target label. Panel~(b) shows the restriction to $X,Y$ and a single $Z_i$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[qdiagram]
 \node[qroot] (X) at (-2.68,0) {$X$};
 \node[qroot] (Y) at (2.68,0) {$Y$};
 \draw[qblue] (X) .. controls +(0,3.35) and +(0,3.35) .. node[qtag] {$5$} (Y);
 \foreach \k/\ang in {1/52,2/26,3/0,4/-26,5/-52}{
  \node[qroot] (Z\k) at (0,{(3-\k)*.83}) {$Z_{\k}$};
  \draw[qarrow] (Y.{180-\ang}) -- (Z\k);
  \draw[qarrow] (Z\k) -- node[qtag,pos=.32,font=\footnotesize] {$2$} (X.\ang);
 }
 \node[qtitle] at (0,-2.51) {(a) The seven vertices of $Q$};
 \begin{scope}[xshift=7.5cm,yshift=.25cm]
  \node[qroot] (A) at (-2.5,0) {$x$};
  \node[qroot] (B1) at (0,1.62) {$y_1$};
  \node[qroot] (B2) at (0,-.62) {$y_2$};
  \node[qroot] (C) at (2.5,0) {$z_i$};
  \draw[qblue] (A) -- node[qtag] {$5$} (B1);
  \draw[qblue] (A) -- node[qtag] {$5$} (B2);
  \draw[qarrow] (B1) -- (C);
  \draw[qarrow] (B2) -- (C);
  \draw[qarrow] (C) .. controls +(0,-2.62) and +(0,-2.62) .. node[qtag] {$2$} (A);
  \node[qtitle] at (0,-2.76) {(b) The four labels over $X,Y,Z_i$};
 \end{scope}
\end{tikzpicture}
\caption{The initial $\dP_4$ quiver and the labels over three of its vertices at dimension $\rr$. A number on an edge counts arrows per pair, with one arrow when unmarked. The vertex $Y$ has rank two. The five arrows from $X$ to $Y$ give ten matrix entries, five for each of $y_1,y_2$.}\label{fig:ranklabels}
\end{figure}

For any dimension $\dd$ define the centered ring and ideals by
\[
 \begin{aligned}
 \Rc_{\dd}&=\{f\in R_{\dd}^0:f(x+t)=f(x)\ \text{for a common indeterminate }t\},\\
 \Sc_{\dd}&=\ordS_{\dd}\cap\Rc_{\dd},\qquad
 \Jc_{\dd}=J_{\dd}^0\cap\Rc_{\dd}.
 \end{aligned}
\]
An index after a comma denotes the component degree. Since $N_Y=\beta N_X$, the form $\ell$ below is invariant under common translation. Put
\begin{equation}\label{eq:ell}
 \ell=\beta\sum_{x\in X}x-\sum_{y\in Y}y,\qquad
 \Uell=\{f\in\Rc_{\rr,c-1}:\ell f\in\Sc_{\rr,c}\}.
\end{equation}

\begin{mainthm}[Recovery from one linear form, computer-assisted]\label{th:line}
For each of the five initial three-block presentations above,
\begin{equation}\label{eq:ntline}
 \Uell/\Sc_{\rr,c-1}=\Q\cdot[q^0],\qquad [q^0]\ne0 .
\end{equation}
Here $[q^0]$ is the class modulo centered vertex products. For every $p\in\Uell\setminus\Sc_{\rr,c-1}$ and every action satisfying~\eqref{eq:weights}, replacing $q$ by $\mathsf T_s p$ in~\eqref{eq:image} yields the same algebra in every dimension.
\end{mainthm}
Sections~\ref{sec:dimension} and~\ref{sec:cert} prove the theorem by a dimension recursion and exact rank certificates. Section~\ref{sec:det} constructs representatives by determinants. The geometry supplies a nonzero class in~\eqref{eq:ntline}. Computing the line itself uses only the quiver and the ranks.

\begin{mainthm}[Diagonal tests from the arrows]\label{th:jets}
In the five presentations of Theorem~\ref{th:line}, assume~\eqref{eq:weights}. For $\dd\in\N^I$ and $f\in R_{\dd}$ put $g=\mathsf T_{-s}f$, with $s$ as in Theorem~\ref{th:rigid}. For each nonempty block $L$ of dimension $\bbV$ take the coefficients $g_{L,0,k}$ in~\eqref{eq:taylor} with all offsets set formally to zero, including when the noncut graph is disconnected. Then
\begin{equation}\label{eq:nttests}
 f\in J_{\dd}
 \quad\Longleftrightarrow\quad
 g_{L,0,k}\in\Jc_{\bbV,k}\otimes_\Q E_L
 \quad\left(\varnothing\ne L\subseteq\Omega_{\dd},\quad 0\le k\le\left\lfloor-\chi_Q(\bbV,\bbV)/2\right\rfloor\right).
\end{equation}
We restrict centered polynomials to $\sum_{l\in L}y_l=0$. A negative upper bound imposes no test. Each test is computable by finite linear algebra from the arrow multiplicities, ranks and vertex shifts, without a choice of point representative.
\end{mainthm}
Section~\ref{sec:tests} computes the test spaces by deleting arrows to break directed cycles. Vanishing whenever three translated roots agree, one from each block, characterizes the radical. Even the full image conditions on individual triangles can miss conditions where triangles meet. Proposition~\ref{prop:triangles} determines the least total dimension in which this happens. Proposition~\ref{prop:tenth} gives a sharp order-ten test for $\dP_4$ at $\rr$.

\subsection{Comparison with related work}
The extra characters enter the product of~\cite[\S2.4]{KS} through Euler classes of arrow blocks. The summation in~\eqref{eq:shuffle} agrees formally with~\cite[(14) and Example~3.2, (40)]{JN} for the factor~$\prod_{\alpha:i\to j}(w_\alpha-z)/(-z)^{\delta_{ij}}$, where~$z$ is the first root minus the second and~$\delta_{ij}$ is the Kronecker delta. The leading exponents here need not satisfy the symmetry condition of~\cite[(10)--(11)]{JN}. Botta and Davison construct a critical comparison for symmetric quivers and obtain injectivity for tripled quivers under additional weight hypotheses~\cite[\S4.4, Propositions~4.4 and~4.6]{BD}. In the symmetric setting~\cite[\S3.11, Proposition~3.18]{JN} assumes injectivity to study a filtration. Both comparisons use a second nonnegative weighting giving the potential positive weight. A cut supplies such a weighting here, but the arrow counts can differ in opposite directions.

For Laurent shuffles, Negu\c{t} gives conditions on subblocks supported on multiplicative diagonals~\cite[Theorem~1.8, Proposition~3.13 and Claim~3.14]{N}. The induction in Section~\ref{sec:jets} follows that strategy through the polynomial argument of~\cite[\S14]{X}. For tripled quivers Jindal and Negu\c{t} identify a localized wheel-condition space with the algebra generated by vertex classes in their geometric parameter setting under the genericity hypothesis of~\cite[(27), (30), Definition~2.1, Theorem~2.2 and Remark~2.6]{JL}. Here the centers are additive, the tests concern the full critical image, and the parameters can satisfy arbitrary coincidences compatible with~\eqref{eq:weights}. Proposition~\ref{prop:square} computes the extra condition in one family where the tests on a single root of each color cease to suffice.

The face equations have a more specific antecedent. For quivers on a torus satisfying a path condition and a separation hypothesis on the parameters, Negu\c{t} identifies the Laurent shuffle algebra generated by the vertices with a space defined by face wheels~\cite[(1.19), Theorem~2.7, Definition~3.7 and Proposition~3.10]{NTor}. Section~\ref{sec:transfer} transfers this equality to additive shuffles over a field by completing at each multiset of roots. To pass to polynomial parameters we use the split inclusion of the full critical image. The distinction matters even for the plane. At special parameters the ordinary face conditions can lose information, and~\eqref{eq:defect} measures the loss.

The rank quotient without the auxiliary torus and its annihilator over the vertex Chern class ring were computed in~\cite[Theorem~5.1 and Corollary~6.1]{X}. To obtain~\eqref{eq:rank} we must determine the linearization of the critical line, since a character twist would change~\eqref{eq:fixed}. Theorem~\ref{thm:power} concerns the parameter ring~$A$ and all dimensions. Its proof does not assume that the quotient by vertex words is flat over~$A$.

The reconstruction problem in~\cite[\S27.7 and Appendix~A]{X} concerns simultaneous annihilation by the rows of the skew adjacency matrix, in particular after mutations of the toric models. Theorem~\ref{th:line} treats a different family. In the five initial non-toric models a single row suffices. We use the ordered decomposition of Davison and Meinhardt~\cite[Theorems~C and~D]{DM} to compute the relevant dimensions. The finite-field calculations certify lower bounds on ranks over $\Q$. The matching upper bounds come from the dimension calculation and the geometric point class.

\section{The weighted comparison}\label{sec:shuffle}

First we prove that adjoining the torus preserves injectivity. We then check multiplication in the polynomial target. These are separate issues, since compatibility with multiplication alone would allow a kernel killed by Euler classes.

\begin{lem}[Adding a torus]\label{lem:lift}
Let a complex linear algebraic group~$G$ and a torus~$T$ act on a finite type complex variety~$Z$ by commuting actions. Suppose~$H_*^{\BM,G}(Z)$ is even. Then~$H_*^{\BM,G\times T}(Z)$ is even and free over~$A$, and forgetting~$T$ induces an isomorphism
\begin{equation*}
 H_*^{\BM,G\times T}(Z)/A_+H_*^{\BM,G\times T}(Z)\ \simeq\ H_*^{\BM,G}(Z)\,,
\end{equation*}
where~$A_+$ is the ideal of positive-degree elements. Any homogeneous lifts of a homogeneous basis form a free basis.
\end{lem}

\begin{proof}
Adjoin one factor~$\C^\times$ at a time, absorbing the others already treated into~$G$. For this step put
\[
 B_j=H_j^{\BM,G\times\C^\times}(Z),\qquad B'_j=H_j^{\BM,G}(Z),
 \qquad u=c_1(\C_{\mathrm{std}})\in H^2(B\C^\times),
\]
where $\C_{\mathrm{std}}$ is the line of weight one. Apply the closed--open sequence to the zero section of the associated line over the enlarged quotient. The complement has quotient $[Z/G]$, since $(z,\lambda)\mapsto\lambda^{-1}z$ identifies $(Z\times\C^\times)/\C^\times$ with $Z$. The Thom identification gives
\begin{equation*}
 B_{j+2}\xrightarrow{u}B_j\longrightarrow B'_j\longrightarrow B_{j+1}\xrightarrow{u}B_{j-1}\,.
\end{equation*}
Indeed the complement has geometric degree~$j+2$ before removing the one-dimensional group. These sequences can equivalently be taken on finite free approximations, with the dimensions of the approximating representations subtracted twice. In particular~$B_j=0$ for~$j>2\dim Z$. For odd~$j$, multiplication by~$u$ onto~$B_j$ is surjective, so downward induction gives~$B_j=0$. For even~$j$ it is injective with quotient~$B'_j$. Lifting a basis, subtracting the reduction and dividing by~$u$ terminates by the upper bound on homology degrees. Reducing a relation and using injectivity proves independence. The same argument lifts a free basis over the previous parameters at every step.
\end{proof}

\paragraph{Reduction and specialization.}
Put~$G=G_{\dd}\times T$. For a closed invariant $N\subset f_{\dd}^{-1}(0)$ define
\[
 \eta_N:H_l^{\BM,G}(N)\longrightarrow
 H^{l-2g_{\dd}}_{c,G}(Y_{\dd},\phi_{f_{\dd}})^\vee
\]
by dualizing the compactly supported map induced by
\begin{equation*}
 \phi_{f_{\dd}}\longrightarrow\Q_{f_{\dd}^{-1}(0)}\longrightarrow\Q_N\,,
\end{equation*}
with closed direct images understood. If $j:N'\hookrightarrow N$ is closed and invariant, then $\eta_{N'}=\eta_N j_*$. Davison's dimensional reduction~\cite[Theorem~A.1 and Corollary~A.9]{D} gives an isomorphism~$\rho=\eta_{Z_{\dd}\times F_{\dd}}$. Indeed the cut gives a vector bundle with a fiberwise linear function, the relation map is equivariant by~\eqref{eq:weights}, and scaling the fibers gives weight one. The zero locus is defined by the vanishing of the whole linear form. For the quiver version without $T$ see~\cite[Theorem~A.11]{D}. Restriction to invariant opens pulled back from $X_{\dd}$ follows from the natural transformation in~\cite[Theorem~A.1]{D}. In the notation of~\eqref{eq:comparison}, let $p_F:Z_{\dd}\times F_{\dd}\to Z_{\dd}$ be projection and $\iota:Z_{\dd}\times F_{\dd}\hookrightarrow Y_{\dd}$ the inclusion. As in~\cite[\S4.1]{X},
\[
 \operatorname{red}_C=(p_F^*)^{-1}\rho^{-1},\qquad
 \lambda_{\dd}=(\,{-}\cap[Y_{\dd}]\,)^{-1}\iota_*\rho^{-1}.
\]
The two descriptions of $\lambda_{\dd}$ agree by the compatibility of Thom isomorphisms with closed pushforward.

Let $\lambda_{\dd}^{\rm ord}$ denote the comparison with $G_{\dd}$ alone. By~\cite[Theorem~1.2]{X}, the map~$\lambda_{\dd}^{\rm ord}$ is injective into a ring of even degrees. Thus~$H_*^{\BM,G_{\dd}}(Z_{\dd})$ is even. Lemma~\ref{lem:lift} applies to the relation scheme and to the ambient space. Specialization of~$\lambda_{\dd}$ at~$A_+$ gives~$\lambda_{\dd}^{\rm ord}$ by compatibility of closed pushforward with restriction along the nonzero line bundles in the proof of the lemma.

Choose homogeneous basis lifts in~$\HH_{\dd}$. Complete their images modulo~$A_+$ to a basis of~$R_{\dd}^0$ and lift the complementary vectors. The images together with those lifts form an~$A$-basis of~$R_{\dd}$ by the same lemma. This proves split injectivity and freeness of the cokernel. Linearity and the grading follow from the pushforward description.

\paragraph{Products over a common torus.}
We spell out the base and the degrees in~\eqref{eq:correspondence}. We use the flag construction of~\cite[\S\S3.1--3.2, Remark~3.6]{D}. Full representation spaces are closed under extensions and are independent of the cut coordinates. The derivative with respect to $z$ in~\eqref{eq:cut} shows that $\diff f_{\dd}=0$ implies $f_{\dd}=0$. Thus all critical values are zero.

On a smooth free approximation to $BT$ the functions are locally products with the base. For the two functions $f_1,f_2$ pulled back to the product, the inclusion of supports
\[
 \{\operatorname{Re} f_1\le0\}\cap\{\operatorname{Re} f_2\le0\}
 \ \subseteq\ \{\operatorname{Re}(f_1+f_2)\le0\}
\]
gives the Thom--Sebastiani morphism of~\cite[\S2.5, (32)--(33)]{D} on the zero fibers. This is a global morphism. Its invertibility can be checked over local trivializations. Both orders of combining three factors give the same inclusion. The morphism commutes with restriction to the reduction loci by~\cite[Proposition~A.8]{D}.

On homology take the exterior product for independent tori and pull back along the diagonal of the base by the complex-oriented Gysin map. In the base directions the spaces, functions and coefficient complexes are locally products. Consequently for the diagonal embedding $i$ of complex codimension $d$ one has $i^!=i^*[-2d]$ on these complexes. The same argument applies to restriction to a fiber and to the embeddings between successive approximations. The resulting product $\boxtimes_{BT}$ is balanced over $A$ by the projection formula. For the reduced spaces it gives an isomorphism
\[
 H_*^{\BM,\cG_{\aaV}}(Z_{\aaV})\otimes_A H_*^{\BM,\cG_{\bbV}}(Z_{\bbV})
 \xrightarrow{\ \sim\ }
 H_*^{\BM,G_{\aaV}\times G_{\bbV}\times T}(Z_{\aaV}\times Z_{\bbV}).
\]
Indeed the ordinary K\"unneth formula on free approximations without $T$ gives a basis of products in every degree. The homology groups are bounded above, so only finitely many pairs of degrees contribute to a fixed total degree. Lemma~\ref{lem:lift} applied to both factors and their product lifts this basis.

Put $m=\sum_i a_i b_i$ and $h(\aaV,\bbV)=\sum_{\alpha:i\to j}a_i b_j$. In bases adapted to a flag, each arrow matrix is
\[
 \begin{pmatrix}u_\alpha&\xi_\alpha\\0&v_\alpha\end{pmatrix},
 \qquad \xi_\alpha\in\Hom(\C^{b_i},\C^{a_j}).
\]
Thus $p$ adds $h(\bbV,\aaV)$ free entries and divides by the upper unipotent group of dimension $m$. The trace is the sum of the traces on the diagonal. The map $\pi$ is proper by the closed incidence conditions over the product of vertex Grassmannians. For clarity, let $f=f_{\dd}$ on the target and $f_E=f\circ\pi$ on the flag stack. The proper operation on dual compact supports uses the comparison morphism
\[
 \phi_f\longrightarrow R\pi_*\pi^*\phi_f
 \longrightarrow R\pi_*\phi_{f_E}=R\pi_!\phi_{f_E}.
\]
The second arrow is induced by the natural map $\pi^*\phi_f\to\phi_{f_E}$, as in~\cite[\S3.2, (50)--(63)]{D}. No isomorphism for restriction to a closed incidence locus is required. The pullback along $p$ is dual to smooth integration. Proper base change and the smooth pullback identify the two iterated correspondences with the correspondence of two-step flags as in~\cite[\S\S2.3 and~7.6]{KS}. These operations commute with restriction to a fiber of the base.

In the indexing of~\eqref{eq:hall}, two inputs of indices $k_1,k_2$ yield the index
\[
 k_1+k_2+2s_T+2\big(h(\bbV,\aaV)-m\big).
\]
Indeed a free open in a representation of $T$ of dimension $N$ adds $2N$ to each input index. Pullback along the diagonal subtracts $2(N-s_T)$ and the output normalization subtracts $2N$. The last summand in the formula is twice the relative dimension of $p$. Substituting in~\eqref{eq:comparison} gives precisely the shift $-\chi_Q(\aaV,\bbV)$ in~\eqref{eq:degree}.

For~$u\in\HH_{\aaV}$, $v\in\HH_{\bbV}$ and~$p\in R_{\aaV+\bbV}$ the projection formula reads
\begin{equation}\label{eq:coeff}
 p(u*v)=\sum_\nu(p'_\nu u)*(p''_\nu v),\qquad
 p(X\sqcup Y)=\sum_\nu p'_\nu(X)p''_\nu(Y)\in R_{\aaV}\otimes_A R_{\bbV}\,.
\end{equation}
Indeed the universal bundles on the flag are extensions of the diagonal bundles. In particular~$\sph_{\dd}$ is stable under~$R_{\dd}$, by applying this formula to a whole vertex word.

For zero potential the flag calculation of~\cite[\S2.4, Theorem~2]{KS} gives~\eqref{eq:shuffle} with the following change. For each arrow~$\alpha:i\to j$, its forbidden block maps the subspace at~$i$ to the quotient at~$j$ and has weights~$y-x+w_\alpha$. Its Euler class gives the numerator. The tangent weights of the vertex Grassmannians stay~$y-x$ because~$T$ acts trivially on the flags. Fixed flags for the diagonal groups in~$G_{\aaV+\bbV}$ give exactly the partitions in~\eqref{eq:shuffle}. This also explains the sign of the character in that formula.

\begin{lem}[Comparison on the zero fiber]\label{lem:euler}
For every closed invariant $N\subseteq f_{\dd}^{-1}(0)$, $\lambda_{\dd}\eta_N$ is ordinary pushforward to~$Y_{\dd}$ followed by the inverse Thom isomorphism for~$Y_{\dd}$. The comparison is independent of the cut. Moreover
\begin{equation*}
 E_{\dd}\HH_{\dd}\subseteq\sph_{\dd},\qquad
 E_{\dd}=e_G(Y_{\dd})=
 \prod_{\alpha:i\to j}\prod_{u=1}^{d_i}\prod_{v=1}^{d_j}
 (x_{jv}-x_{iu}+w_\alpha)\,,
\end{equation*}
where~$e_G$ is the equivariant top Chern class.
\end{lem}

\begin{proof}
We adapt~\cite[Lemmas~4.1 and~11.1]{X}. At the origin the assertion follows from factorization through~$Z_{\dd}\times F_{\dd}$ and functoriality of~$\eta$. All relations vanish there. Over~$N\minus\{0\}$ the vector~$y$ itself gives a nowhere zero equivariant section of the bundle with fiber~$Y_{\dd}$, so~$E_{\dd}$ kills the homology of this open set. Thus $E_{\dd}\cap a$ is supported at the origin for any $a\in H_*^{\BM,G}(N)$, by the closed--open sequence. If $N$ misses the origin the product is zero. In either case $R_{\dd}$-linearity gives
\[
 E_{\dd}\lambda_{\dd}\eta_N(a)
   =E_{\dd}(N\hookrightarrow Y_{\dd})_*a
\]
in the coefficient ring. Since the quiver has no loops, every displayed factor is nonzero in the polynomial ring. We may cancel there. Taking~$N$ to be the reduction locus times the fiber for any other cut proves independence.

The same argument on~$Z_{\dd}\times F_{\dd}$ places~$E_{\dd}\HH_{\dd}$ in the image of~$\eta_{\{0\}}$. Order the occupied vertices and take the flag adding their whole spaces successively. Its invariant representations form a linear subspace~$L$ with all forward arrows zero. In the chosen order $\prec$ this means
\[
 L=\{y\in Y_{\dd}:y_\alpha=0\text{ if }s(\alpha)\prec t(\alpha)\}.
\]
Every cycle uses a forward arrow, so the trace vanishes on~$L$. The flag is unique, and its word of whole-vertex fundamental classes is~$\eta_L[L]$. Indeed at each step the new diagonal function is zero, the pullback adds free coordinates and the closed pushforward composes the restriction maps in the triangle defining~$\eta$. All coefficients can be placed on the vertex inputs by~\eqref{eq:coeff}, since no vertex is split. The origin in~$L$ has class~$e_G(L)\cap[L]$. Finally every whole-vertex class is spherical. At a single vertex of size~$m$, the words with powers~$0\le l_1<\cdots<l_m$ give the alternants~$\det(x_b^{l_a})_{a,b=1}^m/\prod_{a<b}(x_b-x_a)$ by~\eqref{eq:shuffle}. They span since multiplying a symmetric polynomial by the Vandermonde gives an alternating polynomial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shuffle}]
It remains to check multiplication and generation. Following~\cite[Proposition~11.2]{X}, take first a left input supported at one vertex. Represent the right input by~$\rho$. On the extension space the trace pulls back from the right diagonal block. Thom--Sebastiani with the zero function and smooth base change for the triangle defining~$\eta$ identify the pullback with the ordinary pullback of these representatives followed by~$\eta$ on their inverse image. This inverse image lies in the zero fiber. Under the proper flag map its image is closed there. Proper base change for vanishing cycles and naturality of the triangle identify the pushforward with ordinary pushforward followed by~$\eta$ on that image. Lemma~\ref{lem:euler} now gives~\eqref{eq:shuffle}. Associativity extends this equality to any spherical left input.

For arbitrary inputs, restrict~$E_{\aaV+\bbV}$ to the two blocks. It factors as~$E_{\aaV}(X)E_{\bbV}(Y)$ times the two cross products of arrow weights, one in each direction. Expand the latter together as~$\sum_\nu p'_\nu(X)p''_\nu(Y)$. By~\eqref{eq:coeff},
\begin{equation*}
 E_{\aaV+\bbV}(u*v)=\sum_\nu(p'_\nu E_{\aaV}u)*(p''_\nu E_{\bbV}v)\,.
\end{equation*}
Every left input here is spherical by Lemma~\ref{lem:euler}. Applying~$\lambda$ and using~\eqref{eq:coeff} in the target gives~$E_{\aaV+\bbV}(\lambda u\sh\lambda v)$. Cancellation in the target proves multiplicativity.

The closed class~$q$ specializes to the point polynomial of~\cite[Theorem~1.2]{X}, since taking the associated family of the invariant point closure commutes with passage to a fiber. Hence words in the proposed spaces span the reduction of the image modulo~$A_+$. In each dimension the image is bounded below in polynomial degree. The shuffle is homogeneous on homogeneous inputs, with the degree change given by the numerator degree minus the denominator degree in~\eqref{eq:shuffle}. Subtracting lifts of words therefore leaves a sum of positive parameters times elements of lower degree. Induction proves~\eqref{eq:image}.
\end{proof}
\section{Restriction to the point modules}\label{sec:rank}

The stable open detects the new generator. Passing from stable to simple modules removes the zero section of a line. The weight of that line matters here, since twisting by a character would change the answer even though it would be invisible after forgetting~$T$.

\subsection{Stable restriction}

Choose integers~$\lambda_i$ with~$\sum_i \lambda_i r_i=1$ by~\cite[(3.6)]{X}. Let $D=\{(\zeta\,1_{r_i})_{i\in I}:\zeta\in\C^\times\}\subset G_{\rr}$ be the common scalar subgroup and set
\begin{equation*}
 \xi(g)=\prod_i\det(g_i)^{\lambda_i},\qquad H=\ker\xi,\qquad G_{\rr}=H\times D\,.
\end{equation*}
Indeed~$\xi$ restricts to the identity on~$D\simeq\C^\times$. The stabilizers on~$\zst$ are exactly~$D$, which acts trivially on all arrow spaces. By~\cite[Proposition~3.2]{X} the stack~$[\zst/G_{\rr}]$ classifies length-one sheaves on~$S$ and is~$S\times BD$. On the other hand it is~$[\zst/H]\times BD$, with the first factor an algebraic space since the action is free. Taking the sheaf of isomorphism classes in the faithfully flat topology identifies~$[\zst/H]$ with~$S$. In particular the quotient map $p_S:\zst\to S$ is an $H$-torsor. Thus $\zst$ is smooth as a scheme. Since the scalar splitting commutes with $T$, we obtain
\[
 [\zst/(G_{\rr}\times T)]\simeq [S/T]\times BD,
\]
where $T$ acts trivially on $BD$. Consequently
\begin{equation}\label{eq:scalar}
 H^*_{G_{\rr}\times T}(\zst)=M[t],\qquad t=c_1(\xi)=\sum_i \lambda_i\sum_{u=1}^{r_i}x_{iu}\,.
\end{equation}
The last expression for $t$ is restricted from $R_{\rr}$ to $\zst$. The ordinary odd cohomology of~$S$ vanishes by~\cite[proof of Proposition~4.2]{X}. Smooth duality and Lemma~\ref{lem:lift} give a finite free~$A$-basis of~$M$ lifting a basis of~$H^*(S)$. In particular the right side of~\eqref{eq:scalar} is free over~$A$.

Let~$v\in\HH_{\rr}$ be the class corresponding under reduction to~$[\Zpt]$, so~$\lambda_{\rr}(v)=q$. Restricting to~$U\times F_{\rr}$, reducing and using the fundamental class of the smooth~$\zst$ gives a map
\begin{equation}\label{eq:res}
 \sigma:\HH_{\rr}\longrightarrow M[t]\langle c-1\rangle,\qquad \sigma(v)=1\,.
\end{equation}
The shift follows from~\eqref{eq:point}. Let $\mathrm{res}:R_{\rr}\to M[t]$ be restriction to $\zst$ under~\eqref{eq:scalar}. Then
\[
 \sigma(a\,u)=\mathrm{res}(a)\sigma(u)
 \qquad(a\in R_{\rr},\ u\in\HH_{\rr}).
\]

\begin{lem}\label{lem:res}
The restriction~$R_{\rr}\to M[t]$ and the map~$\sigma$ are surjective. Moreover
\begin{equation}\label{eq:resker}
 \ker\sigma=\sum_{\aaV+\bbV=\rr,\ \theta(\aaV)>0}\HH_{\aaV}*\HH_{\bbV}\,.
\end{equation}
\end{lem}

\begin{proof}
At zero parameters the vertex Chern classes generate the coefficient target by~\cite[(5.4) and proof of Proposition~5.3]{X}. There the vertex bundles are~$\cT_i^\vee$ tensored with a common scalar line, whose first Chern class is a combination of the vertex Chern classes. The~$c_1(\cT_i^\vee)$ span~$H^2(S)$, and the square of an ample class spans~$H^4(S)$. This surjectivity is intrinsic, independent of the chosen splitting of~$D$. Since~$M[t]$ is bounded below, subtracting lifts of polynomials and inducting on degree gives surjectivity over~$A$. Multiples of~$v$ then prove the assertion for~$\sigma$.

The kernel specializes exactly since the target is free. The specialization of~$\sigma$ is the length-one restriction of~\cite[(4.2)--(4.3), Proposition~5.3]{X}. In dimension~$\rr$, semistability requires~$\theta(\dim N)\le0$ for every submodule~$N$. For nonzero proper submodules equality is excluded by the choice of~$\theta$. The open~$U\times F_{\rr}$ contains every semistable critical point~$(\diff f_{\rr}=0)$ by~\cite[Proposition~3.2]{X}, and the length-one sign is positive. Thus~\cite[Theorem~5.1, (5.1)]{X} gives~\eqref{eq:resker} at zero parameters. Each product on the right also lies in the equivariant kernel. A flag of the prescribed type would give a submodule of positive~$\theta$-weight even after forgetting the cut arrows, contrary to stability on~$U$. All factors of the specialized products lift by Lemma~\ref{lem:lift}, and the products commute with specialization by the relative flag construction. The right side thus surjects onto the kernel modulo~$A_+$, and induction on degree in this bounded-below kernel proves equality.
\end{proof}

\subsection{The character of the critical line}

In this subsection set $X=X_{\rr}$, $F_{\rm cut}=F_{\rr}$ and $\Rel=\Rel_{\rr}$. The critical equations on~$U\times F_{\rm cut}$ are~$\Rel(x)=0$ and~$(\diff\Rel_x)^\vee z=0$. The $c$ components of $\Rel$ generate the ideal sheaf of the smooth subscheme $\zst\subset U$ of codimension $c-1$. Their differentials therefore span its conormal bundle and have constant rank $c-1$ there. The critical locus is the total space of the kernel line $L$ in the equivariant exact sequence
\begin{equation}\label{eq:line}
 0\longrightarrow L\longrightarrow F_{\rm cut}\otimes\oo_{\zst}
 \xrightarrow{(\diff\Rel)^\vee} X^\vee\otimes\oo_{\zst}
 \longrightarrow\Omega^1_{\zst}\longrightarrow0\,.
\end{equation}
Its complement of the zero section consists precisely of simple critical representations, those with no nonzero proper submodule, by~\cite[Lemma~5.4]{X}.

\begin{lem}[Canonical linearization]\label{lem:det}
The character~$\det(Y_{\rr})$ of~$G_{\rr}\times T$ is trivial. The line~$L$ on~$\zst$ is the pullback of~$K_S$ with its natural~$T$-linearization.
\end{lem}

\begin{proof}
Triviality on~$G_{\rr}$ is the arrow balance in~\cite[proof of Lemma~5.4]{X}. To test the extra character take a fixed point~$p\in S^T$. Such a point exists by taking limits at zero successively along the factors~$\C^\times$ of~$T$. Properness provides the limits and commutativity preserves the preceding closed fixed loci. Choose~$x\in\zst$ over~$p$. For each~$\tau\in T$ there is~$g\in H$ with~$(g,\tau)x=x$.

Write~$P$ for the point module with matrices~$x$. The automorphism~$\gamma$ of~$B$ fixing the vertex idempotents and sending each noncut arrow~$\alpha$ to~$\chi_\alpha(\tau)^{-1}\alpha$ preserves the relations up to scalars by~\eqref{eq:weights}. The fixed-point equation says that~$g(bv)=\gamma(b)g(v)$ for~$b\in B$ and~$v\in P$. Transport by this automorphism and module identification acts by algebra automorphisms on the Yoneda algebra~$\Ext_B^*(P,P)$, whose multiplication is composition of extensions.

We compute the determinant of that action on a complex. Use the bimodule resolution of~\cite[Lemma~2.1, (2.2)]{X}, valid in the chosen order by~\cite[Proposition~2.2 and Lemma~2.4]{X}. Tensor it on the right with~$P$ and apply~$\Hom_B(-,P)$. This computes self-extensions by the three terms in degrees zero through two
\begin{equation}\label{eq:ext}
 \bigoplus_i\End(P_i)\longrightarrow X\longrightarrow F_{\rm cut}^\vee\,,
 \qquad P_i=\C^{r_i}\,,
\end{equation}
as in~\cite[(4.6)]{X}. For the semilinear lift of~$\gamma$ give the resolution generators for vertices, noncut arrows and relations the respective multipliers~$1,\chi_\alpha(\tau)^{-1},\chi_c(\tau)$. Indeed the arrow differential uses the arrow on either side, and the relation differential replaces one arrow in each path by its generator. Every resulting term has multiplier~$\chi_c(\tau)$ by~\eqref{eq:weights}. In the Hom complex each generator multiplier is inverted and the matrix is acted on by the target and inverse source changes of basis. More explicitly, the action on the three terms of~\eqref{eq:ext} is
\[
 \begin{aligned}
 A_i&\longmapsto g_iA_i g_i^{-1},\\
 X_\alpha&\longmapsto\chi_\alpha(\tau)g_jX_\alpha g_i^{-1}
                 &&(\alpha:i\to j,\ \alpha\notin C),\\
 D_c&\longmapsto\chi_c(\tau)^{-1}g_j D_c g_i^{-1}
                 &&(c:j\to i,\ c\in C).
 \end{aligned}
\]
Conjugation has determinant one, so the alternating determinant is
$\det(X)^{-1}\det(F_{\rm cut}^{\vee})=\det(Y_{\rr})^{-1}$ evaluated at $(g,\tau)$.

The ordinary tilting equivalence~\cite[(2.1)]{X} identifies the graded algebra of self-extensions with~$\Ext_S^*(k(p),k(p))$. It is the exterior algebra on its two-dimensional degree-one part. Indeed the sheaf extensions are supported at~$p$, and a Koszul resolution on two regular parameters computes the product there. Contractions by the two dual basis vectors anticommute with the differential, give a basis after augmentation in degree one, and anticommute with each other. Their composite evaluates nontrivially on the top generator. Thus multiplication identifies~$\bigwedge^2\Ext^1$ with~$\Ext^2$. This identification is preserved by every graded algebra automorphism. No equivariant tilting equivalence is needed. Degree zero is spanned by the identity, so the alternating determinant on cohomology is one. Canceling the boundary spaces gives the same value on the complex. Since~$\tau$ was arbitrary and the gauge determinant is trivial, the full character is trivial.

Taking determinants in~\eqref{eq:line} and in the tangent sequence of the torsor gives
\[
 L\simeq\det(Y_{\rr})\otimes K_{\zst},\qquad
 K_{\zst}\simeq p_S^*K_S\otimes\det(\operatorname{Lie}H)^\vee.
\]
The adjoint representation of $G_{\rr}$ has determinant one and removing the central scalar direction leaves it unchanged. The torus $T$ commutes with $H$, hence acts trivially on its Lie algebra. Both isomorphisms are equivariant and give the stated linearization.
\end{proof}

\subsection{All positive products}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
By Theorem~\ref{thm:shuffle}, only the vertex and rank dimensions can contribute indecomposables. In every proper nonzero subdimension of~$\rr$ only vertex letters occur. Hence all positive products in dimension~$\rr$ span precisely~$\sph_{\rr}$, since~$n\ge2$. By Lemma~\ref{lem:res} it suffices to compute~$\sigma(\sph_{\rr})$.

Write $L^\times=L\setminus\zst$ and $\rho_L:L\to\zst$ for the bundle projection. We show that restriction to simple modules corresponds under $\sigma$ to $(\rho_L|_{L^\times})^*$. As in~\cite[\S5.2, proof of Theorem~5.1]{X}, choose $c-1$ components $u_1,\dots,u_{c-1}$ of $\Rel_{\rr}$ whose differentials form a local conormal frame. By Nakayama's lemma they generate the ideal locally. Writing the last component as $\sum_{i=1}^{c-1}a_i u_i$ gives the normal form
\[
 v_i=z_i+a_i z_c,\qquad
 f_{\rr}=\sum_{i=1}^{c-1}u_i v_i,\qquad
 L=\{u_i=v_i=0\text{ for }1\le i<c\}
\]
in the resulting coordinates. The Milnor fiber of a nondegenerate quadratic form in~$2(c-1)$ variables gives a rank-one system on~$L$ shifted by~$-2(c-1)$ in our convention, with the zero function giving the same rule for~$c=1$. Equivariant contraction of the line pulls this system back from a local system $\mathcal L$ on $\zst$. Thus, viewing the cycles on their support $L$, integration gives
\[
 R(\rho_L)_!\big(\rho_L^*\mathcal L[-2(c-1)]\big)
  \simeq\mathcal L[-2c]\simeq\Q_{\zst}[-2c].
\]
The last isomorphism is dimensional reduction over $U$~\cite[Theorem~A.1 and \S A.2]{D}. The comparison is equivariant, so the system is constant also on the quotient. Smooth duality on the critical line identifies~$\sigma$ with ordinary cohomology on its base, normalized by~$\sigma(v)=1$. For an input of index $k$ in~\eqref{eq:hall} the ordinary degree is
\[
 2(\dim L-g_{\rr})-k+2(c-1)
 =2(\degp-c+1),\qquad \dim L=\dim X_{\rr}-c+2.
\]
The two identifications after integration differ at most by an automorphism of the constant rank-one system. Restriction to~$L^\times$ is then ordinary pullback.

Positive products vanish on simples because their flag projections miss that locus. The zero-section Thom map is multiplication by $c_1^{\cG_{\rr}}(L)=\eK$ by Lemma~\ref{lem:det}. Its exact sequence gives
\begin{equation*}
 \sigma(\sph_{\rr})\subseteq
 \ker\big(M[t]\longrightarrow H^*_{G_{\rr}\times T}(L^\times)\big)=\eK M[t]\,.
\end{equation*}
For the opposite inclusion multiply the fundamental classes of dimensions~$r_i\evec_i$ in an order obtained by successively removing sinks of~$Q'$. The flag is unique and the forbidden coordinates are precisely the cut arrows, each opposite a path of~$Q'$. Thus its polynomial is the Euler class of~$F_{\rr}$ of degree~$c$. Its image under~$\sigma$ has degree one after the shift is removed, so it is a rational multiple of~$\eK$. This multiple is nonzero since it specializes to~$(-1)^{c+1}c_1(K_S)$ by~\cite[Lemma~5.5, (5.5)]{X}, and~$K_S^{-1}$ is ample. By~\eqref{eq:coeff} and Lemma~\ref{lem:res}, all multiples by~$M[t]$ occur. This proves~\eqref{eq:rank}.

Finally, pass to the fraction field of~$A$ to calculate a determinant. The localization theorem~\cite[Theorem~3 and discussion after Lemma~4]{Br} applies to the compact smooth manifold~$S$ and a maximal compact torus of~$T$, with the same fixed set and equivariant cohomology. It identifies~$M$ over that field with the sum of the cohomologies of the fixed components over the field. On each~$F$ the restriction of~$\eK$ is~$\lambda_F+c_1(K_S|_F)$, whose second term acts nilpotently by degree. This gives~\eqref{eq:fixed} over the field and hence in~$A$. Taking the quotient by vertex words commutes with scalar extension by right exactness. Over a field the rank quotient vanishes exactly when multiplication by~$\eK$ on the specialized finite free module is surjective. By Theorem~\ref{thm:shuffle} this is exactly the condition for all dimensions to be spherical.
\end{proof}
If~$\Delta=0$, the cokernel of multiplication by~$\eK$ survives over~$\fr A$, so its parameter annihilator is zero. Otherwise $m_\eK$ is bijective over this field, so $\eK^{-1}=m_\eK^{-1}(1)$ exists in $M\otimes_A\fr A$ and
\begin{equation}\label{eq:den}
 \Ann_A(M/\eK M)=\{a\in A:a\cdot 1\in\eK M\}
 =\{a\in A:a\eK^{-1}\in M\}\,.
\end{equation}
Indeed, killing the unit kills the entire quotient algebra. Since $A$ is a unique factorization domain, writing $\eK^{-1}=\sum_j (p_j/q_j)m_j$ in an $A$-basis $(m_j)$ with $\gcd(p_j,q_j)=1$, we may take $b=\operatorname{lcm}_j q_j$. When $\Delta=0$ take $b=0$.
\section{The exact power in each dimension}\label{sec:power}

The parameters taking the point class into the spherical subalgebra form the ideal $(b)$. To explain the powers of this ideal in larger dimensions, we separate the roots into blocks. A vertex word then gives a vertex word in every block, up to factors joining different blocks. We use the block translations of~\cite[\S15.1 and Lemmas~15.2--15.3]{X} to remove these factors. To force a particular assignment of roots before translating, we multiply the inputs by interpolation polynomials.

Write~$J_{\dd}=\lambda_{\dd}(\HH_{\dd})$ and identify~$\sph_{\dd}$ with its image in~$R_{\dd}$. Fix an ordered list~$\dd^1,\ldots,\dd^h$ of nonzero dimensions summing to~$\dd$. Put the labeled roots in disjoint blocks~$X^j$ of those dimensions, with~$X_i^j$ the roots at vertex~$i$. Restricting symmetry to permutations within blocks gives an inclusion
\begin{equation*}
 R_{\dd}\ \subseteq\ R'=\bigotimes_{j=1}^h R_{\dd^j}\,,
 \qquad
 D'=\prod_{j<l}\prod_i\prod_{x\in X_i^j,\,y\in X_i^l}(y-x)\in R'\,.
\end{equation*}
All tensor products here are over~$A$. Write~$N\subset R'$ for the image of~$\bigotimes_j\sph_{\dd^j}$. It is an ideal since each factor is an ideal by the coefficient formula~\eqref{eq:coeff}. We need no injectivity for this last tensor product.

\begin{lem}[Separation of blocks]\label{lem:blocks}
In this notation~$D'\sph_{\dd}\subset N$. If~$a\in A$ satisfies~$aJ_{\dd}\subset\sph_{\dd}$, then for any~$f_j\in J_{\dd^j}$ invariant under common translation of all roots of its block,
\begin{equation}\label{eq:tensor}
 a\prod_{j=1}^h f_j(X^j)\in N\,.
\end{equation}
\end{lem}

\begin{proof}
Expand a vertex word and first prescribe the output block of every letter. For each such prescription the denominators joining distinct blocks multiply to~$\pm D'$, with sign determined by the positions and colors of the letters. After clearing them, expand the numerator joining different blocks into monomials in the variables at the letter positions. Each monomial just raises the input powers. The remaining sums over assignments of roots to positions within each block are independent vertex words, in their original relative orders. This proves the inclusion.

For the second assertion use the shuffle of the~$f_j$ with a polynomial multiplier on each input. In variables~$U^j$ for that input take the multiplier
\begin{equation*}
 L_j(U^j)=\prod_i\prod_{u\in U_i^j}\prod_{l\ne j}\prod_{y\in X_i^l}(u-y)\,.
\end{equation*}
Here the output variables in the coefficients are initially independent of the inputs. Expanding each~$L_j$ gives a sum of symmetric input polynomials with coefficients in~$R'$. The input ideals are closed under these polynomials. Thus after evaluation at the output roots, the decorated shuffle belongs to~$R'J_{\dd}$. Multiplication by~$aD'$ puts it in~$N$.

Every assignment other than~$U^j=X^j$ for all~$j$ has a zero multiplier. For the surviving assignment the denominator is~$D'$. Hence
\begin{equation}\label{eq:isolate}
 a\prod_j f_j(X^j)\prod_j L_j(X^j)
 \prod_{j<l}\prod_{\alpha:i\to i'}\prod_{x\in X_i^j,\,y\in X_{i'}^l}(y-x+w_\alpha)\in N\,.
\end{equation}
Replace every root of block~$j$ by itself plus~$jz$, with~$z$ an indeterminate. This substitution takes~$N$ to~$N[z]$ because the kernels within a block are unchanged and the translated vertex inputs are polynomials in~$z$. Each factor outside~$a\prod_j f_j$ in~\eqref{eq:isolate} has nonzero integral leading coefficient in~$z$. The~$f_j$ are unchanged. The highest prescribed coefficient gives~\eqref{eq:tensor} after division by a nonzero rational number.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:power}]
Write~$k=k(\dd)$. Each word of dimension~$\dd$ in Theorem~\ref{thm:shuffle} uses at most~$k$ point letters. By Theorem~\ref{thm:rank}, multiplication by~$b$ takes every point letter into~$\sph_{\rr}$. Distributing these factors among the letters gives~$b^kJ_{\dd}\subset\sph_{\dd}$. This also finishes the case~$k=0$.

Let~$k>0$ and suppose~$aJ_{\dd}\subset\sph_{\dd}$. Choose~$k$ blocks of size~$\rr$ and split the remainder into individual vertex letters. The point polynomial~$q$ is invariant under common translation. Indeed, tensoring all vertex spaces with the same line acts trivially on the arrow space and the point locus, while adding the Chern class of the line to every root. Apply Lemma~\ref{lem:blocks} with~$f_j=q$ on the rank blocks and~$1$ on the others. Set the remaining singleton roots equal to zero. We obtain
\begin{equation}\label{eq:powerlower}
 a\,q^{\otimes k}\ \in\ \im\big(\sph_{\rr}^{\otimes k}\to J_{\rr}^{\otimes k}\big)\,.
\end{equation}
Indeed, Theorem~\ref{thm:shuffle} splits~$J_{\rr}\subset R_{\rr}$ over~$A$, so membership can be tested inside~$R_{\rr}^{\otimes k}$.

By the rank restriction of Section~\ref{sec:rank}, followed by evaluation at~$t=0$, there is an~$A$-linear map~$J_{\rr}\to M$ sending~$q$ to~$1$ and~$\sph_{\rr}$ into~$\eK M$. Consequently
\begin{equation}\label{eq:puretensor}
 a\,1^{\otimes k}\in\im\big((\eK M)^{\otimes k}\to M^{\otimes k}\big)\,.
\end{equation}
If~$b=0$, the algebra~$M/\eK M$ is nonzero over~$\fr A$ by the determinant criterion. Its unit has nonzero tensor power over that field. Reducing each factor of~\eqref{eq:puretensor} modulo~$\eK$ therefore gives~$a=0$.

Otherwise~$\eK$ is invertible in $M\otimes_A\fr A$. Over this field, multiplying each factor of~\eqref{eq:puretensor} by~$\eK^{-1}$ gives
\begin{equation*}
 a(\eK^{-1})^{\otimes k}\in M^{\otimes k}\subset M^{\otimes k}\otimes_A\fr A\,.
\end{equation*}
Write~$\eK^{-1}=\sum_j c_j m_j$ in an~$A$-basis~$(m_j)$ of~$M$. The coefficient of~$m_j^{\otimes k}$ is~$a c_j^k$, which must belong to~$A$. The least common multiple of the reduced denominators of the~$c_j$ is~$b$ up to a unit, by~\eqref{eq:den}. Thus~$b^k\mid a$ by unique factorization.
\end{proof}
\section{Taylor tests on shifted diagonals}\label{sec:jets}

We first identify the ideal near one center. This also explains how to compute the test spaces. We then show that a polynomial satisfying every proper-block test can fail membership only at finitely many points in the space of root differences.

\subsection{Retaining arrow entries}

Write $D_{\dd}=A[x_l:l\text{ a label}]$ and $I_{\dd}=J_{\dd}D_{\dd}$ for the ideal in labeled roots. Averaging gives $I_{\dd}\cap R_{\dd}=J_{\dd}$. Restriction to the diagonal torus of $G_{\dd}$ identifies $I_{\dd}$ with the image of the corresponding pushforward. Indeed the change of group factors through a Borel subgroup by a flag bundle and an affine bundle. The flag bundle formula gives free extension of scalars, compatible with closed pushforward, as in~\cite[Lemma~11.3]{X}. In particular the labeled comparison is injective. For $\dd=\mathbf 0$ the rings $D_{\dd},R_{\dd}$ and the ideals $I_{\dd},J_{\dd}$ all equal $A$. Assume henceforth that $|\dd|>0$. The labeled image is extended from the ring of root differences. To see this, split off the common scalar by fixing one diagonal entry to one. The scalar acts trivially on the spaces and equations, so it supplies just a polynomial variable. We may take the mean as that variable.

We will use two facts about restriction to a coordinate subspace $V$ of the noncut space. Work with the diagonal group times $T$. Denote by $I(V)$ the image for $Z_{\dd}\cap V$ inside $V$, in the same coefficient ring. If $e$ is the product of the weights of the discarded coordinates, then
\begin{equation}\label{eq:sandwich}
 e I(V)\subseteq I_{\dd}\subseteq I(V).
\end{equation}
Indeed closed pushforward from $V$ multiplies by $e$. Conversely a polynomial in $I_{\dd}$ restricts to zero off $Z_{\dd}$ by the exact sequence for closed supports and smooth duality. Restrict further to $V\minus Z_{\dd}$ and apply that sequence on $V$. The two coefficient rings identify by restriction. Also, pushforward on the equation loci becomes an isomorphism after inverting $e$. On the complement of the retained locus stratify by the first nonzero discarded coordinate. Its character gives a line with a nowhere vanishing section on that stratum. Thus $e$ kills the homology of each stratum and localization proves the assertion.

For a full-block center $\nu$ retain precisely the noncut coordinates with $\nu_m-\nu_l+w_\alpha=0$. Let $e_\nu$ be the discarded product in the coordinates $x_l=\tau+\nu_l+y_l$, where $\tau$ is the full mean. Its constant term in $y$ is nonzero in $A$. Extend $L_\nu$ to the full labeled ring in these coordinates and denote the result by $\widetilde L_\nu$.

\begin{lem}\label{lem:liftquiver}
For this subspace $V$ we have $I(V)=\widetilde L_\nu$. The ordinary comparison for the split quiver in its indicated dimension is injective.
\end{lem}
\begin{proof}
Along a retained path the offset changes by minus the sum of the weights. Hence an equation for a cut arrow can have nonzero entries only at the endpoints of a retained copy of that arrow, since the relation has the opposite weight. There it gives exactly the derivative of $W_\nu$ at that copy. This identifies the retained equation locus with the split one, including the possibility of zero equations.

Subtract one fixed offset from all offsets. The resulting differences are integral characters by the tree equations. Multiply the diagonal change of basis at each label by the corresponding character of $T$. Under this change of torus coordinates all retained entries have zero auxiliary weight and the old differences become $y_m-y_l+\nu_m-\nu_l$. Splitting off the scalar, applying the flag formula at the split vertices and adjoining the now trivial $T$ proves the ideal identity.

After inversion of $e_\nu$ the retained comparison is injective by the pushforward isomorphism above and Theorem~\ref{thm:shuffle}. Before inversion the retained source is the ordinary diagonal source with polynomial parameters adjoined. In the new coordinates the top part of $e_\nu$ in parameter degree is a nonzero scalar polynomial in the parameters alone, namely the product of the discarded weights at $y=0$. Consequently multiplication by $e_\nu$ is injective on this source, by taking highest parameter degrees. This proves injectivity before inversion and then for $G_\nu$ by faithful freeness.
\end{proof}

The split quiver is finite and loopless and has a cut. Thus~\cite[Theorem~14.6 and (14.8)]{X} applies. Its order is the top degree of the socle in the centered invariant quotient $B_\nu/L_\nu$ and it gives exactly the bound in Theorem~\ref{thm:jets}. For a singleton the ideal is the unit ideal.

\paragraph{Computing the spaces.}
For a block of dimension $\bbV$ consider the finite set of shapes $\mathbf s=(\dd^1,\dots,\dd^l)$ of total dimension $\bbV$ from Section~\ref{sec:intro}. Write $X^a$ for the roots assigned to letter $a$, $H_{\mathbf s}=\prod_{a=1}^l\Weyl_{\dd^a}$ and $\operatorname{Sh}_{\mathbf s}$ for the iterated product~\eqref{eq:shuffle} on $\bigotimes_{a=1}^l R_{\dd^a}$. For $\beta\in\N^{\Omega_{\bbV}}$ write $x^\beta=\prod_{(i,u)\in\Omega_{\bbV}}x_{iu}^{\beta_{iu}}$. Form the finite list
\[
 \mathcal D_{\bbV}=\left\{
 \operatorname{Sh}_{\mathbf s}\left(
   \frac1{|H_{\mathbf s}|}\sum_{\pi\in H_{\mathbf s}}\pi(x^\beta)
      \prod_{a:\,\dd^a=\rr}q(X^a)\right):
 \ \sum_a\dd^a=\bbV,\quad 0\le\beta_{iu}< b_i
 \right\}.
\]

These polynomials generate $J_{\bbV}$ as an ideal. Indeed each input root at $i$ satisfies the monic polynomial $\prod_{u=1}^{b_i}(z-x_{iu})\in R_{\bbV}[z]$. Reduce powers by these equations and average over the input permutations. Output coefficients pull through the shuffle by~\eqref{eq:shuffle}. This proves the assertion by Theorem~\ref{thm:shuffle}. The same power reduction for the five initial models occurs in~\cite[Corollary~24.4, (24.10)]{X}. For the recursion by the last factor in arbitrary rank see~\cite[Corollary~24.7]{X}.

Fix $\nu\in\mathcal C_L$ and identify $L$ with $\Omega_{\bbV}$ by a color-preserving bijection. In each $g\in\mathcal D_{\bbV}$ put $x_l=\nu_l+y_l$ with $\sum_{l\in L}y_l=0$. Choose a basis $\mathbf t=(t_1,\dots,t_{s_T})$ of $A_1$ and expand
\[
 g(\nu+y)=\sum_{\gamma\in\N^{s_T},\,k\ge0}\mathbf t^\gamma g_{\gamma,k}(y),
 \quad g_{\gamma,k}\in(B_\nu)_k,\qquad
 L_\nu=(g_{\gamma,k}:g\in\mathcal D_{\bbV},\ \gamma\in\N^{s_T},\ k\ge0).
\]
The right inclusion of~\eqref{eq:sandwich} and averaging over $\Gamma_\nu$ put all these pieces in $L_\nu$. Conversely for homogeneous $h\in L_\nu$ write $e_\nu h$ in the translated generators with labeled polynomial coefficients, using the left inclusion and setting the mean to zero. The piece of degree $\degp h$ in $y$ on the left is $e_\nu(0)h$. Extract any parameter monomial with nonzero coefficient in $e_\nu(0)$ and average the multipliers over $\Gamma_\nu$. This expresses $h$ in the proposed ideal. Thus all the spaces up to $M_\nu$ can be computed by polynomial multiplication and rational row reduction. For a direct computation of the socle let $\mathcal T_\nu$ be the elementary symmetric functions of positive degree in each class of equal color and offset, modulo the mean constraint. Discard zero generators. The remaining set, still denoted by $\mathcal T_\nu$, generates $\mathfrak n_\nu$. With $\bar B=B_\nu/L_\nu$ one has
\[
 ((L_\nu:\mathfrak n_\nu)/L_\nu)_k
  =\bigcap_{e\in\mathcal T_\nu}\ker\big(\bar B_k\xrightarrow{\ \cdot e\ }
                         \bar B_{k+\degp e}\big).
\]
For a generator of degree $j$ one computes the target spaces through degree $M_\nu+j$ by the same polynomial operations.

\subsection{Proof and sharpness of the tests}

\begin{proof}[Proof of Theorem~\ref{thm:jets}]
We adapt the localization and induction of~\cite[Proposition~14.3 and Lemma~14.7]{X}. For every block $L$, retain just its internal noncut entries, setting all others to zero. The relations have positive path length, so the equation locus here is exactly the one for $L$. By~\eqref{eq:sandwich}, membership implies membership in each block ideal extended by the outside variables. Applying Lemma~\ref{lem:liftquiver} and the same inclusion inside the block gives every Taylor condition in every degree. In passing from labeled coefficients to $B_\nu$ we average over $\Gamma_\nu$.

For sufficiency work over $K=\fr A$. It suffices to prove membership there, since $R_{\dd}/J_{\dd}$ is free over $A$ by Theorem~\ref{thm:shuffle}. We use the same notation after extension to $K$. Induct on the number of labels, the empty and singleton cases being immediate. On every proper nonempty block the coefficients of $f$ in the outside variables satisfy its tests. By induction $f$ belongs to the extended block ideal.

In the labeled ring over $K$, consider a prime and join two labels whenever the full weight of a noncut entry between them belongs to the prime. If this graph is disconnected, retain all noncut entries internal to its components. The discarded product is a unit at the prime. Write $L_1,\ldots,L_r$ for the components. The equation locus is the product of the component loci since matrix multiplication preserves block diagonality. Let $I_{L_i}$ be the extended ideal on $L_i$. In particular the product of their extended ideals lies in $I(V)$ by exterior products over the common torus base. Equivalently, one may pull back the supported classes to the product space and cup them with supports in the intersection. Over $K$ the intersection of the extended component ideals equals their product, by splitting each polynomial ring as its ideal plus a vector space complement and tensoring over $K$. With $\mathfrak p$ the prime in question, the argument gives
\[
 f\in\bigcap_{i=1}^r I_{L_i}=\prod_{i=1}^r I_{L_i}\subseteq I(V),
 \qquad e\notin\mathfrak p,\qquad f/1\in (I_{\dd})_{\mathfrak p}
\]
by~\eqref{eq:sandwich}.

If the graph is connected, a spanning tree forces the centered roots to equal some $\nu$ modulo the prime. More precisely, expand $f$ in the mean and consider each coefficient in the centered labeled quotient by $I_{\dd}$. Its class has support only at those finitely many centers. Indeed one may extend any prime of the centered ring to the polynomial ring in the mean, or run the preceding argument on each coefficient since the component ideals are extended from differences. At $\nu$, by~\eqref{eq:sandwich} and Lemma~\ref{lem:liftquiver}, the local ideal is the extension of $L_\nu$. If the local class is nonzero, the radical of its annihilator is the maximal ideal. Each generator of this ideal then has a power killing the class, so a power of the entire ideal kills it.

Translate by $\nu$. Each coefficient under consideration is $\Gamma_\nu$-invariant. In the homogeneous labeled quotient, localization at the origin is injective, since multiplication by a polynomial with nonzero constant preserves the lowest nonzero degree. Thus a power of the positive-degree ideal already kills the translated class modulo $\widetilde L_\nu$ before localization. By averaging, each homogeneous part gives a class in $B_\nu/L_\nu$ over $K$ killed by a power of $\mathfrak n_\nu$. Any nonzero such part can be multiplied into a nonzero socle class of at least its degree, by using the last nonzero power acting on it. All degrees through $s_\nu$ vanish by the tests. Hence the local class is zero. This proves sufficiency at every prime and averaging returns to the symmetric ideal. Permuting labels proves the orbit assertions.

For sharpness fix a full-block center with $s_\nu\ge0$. Work first over $K$ and take a homogeneous representative $h$ of a nonzero socle class of degree $s_\nu$. In the centered labeled ring the class of $e_\nu h$ modulo $I_{\dd}$ is supported at $\nu$ by~\eqref{eq:sandwich}, since $\mathfrak n_\nu$ has radical the origin after extension in $y$ (all elementary symmetric functions vanish). It is nonzero there and starts in degree $s_\nu$ modulo $L_\nu$, by the nonzero constant of $e_\nu$. Writing the centered roots as $z_l=x_l-\tau$, form the orbit sum
\[
 f_\nu(z)=\sum_{\pi\in\Weyl_{\dd}/\Gamma_\nu}
    \pi\!\left(e_\nu(z-\nu)h(z-\nu)\right).
\]
Here $e_\nu$ and $h$ are written in the transverse variables $y$, and $\pi$ permutes the labeled variables $z_l$. This is well defined since $e_\nu h$ is invariant under $\Gamma_\nu$. Distinct cosets have disjoint supports in the quotient. At each other center a locally zero class is zero modulo the translated homogeneous ideal in all degrees, by the same lowest-degree argument.

The resulting polynomial passes every proper-block test. Indeed its class maps to a finitely supported class in each centered proper-block quotient. That quotient is a polynomial extension in at least one free difference, for instance the difference of an outside root and the block mean. It has no such nonzero class, since a monic polynomial in that variable kills every class supported on finitely many $K$-points. The orbit sum therefore passes all the asserted lower tests and fails in order $s_\nu$ at the chosen orbit. Clearing parameter denominators gives a witness over $A$, since the test spaces are extended from rational vector spaces.
\end{proof}
\begin{cor}[Specialization to a field]\label{cor:field}
For any homomorphism $\phi:A\to k$ to a field, the image of $\HH_{\dd}\otimes_A k$ in $R_{\dd}\otimes_A k$ is described by~\eqref{eq:jets} with coefficients in $k$, forming the centers, split vertices and arrows \emph{after} applying $\phi$ to the weights. The orders and their sharpness are given by the same rule.
\end{cor}
\begin{proof}
The characters whose first Chern classes map to zero form a saturated subgroup of the character lattice, since $k$ has characteristic zero. Take the subtorus $T'$ with this character quotient, using a basis adapted to that subgroup. Then $\phi$ factors through $H^*(BT')$, and the remaining map is injective on its rational degree-one space. The image for $T'$ is the specialized image by~\eqref{eq:image}, since restriction of the point cycle between Borel constructions gives the same equivariant class for the subgroup. Thus we may start with $T'$.

No further linear coincidence of offsets or arrow weights occurs in $k$. In particular every discarded product at its center still has nonzero constant term. The inclusions~\eqref{eq:sandwich} for the split ideals, the restriction to a single block and the inclusion of the product of component ideals multiplied by the cross Euler factors are polynomial inclusions. They persist for the ideals generated by the specialized polynomials. These were all the geometric inputs to the induction over $\fr A$ and to the orbit witnesses. Applying the argument directly over $k$ proves the result. No flatness of $k$ over the parameter ring is needed.
\end{proof}
\section{Presentations over the parameter ring}\label{sec:relations}

\subsection{A single multiplier}

\begin{proof}[Proof of~\eqref{eq:onefactor}]
The first two rules in~\eqref{eq:rules} follow directly from the shuffle. There are no loops. Evaluation of $a\tau_{\dd}^{\rm ord}$ for a labeled coefficient $a$ gives
\[
 \Phi_{\dd}\,\frac{\operatorname{Alt}_{\dd}(a)}{V_{\dd}},
 \qquad
 \operatorname{Alt}_{\dd}(a)=\sum_{\pi\in\prod_i\Weyl_{d_i}}
                    \operatorname{sgn}(\pi)\,\pi(a).
\]
In particular the last rule evaluates correctly. Multiplying any of the rules by a symmetric polynomial on its labels preserves the span of the rules of that type. For the first rule this uses the symmetry of the coefficient in the two equal-color variables. In a larger word, separate the variables of this segment from the rest and expand the output polynomial in separately symmetric tensors. Thus $\mathcal K_{\dd}$ is an $R_{\dd}$-submodule. Evaluation is $R_{\dd}$-linear.

For a decorated word $v$ of shape $(\dd^1,\ldots,\dd^l)$ write $a$ for its coefficient, $q_j$ for $q$ on a point input and $1$ otherwise. Let $N$ be the product of all arrow factors from earlier to later inputs, with labels in occurrence order. Set $V_j=V_{\dd^j}$ on input $j$ and $h_j=h_{\dd^j}$. Then
\begin{equation}\label{eq:alt}
 V_{\dd}\,\operatorname{ev}_{\mathcal F}(v)=
 \operatorname{Alt}_{\dd}\left(aN\prod_{j=1}^l\frac{q_jV_j}{h_j}\right).
\end{equation}
Indeed $V_{\dd}$ divided by the within-input Vandermondes is the denominator for the ordered assignment. Antisymmetrizing sums over the assignments, counting each $\prod_j h_j$ times.

We will prove the congruence
\begin{equation}\label{eq:sort}
 \Phi_{\dd}v\equiv
 \frac{V_{\dd}\operatorname{ev}_{\mathcal F}(v)}{h_{\dd}}\,\tau_{\dd}^{\rm ord}
 \pmod{\mathcal K_{\dd}} .
\end{equation}
First use the factors of $\Phi_{\dd}$ internal to each point input to replace it by its ordered vertex word. The remaining product is separately symmetric on the original inputs, so it may be expanded before this step. The replacements supply $\prod_j q_jV_j/h_j$. Sort the resulting vertex word by adjacent swaps of inverted colors, preserving the order of equal colors as in~\cite[(19.4)]{X}. Each inverted pair comes from different original inputs and crosses exactly once. The second rule trades the factor in $\Phi_{\dd}$ for that pair for the arrow product in its original order. Pairs already in order retain precisely their original arrow products. Thus the final coefficient is the argument of $\operatorname{Alt}_{\dd}$ in~\eqref{eq:alt}. The first rule identifies the coefficient on the sorted word with its alternating projection, namely its alternating sum divided by $h_{\dd}$. This proves~\eqref{eq:sort}.

Every relation therefore lies in the ideal quotient. Conversely the image of any element of that quotient is killed by $\Phi_{\dd}$. Each factor is monic in the head root and hence regular even after arbitrary coefficient change. This proves equality over any such ring, using Theorem~\ref{thm:shuffle} to identify the target.
\end{proof}

In particular one need not test all powers of a multiplier. For fixed $\dd$ each word shape is finite over $R_{\dd}$ by the monic reductions in Section~\ref{sec:jets}. For the local rules with surrounding words the same reductions apply to the polynomial decorations, keeping the indicated kernel or Vandermonde factors fixed. Thus~\eqref{eq:onefactor} is a module computation over a polynomial ring. We next remove both the ideal quotient and the redundant point letters.

\subsection{Ordinary two-sided relations}

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{thm:present}]
At zero parameters the chosen letters form a basis of the positive part modulo products of two positive-dimensional classes by Theorem~\ref{thm:rank}. They generate, by induction on the sum of the vertex dimensions. The decorations can also be found by linear algebra. For the scalar $t$ take~\eqref{eq:scalar}. Lift a basis of the divisor quotient by linear forms in vertex sums using the surjection in Lemma~\ref{lem:res}, and multiply these lifts and $1$ by the scalar powers. Alternatively choose a basis directly among symmetrized monomial decorations of $q^0$ modulo vertex words in each degree.

For fixed $\dd$ the number of shapes is finite. The correction term in~\eqref{eq:shift} is fixed on a shape and the indices $k,j$ of the letters are nonnegative, so shuffle degrees are bounded below and each degree has finitely many words. Evaluation respects the degree by~\eqref{eq:shuffle}. The product degree has the additional bilinear shift between the two dimensions, so the product of two homogeneous elements is still homogeneous. We give the matrices explicitly.

\paragraph{Columns and pivots.}
For each $\dd$ and $l\in\Z$, form the rational matrix
\[
 C_{\dd,l}=\big([x^\beta]\operatorname{ev}_{\mathcal P}^0(v)\big)_{\beta,v},
 \qquad \beta\in\N^{\Omega_{\dd}},\quad \sum_{a\in\Omega_{\dd}}\beta_a=l .
\]
Here $[x^\beta]$ extracts the coefficient of $\prod_a x_a^{\beta_a}$, and the columns are the ordered words of bidegree $(\dd,l)$ from Section~\ref{sec:intro}. For $l<0$ there are no rows. The pivot columns are indexed by $\mathcal U_{\dd,l}$. Their weighted evaluations, over all $l$, are an $A$-basis of $J_{\dd}$. Indeed the specializations are a basis of $J_{\dd}^0$ inside the ambient ring by Theorem~\ref{thm:shuffle}. Lifting gives spanning by induction on degree, since the difference after lifting belongs to $A_+J_{\dd}$. A putative dependence in lowest parameter degree would give, for each parameter monomial of that degree, a rational dependence of the original columns. This also proves surjectivity of $\operatorname{ev}_{\mathcal P}$. No generator can be dropped, by the zero-parameter indecomposables.

\paragraph{Relations at zero parameters.}
Let $D_{\dd,l}=\ker C_{\dd,l}=(I_0)_{\dd,l}$. For a single letter $x$ of dimension $\aaV$ and degree $t_x$ put $\bbV=\dd-\aaV$ when $\aaV\le\dd$ componentwise. Then the subspace of consequences of relations in smaller dimensions is
\[
 B_{\dd,l}=\sum_{x:\,\aaV\le\dd}
 \left(xD_{\bbV,l-t_x+\chi_Q(\aaV,\bbV)}
             +D_{\bbV,l-t_x+\chi_Q(\bbV,\aaV)}x\right).
\]
Thus $D_{\dd,l}/B_{\dd,l}=(N_0)_{\dd,l}$. It suffices to use one outside letter, since the zero-parameter kernel is an ideal. The shape bound allows only finitely many degrees in smaller dimensions and finitely many outside modes. The inner degree can be larger than the total degree because the shift can be negative. Choose representatives $r$ for a basis of $D_{\dd,l}/B_{\dd,l}$ by extending a basis of $B_{\dd,l}$ with independent null vectors. This step uses only the matrices $C$. One may restrict the search for representatives to the sublist of words with at most three point letters. Their null vectors suffice for the extension by~\cite[Theorem~1.4]{X}. Indeed the reductions of the point letters lift a basis of the rank quotient. Changing that basis is an invertible linear substitution, and changing its lifts adds vertex expressions, so the point-count filtration is preserved in both directions. Taking homogeneous pieces preserves it as well.

\paragraph{The relations.}
For a chosen $r\in (I_0)_{\dd,l}$ start with $g_1=\operatorname{ev}_{\mathcal P}(r)$. Fix any basis of $A_1$ and write $[m]g$ for the coefficient of a parameter monomial $m$ in $g$. For $1\le j\le l$ solve and update by
\[
 \begin{aligned}
 {}[m]g_j&=\sum_{v\in\mathcal U_{\dd,l-j}} c_{m,v}\,\operatorname{ev}_{\mathcal P}^0(v)
             &&(\degp m=j),\\
 g_{j+1}&=g_j-\sum_{\degp m=j}m
       \sum_{v\in\mathcal U_{\dd,l-j}}c_{m,v}\operatorname{ev}_{\mathcal P}(v).
 \end{aligned}
\]
The resulting element of $\ker\operatorname{ev}_{\mathcal P}$ is
\begin{equation}\label{eq:ordinaryrel}
 r-c(r)=r-\sum_{j=1}^l\ \sum_{\degp m=j}
         m\sum_{v\in\mathcal U_{\dd,l-j}}c_{m,v}v .
\end{equation}
Indeed $g_1\in A_+J_{\dd}$. In the weighted pivot basis, $g_j\in A_+^j J_{\dd}$ implies that its parameter-degree $j$ coefficients lie in the indicated rational span. The solution is unique and the update lies in $A_+^{j+1}J_{\dd}$. Thus $g_{l+1}=0$ for $l\ge1$. For $l\le0$ the initial remainder is zero since it has positive parameter order and total degree $l$.

Let $\mathcal I=\ker\operatorname{ev}_{\mathcal P}$. The free target over $A$ gives
\[
 \mathcal I/A_+\mathcal I\simeq\ker\operatorname{ev}_{\mathcal P}^0,\qquad
 \frac{\mathcal I}{A_+\mathcal I+\mathcal P_+\mathcal I+\mathcal I\mathcal P_+}
 \simeq\bigoplus_{\dd,l} D_{\dd,l}/B_{\dd,l}.
\]
The chosen differences reduce to a basis in the second isomorphism. They generate the kernel by induction first on dimension size and then on shuffle degree in that dimension. Products with nonempty words use smaller dimensions, and positive parameter multiples use smaller degrees. The same basis proves minimality. Tensoring the presentation with any $A$-algebra gives the claimed base change. In fact the pivot words remain a module basis after this change.
\end{proof}

\subsection{How many point letters?}

Let $\ell_y(v)$ count the letters $y_{n,\alpha}$ in a word $v$, and put
\[
 F_j\mathcal P=\operatorname{span}_A\{v:\ell_y(v)\le j\},\qquad
 F_j\mathcal I=\mathcal I\cap F_j\mathcal P\qquad(j\in\Z).
\]
Let $\mathcal N$ be the module of relations modulo consequences of relations in smaller dimensions. Explicitly,
\[
 \mathcal N=\frac{\mathcal I}{\mathcal P_+\mathcal I+\mathcal I\mathcal P_+},
 \quad F_j\mathcal N=\im(F_j\mathcal I\to\mathcal N),\quad
 \operatorname{gr}_j\mathcal N=F_j\mathcal N/F_{j-1}\mathcal N.
\]
Use the same filtration on $N_0$ with $I_0$ in place of $\mathcal I$.

\begin{cor}\label{cor:width}
The ideal $\mathcal I$ cannot be generated by relations with at most two point letters per word. For every $j\ge2$ one has
\[
 b\,\operatorname{gr}_j\mathcal N=0 .
\]
In dimension $3\rr$ reduction induces a surjection onto a nonzero space,
\[
 \big(\operatorname{gr}_3\mathcal N\big)_{3\rr}\otimes_A(A/A_+)
 \twoheadrightarrow (\operatorname{gr}_3 N_0)_{3\rr}\ne0.
\]
\end{cor}
\begin{proof}
The first assertion follows by reduction to~\cite[Theorem~1.4]{X}. In dimension $3\rr$ the third filtration step already contains every word. Reduction of relations is onto, and reduction sends the second step into the ordinary second step. Hence there is a surjection on the indicated quotients. The ordinary third quotient in that dimension is nonzero by~\cite[Theorem~20.3]{X}, using the filtered change of letters above.

By Theorem~\ref{thm:rank}, for every point letter $y=y_{n,\alpha}$ there is a vertex expression $v_y$ such that $by-v_y\in\mathcal I$. Multiply a relation in step $j$ by $b$. In each term with exactly $j$ point letters use this identity on one of them. The change is a multiple of a relation with a nonempty word on at least one side, since $j\ge2$. The remaining relation is in step $j-1$.
\end{proof}

For the mixed, quadratic and cubic families in~\cite[Theorem~20.1]{X} the dimensions are $\rr+\evec_i,2\rr,3\rr$. Any homogeneous correction in these dimensions has at most one, two and three point letters respectively. For the pure vertex relations in that theorem the dimensions are unrestricted. More precisely, put $W_j=\operatorname{ev}_{\mathcal P}(F_j\mathcal P)$. A zero-parameter vertex relation $r$ has a lift using at most three point letters if and only if $\operatorname{ev}_{\mathcal P}(r)\in A_+W_3$, viewing $r$ as the same formal word combination over $A$. Indeed any such lift differs from $r$ by an element of $A_+F_3\mathcal P$. Conversely if $\operatorname{ev}_{\mathcal P}(r)=\sum_i a_i\operatorname{ev}_{\mathcal P}(v_i)$ with $a_i\in A_+$ and $v_i\in F_3\mathcal P$, then $r-\sum_i a_i v_i$ is a lift. Theorem~\ref{thm:shuffle} only gives $\operatorname{ev}_{\mathcal P}(r)\in A_+\HH$. The presentation~\eqref{eq:ordinaryrel} allows the corrections to use up to $k(\dd)$ point letters.
\section{Wheel conditions for the five toric quivers}\label{sec:wheels}

\subsection{The tilings}\label{sec:tilings}

We first verify the hypotheses for the two face theorems. The tilting presentations and the vanishing in~\eqref{eq:surface} follow from~\cite[Proposition~22.1 and proof of Theorem~23.1]{X}, using the matrix test of its Proposition~2.2. The rank vector is $\rr=\delta=(1,\ldots,1)$. We return to the initial vertex orders for the tables. The descending cuts in row order are $ghi$, $gh$, $hij$, $gij$ and $fkl$, where the letters in a cut list its arrows. We may compute the comparison with these cuts by Theorem~\ref{thm:shuffle}.

Figure~\ref{fig:toric} and the table use the arrow labels of~\cite[Fig.~2]{X}. The entry $ij$ denotes $i\to j$ and endpoints are in alphabetical order of the arrows. Each face word lists arrows in \emph{traversal order}, the reverse of the order in a path product. Each row gives all positive and negative monomials.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[qdiagram]
 \begin{scope}
  \node[qvertex] (A1) at (-1.72,0) {$1$};
  \node[qvertex] (A2) at (0,2.56) {$2$};
  \node[qvertex] (A3) at (1.72,0) {$3$};
  \draw[qarrow] (A1) -- node[qtag] {$a,b,c$} (A2);
  \draw[qarrow] (A2) -- node[qtag] {$d,e,f$} (A3);
  \draw[qdash] (A3) -- node[qtag] {$g,h,i$} (A1);
  \node[qtitle] at (0,-1.2) {$\PP^2$};
 \end{scope}
 \begin{scope}[xshift=5.05cm]
  \node[qvertex] (B1) at (-1.55,2.56) {$1$};
  \node[qvertex] (B2) at (1.55,2.56) {$2$};
  \node[qvertex] (B3) at (1.55,0) {$3$};
  \node[qvertex] (B4) at (-1.55,0) {$4$};
  \draw[qarrow] (B1) -- node[qtag] {$a,b$} (B2);
  \draw[qarrow] (B2) -- node[qtag] {$c,d$} (B3);
  \draw[qarrow] (B3) -- node[qtag] {$e,f$} (B4);
  \draw[qdash] (B4) -- node[qtag] {$g,h$} (B1);
  \node[qtitle] at (0,-1.2) {$\FF_0$};
 \end{scope}
 \begin{scope}[xshift=10.35cm]
  \node[qvertex] (C1) at (-2.05,0) {$1$};
  \node[qvertex] (C2) at (0,.48) {$2$};
  \node[qvertex] (C3) at (2.05,0) {$3$};
  \node[qvertex] (C4) at (0,2.56) {$4$};
  \draw[qarrow] (C1) -- node[qtag] {$a$} (C2);
  \draw[qarrow] (C1) to[bend right=25] node[qtag] {$b$} (C3);
  \draw[qarrow] (C2) -- node[qtag] {$c,d$} (C3);
  \draw[qarrow] (C3) -- node[qtag] {$e,f,g$} (C4);
  \draw[qdash] (C4) -- node[qtag] {$h,i$} (C1);
  \draw[qdash] (C4) -- node[qtag] {$j$} (C2);
  \node[qtitle] at (0,-1.2) {$\FF_1$};
 \end{scope}
 \begin{scope}[xshift=1.22cm,yshift=-6.48cm]
  \node[qvertex] (D1) at (-2.98,0) {$1$};
  \node[qvertex] (D2) at (2.98,0) {$2$};
  \node[qvertex] (D3) at (1.15,1.56) {$3$};
  \node[qvertex] (D4) at (0,4.10) {$4$};
  \node[qvertex] (D5) at (-.35,1.15) {$5$};
  \draw[qarrow] (D1) -- node[qtag] {$a,b$} (D2);
  \draw[qarrow] (D2) -- node[qtag,pos=.44] {$c,d$} (D3);
  \draw[qarrow] (D3) -- node[qtag] {$e$} (D4);
  \draw[qarrow] (D3) -- node[qtag] {$f$} (D5);
  \draw[qdash] (D4) -- node[qtag] {$g$} (D1);
  \draw[qarrow] (D4) -- node[qtag] {$h$} (D5);
  \draw[qdash] (D5) -- node[qtag] {$i$} (D1);
  \draw[qdash] (D5) -- node[qtag] {$j$} (D2);
  \draw[qarrow] (D2) to[bend right=20] node[qtag] {$k$} (D4);
  \node[qtitle] at (0,-.68) {$\dP_2$};
 \end{scope}
 \begin{scope}[xshift=8.82cm,yshift=-6.48cm]
  \node[qvertex] (E1) at (-3,0) {$1$};
  \node[qvertex] (E2) at (3,0) {$2$};
  \node[qvertex] (E3) at (0,4.10) {$3$};
  \node[qvertex] (E4) at (1.3,2) {$4$};
  \node[qvertex] (E5) at (-1.3,2) {$5$};
  \node[qvertex] (E6) at (0,.84) {$6$};
  \draw[qarrow] (E1) -- node[qtag] {$a$} (E2);
  \draw[qarrow] (E2) to[bend right=29] node[qtag] {$b$} (E3);
  \draw[qarrow] (E3) -- node[qtag] {$c$} (E4);
  \draw[qarrow] (E4) -- node[qtag] {$d$} (E5);
  \draw[qarrow] (E5) -- node[qtag] {$e$} (E6);
  \draw[qdash] (E6) -- node[qtag] {$f$} (E1);
  \draw[qarrow] (E1) to[bend left=29] node[qtag] {$g$} (E3);
  \draw[qarrow] (E2) -- node[qtag] {$h$} (E4);
  \draw[qarrow] (E3) -- node[qtag] {$i$} (E5);
  \draw[qarrow] (E4) -- node[qtag] {$j$} (E6);
  \draw[qdash] (E5) -- node[qtag] {$k$} (E1);
  \draw[qdash] (E6) -- node[qtag] {$l$} (E2);
  \node[qtitle] at (0,-.68) {$\dP_3$};
 \end{scope}
\end{tikzpicture}
\caption{The five initial toric quivers. Each letter represents one arrow in the indicated direction. Commas group parallel arrows, which can have different weights. Dashed arrows form the descending cut in each initial order. The faces are the cyclic words in the table, independent of the planar layout.}\label{fig:toric}
\end{figure}
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Surface & Endpoints & Positive & Negative\\
\midrule
$\PP^2$ & $12\ 12\ 12\ 23\ 23\ 23\ 31\ 31\ 31$ & $bfg,\ cdh,\ aei$ & $ceg,\ afh,\ bdi$\\
$\FF_0$ & $12\ 12\ 23\ 23\ 34\ 34\ 41\ 41$ & $acfh,\ bdeg$ & $adfg,\ bceh$\\
$\FF_1$ & $12\ 13\ 23\ 23\ 34\ 34\ 34\ 41\ 41\ 42$ & $adfh,\ bei,\ cgj$ & $acfi,\ bgh,\ dej$\\
$\dP_2$ & $12\ 12\ 23\ 23\ 34\ 35\ 41\ 45\ 51\ 52\ 24$ & $bcfi,\ adeg,\ khj$ & $bkg,\ dfj,\ acehi$\\
$\dP_3$ & $12\ 23\ 34\ 45\ 56\ 61\ 13\ 24\ 35\ 46\ 51\ 62$ & $abcdef,\ gik,\ hjl$ & $biel,\ gcjf,\ ahdk$\\
\bottomrule
\end{tabular}
\end{center}

Glue the polygons with opposite orientations for the two signs. Each edge occurs once with each sign. For instance the positive word $bei$ in $\FF_1$ follows $1\to3\to4\to1$ and contributes $ieb$ to $W$. Choosing $1\le l_i\le d_i$ at $i=1,3,4$ gives
\[
 x_{3,l_3}=x_{1,l_1}-w_b,\qquad
 x_{4,l_4}=x_{1,l_1}-w_b-w_e .
\]
The closing edge $i$ gives the same constraint since $w_i=-w_b-w_e$. All roots at vertex $2$ stay free. The next table records the links in vertex order, each up to cyclic rotation and reversal. A corner joins its two incident letters, including the last and first letters of each word. The final column gives the edge charges in alphabetical order.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Surface & Vertex links & Charges $\rho_e$\\
\midrule
$\PP^2$ & $aibgch,\ eafbdc,\ iegfhd$ & $2/3$ on all edges\\
$\FF_0$ & $ahbg,\ cadb,\ fced,\ hfge$ & $1/2$ on all edges\\
$\FF_1$ & $ahbi,\ adjc,\ bedfcg,\ eifhgj$ & $(2,4,3,3,5,4,5,3,3,4)/6$\\
$\dP_2$ & $agbi,\ adjkbc,\ cfde,\ egkh,\ fihj$ & $(2,4,2,4,2,2,2,2,2,4,4)/5$\\
$\dP_3$ & $afgk,\ ablh,\ bcgi,\ cdhj,\ deik,\ efjl$ & $(1,1,1,1,1,1,2,2,2,2,2,2)/3$\\
\bottomrule
\end{tabular}
\end{center}

Each link is a single circle. The surface is connected, closed and oriented, with Euler characteristic zero in every row. Thus it is a torus $\mathbb T^2$. The tables give
\[
 0<\rho_e<1,\qquad
 \sum_{e\in F}\rho_e=2,\qquad \sum_{e\ni i}(1-\rho_e)=2 .
\]
For instance, at vertex $3$ of $\FF_1$ the six numerators sum to $24$, giving $6-24/6=2$. Thus the charges are nondegenerate in the sense of~\cite[Definition~4.2]{NTor}. By~\cite[Lemma~4.3]{NTor} each tiling is \emph{shrubby}. In the terminology of~\cite[Definitions~1.4--1.5]{NTor}, for two distinct directed paths in the universal cover with the same endpoints, one of the paths contains all but one edge of a face in succession, with the omitted edge in the closed region between the paths.

The face equations on weights say precisely that they form a cellular $1$-cocycle. Changing each color's origin adds a coboundary. The quotient by such changes has two coordinates given by periods on $H_1(\mathbb T^2,\Z)$. In particular the universal periods are independent. For the last three rows there are faces supported on proper subsets of vertices. Testing only cycles through all vertices would omit some of the equations in~\eqref{eq:weval}.

\subsection{From Laurent shuffles to polynomial shuffles}\label{sec:transfer}

\begin{lem}\label{lem:transfer}
Let $k$ be a field containing $\Q$ and let the periods of $w$ be linearly independent over $\Q$ in $k$. For each of the five tilings the polynomial shuffle subalgebra generated by the one-root spaces over $k$ has component $\Wh_{\dd}(k)$ in every dimension.
\end{lem}

\begin{proof}
The assertion is an equality between an image and a kernel of linear maps defined over the subfield generated by the finitely many weights. Embed this finitely generated field into $\C$ by choosing the images of a transcendence basis and extending across the finite algebraic extension. It suffices to prove equality over $\C$, by faithful flatness and then extension to $k$.

For $\lambda\in\C^\times$ put $t_\alpha=\exp(-\lambda w_\alpha)$. For every nonzero integral combination $c$ of the two periods, require $\Re(\lambda c)\ne0$. On the unit circle each $c$ excludes at most two points. Face products of the $t_\alpha$ are one. Two paths in the universal cover from a common start to distinct lifts of the same vertex differ by a nonzero deck translation. The fundamental group of the torus maps isomorphically onto its first homology. Consequently their weight sums differ by such a $c$ and their products of parameters have different absolute values. This verifies Assumption~1.7 of~\cite{NTor}.

Apply the positive Laurent shuffle description in~\cite[(1.19), Theorem~2.7, Definition~3.7 and Proposition~3.10]{NTor}. With the convention of~\cite[(1.5), (2.1) and (2.3)]{NTor}, the earlier variable is divided by the later one. We take the factor
\[
 \zeta_{ij}(Z/Z')=
 \frac{\prod_{\alpha:i\to j}(1-t_\alpha Z/Z')}{(1-Z/Z')^{\delta_{ij}}}.
\]
The additional scalars and Laurent monomials allowed there act by units on word decorations. The image generated by all one-variable Laurent monomials is precisely the space vanishing on each labeled face upon setting $Z_m=t_\alpha Z_l$ for every edge $(l,\alpha,m)$.

We compare the two word maps at an arbitrary complex multiset of additive roots at each color. In addition to the restrictions above, choose $\lambda$ so that $Z_l=\exp(\lambda x_l)$ introduces no new same-color equalities or zeros of any arrow factor at the chosen multisets. Each nonzero difference or shifted difference excludes at most countably many values. We can choose $\lambda$ separately at each multiset.

In fixed dimension the additive word map has source a finite sum of copies of the labeled polynomial ring, one for each color word. A polynomial in the roots at the successive positions represents the corresponding sum of decorated words. Evaluation sums over assignments of the labels to the positions, multiplying by the factors in~\eqref{eq:shuffle}. The Laurent construction uses the analogous labeled Laurent rings. Each labeled ring is finite over its symmetric ring, and each map is linear over the symmetric ring.

Complete the symmetric rings at the additive and multiplicative multisets. On the labeled rings the completions are products of power series rings, one for each distinct labeling. Indeed the fiber is the finite orbit of labelings, and the ideal of the fiber and its radical define the same topology. The product decomposition follows by the Chinese remainder theorem. Exponentiation gives isomorphisms on the corresponding factors since its derivative is nonzero. These commute with relabeling, so averaging identifies the invariant completions, including at repeated roots.

Put $H(z)=(1-e^{-\lambda z})/z$, with $H(0)=\lambda$. For an earlier root $x$ of color $i$ and a later root $y$ of color $j$ we have
\[
 \zeta_{ij}(e^{\lambda(x-y)})=
 \frac{\prod_{\alpha:i\to j} H(y-x+w_\alpha)}{H(y-x)^{\delta_{ij}}}
 \frac{\prod_{\alpha:i\to j}(y-x+w_\alpha)}{(y-x)^{\delta_{ij}}}.
\]
The first factor on the right is a unit at every labeling by the choice of $\lambda$. Multiplying each pulled-back Laurent decoration by the product of these units over the ordered pairs of positions identifies the two evaluations. This calculation first holds after inverting same-color differences. Each difference of distinct labeled variables is a nonzero series in every factor, so localization is injective. The completed images therefore agree. The wheel equations match by
\[
 Z_m-t_\alpha Z_l
  =e^{\lambda x_m} H(x_m-x_l+w_\alpha)(x_m-x_l+w_\alpha).
\]
Exactness of completion for finite modules identifies the completed kernels as well. Thus the additive vertex image and the wheel kernel have equal completions at every maximal ideal. Their sum modulo either submodule is finite with every completion zero, hence zero by Nakayama's lemma. This proves the lemma.
\end{proof}

\subsection{The full image and specialization}\label{sec:wheelbase}

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
First work over $\Lambda$. Denote the vertex shuffle image over a domain $P$ by $\sph_{\dd}(P)$. We claim that
\begin{equation}\label{eq:wheelchain}
 \sph_{\dd}(\Lambda)\subseteq J_{\dd}(\Lambda)\subseteq\Wh_{\dd}(\Lambda).
\end{equation}
The first inclusion is immediate. For a labeled face put a single matrix unit on each selected arrow between its selected coordinate lines and set all other entries to zero. The trace of the potential is $\pm1$. Indeed the selected arrows form a simple directed cycle, and none of the other monomials uses only those arrows. Removing the cut entries gives a point outside $Z_{\dd}$ by linearity in the cut entries in~\eqref{eq:cut}.

The comparison~\eqref{eq:comparison} pushes forward from $Z_{\dd}$. Its image vanishes on the complement by the closed--open sequence and smooth duality. Inside the diagonal change-of-basis torus times the universal parameter torus, impose that each selected matrix unit have trivial character. This subgroup fixes the point after the removal of the cut entries. The equations determine successive scalars around the face in terms of the first scalar and the parameters. The last is redundant, and all unused scalars are free. The subgroup is therefore a torus, and restriction to it is exactly the corresponding component of~\eqref{eq:weval}. This proves the claim.

Both inclusions persist under substitution in $P$. Vertex words specialize to vertex words, and each face evaluation of an image element remains zero. If the periods are independent, Lemma~\ref{lem:transfer} identifies the outer terms over $\fr P$. By Theorem~\ref{thm:shuffle}, $R_{\dd}(P)/J_{\dd}(P)$ is $P$-free. The submodule $\Wh_{\dd}(P)/J_{\dd}(P)$ is torsion over $P$ and therefore vanishes. This applies in particular to $\Lambda$. It is the saturation of the full image that matters here. The vertex image over a polynomial ring may be strictly smaller, as~\eqref{eq:plane} will illustrate.

For an available face $F$ let $K_F$ be the kernel of its evaluation on $R_{\dd}(\Lambda)$ for one labeling. Choose $s_i$ with $s_j-s_i=\omega_\alpha$ along each arrow $\alpha:i\to j$ of $F$. This is possible since the face is simple and its weight sum is zero. Translating all roots of each color by $s_i$ commutes with permutations and turns the equations into equalities of the selected translated roots. The resulting single-face map is defined over $\Q$, so its kernel commutes with arbitrary coefficient change. Thus
\[
 \Wh_{\dd}(P)=\bigcap_F K_FR_{\dd}(P),\qquad
 \Wh_{\dd}(P)^{r_{\dd}}\subseteq\prod_F\big(K_FR_{\dd}(P)\big)
 \subseteq J_{\dd}(P).
\]
The last inclusion uses $\prod_F K_F\subseteq\bigcap_F K_F=J_{\dd}(\Lambda)$. If there are no available faces the universal kernel is the unit ideal. Each labeled quotient is a polynomial algebra over $P$, so the wheel kernel is radical. Finally apply $-\otimes_\Lambda P$ to
\[
 0\longrightarrow R_{\dd}(\Lambda)/J_{\dd}(\Lambda)
 \longrightarrow\bigoplus_\gamma D_{\dd}(\Lambda)/\ideal_\gamma(\omega)
 \longrightarrow\mathcal C_{\dd}^{\rm ev}\longrightarrow0 .
\]
The middle module is $\Lambda$-free. The kernel on the left after base change is both $\Tor_1^\Lambda(\mathcal C_{\dd}^{\rm ev},P)$ and $\Wh_{\dd}(P)/J_{\dd}(P)$. This proves~\eqref{eq:defect}.
\end{proof}
\subsection{Collisions of face loci}\label{sec:collision}

\begin{proof}[Proof of Theorem~\ref{thm:collision}]
First pass from $P$ to $\fr P$. Membership descends since the comparison splits by Theorem~\ref{thm:shuffle}. Over the field we can further extend to an algebraic closure $k'$ of $K$ as in Section~\ref{sec:faces}, since both linear solvability and ideal membership descend under field extension. Put $w(t)=w+t\xi$. The two periods are independent over $\Q$ as elements of $k'[t]$, by their coefficients of $t$. Theorem~\ref{thm:ordinary} identifies the image $J(t)=J_{\dd}(k'[t])$ with the ordinary wheel kernel for $w(t)$. Its image at $t=0$ is precisely $J_{\dd}(k')$ by base change of the full image.

Suppose $f\in J_{\dd}(k')$ and choose a lift $F(t,x)\in J(t)$. In the coordinates of a collection from~\eqref{eq:active}, every face in $\mathcal A_{L,\nu}$ imposes the homogeneous equations
\begin{equation}\label{eq:homog}
 y_m-y_l+t\xi_\alpha=0\qquad ((l,\alpha,m)\in\gamma,\ \gamma\in\mathcal A_{L,\nu}).
\end{equation}
For each coefficient in the common translation variable $\zeta$ and the outside roots, take the homogeneous part of total degree $j$ in $(y,t)$. It lies in every indicated face ideal. Putting $t=1$ gives~\eqref{eq:confluent}, since the part of degree $j$ in $y$ alone is the specified coefficient of $f$.

Conversely, fix an arbitrary labeled point $a$ over $k'$. Call a labeled face active at $a$ if all its equations hold there for $w$. Divide the active faces into connected components by common labels. Each component is a collection in the test. Its coordinates $a_l$ are the offsets of~\eqref{eq:active} plus a common constant. Work in $x=a+y$.

For a component on $L$, let $I_L(t)\subset k'[y_L,t]$ be the intersection of its ideals~\eqref{eq:homog} and $I_L(0)$ its image modulo $t$. For every correction in~\eqref{eq:confluent}, homogenize $h+p$ to degree $j$ by forming $t^j(h+p)(y/t)$. It lies in $I_L(t)$, since this holds after inverting $t$ and each individual face quotient is free over $k'[t]$. It reduces to $h$. Thus $f(a+y)\in I_L(0)\,k'[y]$ for every component, after substituting the common constant and translating the outside variables.

These last ideals are extended from disjoint sets of variables over a field. Their intersection is their product, as one sees by choosing a vector space complement to each ideal in its own polynomial ring and tensoring the decompositions. Consequently $f(a+y)$ lifts to a sum of products of elements of the $I_L(t)$ with polynomial coefficients. Undoing the translation gives $F_a(t,x)$ reducing to $f$ and vanishing on every deformed face active at $a$. If no face is active, take $F_a=f$.

Multiply $F_a$ by the product $B_a(t,x)$ of one deformed edge equation per inactive face, chosen nonzero at $(0,a)$. The result satisfies every face condition. Put $G=\Weyl_{\dd}$. By interpolation choose a polynomial $p_a(x)$ equal to one at $a$ and zero at all other points of its finite $G$-orbit. Multiply by $p_a$ and average over $G$. This gives an element of $J(t)$. Writing $\operatorname{Av}_G$ for the average, its reduction is $q_a f$ with
\[
 q_a=\operatorname{Av}_G(p_a B_a(0,-)),\qquad
 q_a(a)=\frac{|\operatorname{Stab}_G(a)|}{|G|} B_a(0,a)\ne0 .
\]
The $q_a$ have no common zero. They generate the unit ideal in the labeled ring by the Nullstellensatz, and averaging coefficients gives the same in the invariant ring. Hence $f\in J_{\dd}(k')$. Descent gives the claim over $P$.
\end{proof}

\paragraph{How to extract the differential operators.}
Fix $L,\nu$ and $j$. For each $\gamma\in\mathcal A_{L,\nu}$ eliminate the selected variables down to one by walking around the face. Stack the resulting coefficient maps on monomials in $y$ of degree at most $j$. Denote the columns of degree $<j$ by $M_{<j}$ and those of degree $j$ by $M_j$. If the rows of $N$ form a basis of the left nullspace of $M_{<j}$, the required test on the column of coefficients $[h]$ in the degree-$j$ monomial basis is
\[
 N M_j[h]=0,\qquad
 [y^\beta] h_j=\left.\frac{\partial_{x_L}^\beta f}{\beta!}\right|_{x_L=\zeta+\nu}
 \quad (|\beta|=j).
\]
All matrices depend only on the active faces and the chosen perturbation. Computing these operators requires only linear algebra on the face equations.

\subsection{Computing the centered ideals from the faces}\label{sec:bound}

We now relate the two tests in Theorems~\ref{thm:jets} and~\ref{thm:collision}. Use the blocks and tree centers of Section~\ref{sec:jetintro} with weights in the field $\fr P$ as in Corollary~\ref{cor:field}. Thus $\sum_{l\in L}\nu_l=0$. On a fixed block put
\[
 D=K[y_l:l\in L]/(\textstyle\sum_{l\in L}y_l),\qquad
 D^{\Gamma_\nu}=B_\nu\otimes_\Q K.
\]
Use all labeled faces on the block satisfying~\eqref{eq:active}, whether or not their union is connected. Let $H_{\nu,j}\subseteq (D^{\Gamma_\nu})_j$ consist of the forms admitting a correction~\eqref{eq:confluent} in $D$. We may average corrections over $\Gamma_\nu$.

\begin{prop}\label{prop:topwheel}
For the five tilings and each tree center,
\begin{equation}\label{eq:compare}
 H_{\nu,j}=(L_\nu)_j\otimes_\Q K\qquad (j\ge0).
\end{equation}
Thus one can use the centered expansion~\eqref{eq:taylor} and the face equations through degree $M_\nu$ of~\eqref{eq:orders}, independently of the degree of the input.
\end{prop}
\begin{proof}
Let $I$ be the extension of the full image in the dimension of $L$ to the labeled polynomial ring over $K$, restricted to $x=\nu+y$ with mean zero. Let $e_\nu(y)$ be the product of $y_m-y_l+\nu_m-\nu_l+w_\alpha$ over noncut entries with nonzero constant term. By~\eqref{eq:sandwich}, Lemma~\ref{lem:liftquiver} and the proof of Corollary~\ref{cor:field},
\[
 e_\nu(y)L_\nu D\subseteq I\subseteq L_\nu D,\qquad e_\nu(0)\ne0.
\]
For $h$ in the right side of~\eqref{eq:compare}, lift $e_\nu(y)h$ to the labeled extension of the image for $w+t\xi$, with the same mean-zero substitution. Such a lift exists because the image and its labeled multiples specialize onto their counterparts at $t=0$. The lift satisfies the active equations~\eqref{eq:homog}. Its homogeneous part of total degree $j$ in $(t,y)$ therefore satisfies the same equations. Setting $t=1$ gives a polynomial with degree-$j$ part $e_\nu(0)h$. Division by $e_\nu(0)$ gives a correction for $h$.

Conversely take $h\in H_{\nu,j}$ and homogenize a corrected form as in Section~\ref{sec:collision}. The individual face quotients remain free over $K[t]$ after setting the mean to zero, since common translation eliminates that variable. Restore the mean by substituting $y_l=x_l-\tau_L-\nu_l$. Multiply by the inactive factors and the interpolation polynomial at $\nu$ as in the proof of Theorem~\ref{thm:collision}, raising the interpolation polynomial to the power $j+1$ to ensure vanishing to order at least $j+1$ at all other orbit points. Average over permutations within colors in the block and specialize at $t=0$. On the centered slice the degree-$j$ part at $\nu$ is a nonzero scalar times $h$, by $\Gamma_\nu$-invariance. It lies in $L_\nu D$ by homogeneity, hence in $L_\nu\otimes_\Q K$ by averaging coefficients. This proves~\eqref{eq:compare}. The bound now follows from Theorem~\ref{thm:jets}.
\end{proof}

\subsection{A sufficient condition for one-parameter actions}\label{sec:res}

On $\Omega_{\dd}$ draw one edge $(l,\alpha,m)$ for every matrix entry of every arrow, including the cut arrows. Give a backwards traversal weight $-w_\alpha$. A closed walk is \emph{resonant} if its signed weight sum is zero and its projection represents a nonzero class in $H_1(\mathbb T^2,\Z)$.

\begin{cor}\label{cor:bound}
If there is no resonant walk of length at most $|\dd|=\sum_i d_i$, ordinary face wheels suffice in dimension $\dd$. For the plane give each consecutive triple of parallel arrows weights $(u,v,-u-v)$. For the square give the consecutive pairs weights $(u,-u)$ and $(v,-v)$ alternately. For $u=pz,\ v=qz$ with $p,q$ coprime integers and $z\ne0$, sufficient ranges are
\[
 \begin{array}{ll}
 \PP^2 & \displaystyle |\dd|<\frac{3}{\gcd(3,q-p)}\max(|p|,|q|,|p+q|),\\[4pt]
 \FF_0 & |\dd|<2(|p|+|q|).
 \end{array}
\]
\end{cor}

\begin{proof}
Every simple cycle in the underlying undirected multigraph of a connected collection of active faces has zero weight by~\eqref{eq:active} and length at most $|\dd|$. By hypothesis it has zero homology, so the perturbation sums to zero there as well. Integrating $-\xi$ along a spanning tree gives constants $c_a$ with $c_m-c_l=-\xi_\alpha$ on every active edge $(l,\alpha,m)$. This includes parallel edges, whose differences give cycles of length two. If $f$ passes the ordinary wheels, each $h$ in Theorem~\ref{thm:collision} vanishes on all active equalities $y_m=y_l$, by homogeneity of those equations. Thus the correction $h(y-c)-h(y)$ has degree $<j$ or is zero, and $h(y-c)$ vanishes on every translated face.

In the plane the lifted steps are $(1,0),(0,1),(-1,-1)$, with color determined by the coordinate sum modulo three. In the square the four colors in order have parities $(0,0),(1,0),(1,1),(0,1)$, with both horizontal unit steps out of colors one and three, and both vertical unit steps out of colors two and four. In each pair the positive step comes first. The six permutations of the three plane steps and the four choices of the first two square steps followed by their opposites give the faces of the first two tilings in Section~\ref{sec:tilings}. The weight of a walk with displacement $(a,b)$ is $au+bv$. A nonzero resonant displacement $(a,b)$ is $m(q,-p)$ for an integer $m\ne0$. In the plane $3\mid a+b$, hence $3/\gcd(3,q-p)$ divides $m$, and every signed step increases $\max(|a|,|b|,|a-b|)$ by at most one. In the square both coordinates are even, so $2\mid m$, and $|a|+|b|$ bounds the length from below.
\end{proof}
\section{Toric calculations}\label{sec:examples}

\subsection{Point polynomials in five presentations}

Use the arrow labels and initial cuts of Section~\ref{sec:tilings}. We compute the point polynomials to compare the generating set of Theorem~\ref{thm:shuffle} with the wheel conditions. Write~$x_i=x_{i1}$ and use a hat for the full weight of an arrow value,
\begin{equation*}
 \widehat\alpha=x_j-x_i+w_\alpha\qquad(\alpha:i\to j)\,.
\end{equation*}
Thus~$\widehat a$ and~$\widehat b$ need not agree for parallel arrows. The following polynomials~$q_*$ may be used in place of~$q$ in~\eqref{eq:image}.
\begin{equation}\label{eq:table}
\begin{array}{cl}
\toprule
 S & q_*\\ \midrule
 \PP^2 & \widehat i\,\widehat h-\widehat a\,\widehat d\\
 \mathbb F_0 & \widehat a+\widehat f\\
 \mathbb F_1 & \widehat i\,\widehat j-\widehat c\,\widehat e\\
 \mathrm{dP}_2 & \widehat g\,\widehat j-\widehat k\,\widehat d\\
 \mathrm{dP}_3 & \widehat k\,\widehat l-\widehat h\,\widehat i\\ \bottomrule
\end{array}
\end{equation}

To verify the table, use the underlying cycles and multiplicities of~\cite[\S24.2, Table~4 and Lemma~24.3]{X}. The square uses the divisor~$af-be=0$, of weight~$\widehat a+\widehat f$. In the four other rows the point closure is the locus of rank at most one of a two-row matrix. In the order of those rows the first columns are~$(a,d)$, $(c,e)$, $(k,d)$, $(h,i)$, written as pairs. The two minors using the first column are, up to signs, derivatives in the two cut arrows appearing in the first product of~\eqref{eq:table}. They have weights equal to the negatives of the full cut weights. Their complete intersection consists of the point closure and the vanishing locus of the first column, each with multiplicity one. These equations are semi-invariants by~\eqref{eq:weights}. Subtracting the class of the latter coordinate plane gives the difference of products in the table. In particular each displayed polynomial belongs to~$J_\delta$ by cut independence. At zero parameters these are the generators of~\cite[Theorem~24.1]{X}. The lifting argument of Theorem~\ref{thm:shuffle} therefore applies even if the initial cut differs from the stable one.

\subsection{The plane}\label{sec:plane}

In the two cycle examples below the spherical ideal~$I_{\rm v}=\sph_\delta$ is generated by one product for each side of the oriented polygon, taken over the full weights of all parallel arrows on that side. Indeed a vertex order must have a forward edge. Starting at the tail of a chosen edge and proceeding against the orientation makes that edge the only forward one. No vertex is repeated, so the coefficient multiples are arbitrary. It follows from~\eqref{eq:image} and~\eqref{eq:table} that
\begin{equation}\label{eq:colon}
 P_\delta\simeq R_\delta/(I_{\rm v}:q_*)\langle\degp q_*\rangle,\qquad
 (I_{\rm v}:q_*)=\{f\in R_\delta:fq_*\in I_{\rm v}\}\,.
\end{equation}

On~$1\to2\to3\to1$ take the consecutive arrow triples~$(a,b,c)$, $(d,e,f)$, $(g,h,i)$ with potential
\begin{equation*}
 W=g(fb-ec)+h(dc-fa)+i(ea-db)\,.
\end{equation*}
Write the three lists of weights as rows of a matrix. The six terms use all permutations of the column indices. Comparing two permutations differing by a swap shows that each pair of rows has constant difference across the columns. Thus subtracting the mean of each row leaves a common triple~$(u_1,u_2,u_3)$ with sum zero. The row means sum to zero, so translating the vertex roots absorbs them. More precisely, if the mean on edge~$i\to j$ is~$m$, set~$x'_i=x_i+s_i$ with~$s_1=0$ and~$s_j-s_i=m$. This change preserves the full factors in~\eqref{eq:shuffle} when the mean is subtracted from the weights. The changes of variables only use rational scalars. We drop the primes.

In the toric calculations $X,Y,Z,U$ denote root differences. We return to vertex blocks $X,Y,Z$ in Section~\ref{sec:nt}. Put~$X=x_2-x_1$, $Y=x_3-x_2$, $Z=-X-Y$ and
\begin{equation*}
 p=\sum_{i<j}u_i u_j,\qquad r=u_1u_2u_3,\qquad
 P(z)=\prod_{i=1}^3(z+u_i)=z^3+pz+r\,.
\end{equation*}
Formula~\eqref{eq:table} gives
\begin{equation*}
 q_*=(Z+u_3)(Z+u_2)-(X+u_1)(Y+u_1)=X^2+XY+Y^2+p\,.
\end{equation*}
Now~$I_{\rm v}=(P(X),P(Y),P(Z))$. The divided differences of~$P$ at~$(X,Y)$ and~$(X,Z)$ both equal~$q_*$. The linear forms~$X-Y$ and~$X-Z=2X+Y$ span~$X,Y$ over~$\Q$, so
\begin{equation*}
 I_{\rm v}=(P(X),Xq_*,Yq_*),\qquad
 (I_{\rm v}:q_*)=(P(X),X,Y)=(r,X,Y)\,.
\end{equation*}
For the colon equality reduce modulo~$P(X)$. The class of~$q_*$ is monic in~$Y$ and hence a nonzero divisor, even if the coefficient ring has zero divisors. We obtain
\begin{equation}\label{eq:plane}
 P_\delta\simeq (A/(u_1u_2u_3))[x_1]\langle2\rangle,\qquad
 \Ann_A(\HH_{m\delta}/\sph_{m\delta})=((u_1u_2u_3)^m)\quad(m\ge1)\,.
\end{equation}
The second equality uses Theorem~\ref{thm:power}. For weights~$(z,z,-2z)$ on a one-dimensional torus the power required is exactly~$z^{3m}$ up to a unit. For~$(z,-z,0)$ no nonzero polynomial in~$z$ suffices.

\subsection{The square}\label{sec:square}

On~$1\to2\to3\to4\to1$ take successive pairs~$(a,b)$, $(c,d)$, $(e,f)$, $(g,h)$ with
\begin{equation*}
 W=hfca+gedb-gfda-hecb\,.
\end{equation*}
Comparing the first term with the fourth and third shows that the weight differences on opposite edges agree. The four means sum to zero by the first term. After the same vertex translations the pairs of weights are therefore~$(u,-u)$, $(v,-v)$, $(u,-u)$, $(v,-v)$. Write~$X,Y,Z,U$ for the four successive head-minus-tail root differences. On scalar matrices the potential is~$(af-be)(hc-gd)$, and~$q_*=X+Z$. Since~$Z=q_*-X$ and~$U=-q_*-Y$,
\begin{align*}
 I_{\rm v}&=(X^2-u^2,Y^2-v^2,Z^2-u^2,U^2-v^2)\\
           &=(X^2-u^2,Y^2-v^2,q_*(q_*-2X),q_*(q_*+2Y))\,.
\end{align*}
Modulo the first two generators~$q_*$ is an independent polynomial variable. Canceling it gives
\begin{equation*}
 (I_{\rm v}:q_*)=(X^2-u^2,Y^2-v^2,q_*-2X,q_*+2Y)\,.
\end{equation*}
Eliminating~$q_*$ and~$Y$ yields
\begin{equation}\label{eq:square}
 P_\delta\simeq\big(A[x_1,X]/(X^2-u^2,u^2-v^2)\big)\langle1\rangle,\qquad
 b_{\rm sq}=u^2-v^2\,.
\end{equation}
Here $b_{\rm sq}$ denotes the parameter $b$ of Theorem~\ref{thm:power} for the square. Indeed the quotient is free on~$1,X$ over~$(A/(u^2-v^2))[x_1]$ before the shift. At~$u=v=0$ the residual relation is~$X^2=0$, whereas setting~$u=v\ne0$ retains a nonzero quotient even over the fraction field. At zero weights the bases in~\eqref{eq:plane} and~\eqref{eq:square} agree with~\cite[Theorem~24.2]{X}, since its second square basis vector uses the difference~$Y=-X$ in our quotient.
\subsection{Reading the two determinants from fixed points}\label{sec:weights}

The point modules also give the determinants directly. In the plane and square presentations the first noncut arrow groups evaluate to projective coordinates~$[a:b:c]$ and~$([a:b],[c:d])$, respectively, by~\cite[Table~2 and Proposition~22.1]{X}. At each point, every successive pair of vertices in the noncut quiver is joined by at least one nonzero arrow. Thus the only proper nonzero submodules are supported on final segments of the vertices. The weight~$(n-1,-1,\ldots,-1)$ is strictly negative on them, so a small generic perturbation among forms vanishing on~$\rr$ gives the stability required in Section~\ref{sec:intro}. We may calculate on the initial cuts.

For the plane the tangent weights at the~$i$th coordinate point are~$u_j-u_i$ for~$j\ne i$. Their negative sum is~$3u_i$. For the square, the two tangent weights are independently~$\pm2u$ and~$\pm2v$. When coordinates have equal weights, their projective span is fixed. A fixed projective space on~$l$ coordinates contributes with multiplicity~$l$ in~\eqref{eq:fixed}, since it has one cell in each even real dimension from zero to~$2(l-1)$. For the square the multiplicities multiply across factors. Thus, including coincident weights,
\begin{equation*}
 \Delta_{\rm plane}=27u_1u_2u_3,\qquad
 \Delta_{\rm square}=16(u^2-v^2)^2\,.
\end{equation*}
For the square this determinant has twice the multiplicity of the parameter annihilator in~\eqref{eq:square} along every irreducible factor when~$u^2-v^2\ne0$. The determinant detects failure of spherical generation in a field fiber. The annihilator measures the power needed over the polynomial ring.
\subsection{The plane under collision of the weights}\label{sec:planecollision}

There are two different effects of the parameters already in dimension $\delta$. First consider membership. Over $K=\fr A$ put $\alpha_i=-u_i$. By~\eqref{eq:colon} and the divided differences in Section~\ref{sec:plane}, the full plane ideal is $(P(Y),q_*)$. The wheels of~\eqref{eq:weval} set $(X,Y)=(\alpha_i,\alpha_j)$ for $i\ne j$. The centered quotient is six dimensional, by monic division first in $X$ and then in $Y$. If the $\alpha_i$ are pairwise distinct, membership is vanishing at the six ordered pairs $(\alpha_i,\alpha_j)$ for $i\ne j$, with the scalar variable free. Indeed $q_*(X,\alpha_j)=P(X)/(X-\alpha_j)$.

If the roots are $\alpha,\alpha,\beta$ with $\alpha\ne\beta$, the tests are vanishing of the value and the indicated derivative at each of
\[
 \begin{array}{c|ccc}
 (X,Y)&(\alpha,\alpha)&(\alpha,\beta)&(\beta,\alpha)\\ \hline
 \text{derivative}&\partial_X-\partial_Y&\partial_X&\partial_Y .
 \end{array}
\]
Hold $x_1$ fixed. One can read these derivatives from the six faces. Replace $(\alpha,\alpha,\beta)$ by $(\alpha-\epsilon,\alpha,\beta+\epsilon)$. In each column two ordered pairs coalesce. For a lift of an image polynomial the two evaluations vanish identically. Subtracting them and dividing by $\epsilon$ cancels the variation of the lift and gives the indicated direction up to sign. Such a lift exists by base change from the universal image.

Substitution along each direction modulo the square of an infinitesimal parameter kills both generators, since $\beta=-2\alpha$. The three maps onto the dual numbers have comaximal kernels in pairs and their target dimensions sum to six. This proves sufficiency. The polynomial $(X-\alpha)(X-\beta)$ passes the value tests but fails a derivative. If all three roots agree, their sum forces them to vanish. In that case, as in~\cite[\S26.3]{X}, divide using $X^2=-XY-Y^2$ and $Y^3=0$. The six remaining coefficients of $X^iY^j$, $0\le i<2$, $0\le j<3$, must vanish. The ordinary wheel ideal is now $(X,Y)$. Its fourth power is contained in the full ideal but $XY^2$ is not. Thus the least exponent in the power inclusion of~\eqref{eq:defect} is four in this example.

All the tests over $K$ decide membership over $A$ by Theorem~\ref{thm:shuffle}.

Next consider relations. Use the presentation on $\mathcal F$ with $q_*$ in place of $q$ and write $E_X[a],E_Y[a],E_Z[a]$ for vertex words with polynomial decoration $a$ in the respective orders $132,213,321$. Their evaluations are $aP(X),aP(Y),aP(Z)$. The identities $3Xq_*=2P(X)-P(Y)-P(Z)$ and $P(X)=X(X^2+p)+r$ give the defining-ideal element
\begin{equation}\label{eq:examplelift}
 E_X[q_*]-\tfrac13\big(2E_X[X^2+p]-E_Y[X^2+p]-E_Z[X^2+p]\big)-rY[1].
\end{equation}
Here $Y[1]$ is the point letter evaluated at $q_*$, while $Y=x_3-x_2$ is a root difference. For $(u_1,u_2,u_3)=(z,z,-2z)$ over $\Q[z]$ the reduction of~\eqref{eq:examplelift} is a vertex relation with \emph{no} vertex-only lift. Otherwise subtract that lift from the vertex part in~\eqref{eq:examplelift}. The difference is divisible by $z$ in the free vertex algebra, and evaluates to $-2z^3q_*$. Cancellation in the polynomial target would put $z^2q_*$ in the spherical ideal, contradicting~\eqref{eq:plane}.

\subsection{The square with multiplicities at opposite vertices}\label{sec:repeated}

For the square we compute the exact difference between testing one root per color and testing all blocks. The interaction of opposite vertices can force a derivative even when the two weights on each edge are distinct. The single repeated vertex at zero parameters is treated in~\cite[Proposition~26.2]{X}.

In this subsection $m,n\ge1$ denote multiplicities. Take $\dd=(m,1,n,1)$. Put $R=R_{\dd}$ and introduce
\[
 \begin{gathered}
 w=x_4-x_2,\quad U_i=x_4-x_{1i},\quad Y_j=x_{3j}-x_2,\qquad b_{\rm sq}=u^2-v^2,\\
 P_1(t)=\prod_i(t-U_i),\qquad P_3(t)=\prod_j(t-Y_j),\\
 F(t)=t^2-v^2,\quad G(t)=(w-t)^2-u^2,\quad D(t)=G(t)-F(t)=w^2-b_{\rm sq}-2wt .
 \end{gathered}
\]
Together with $x_2$, the $w,U_i,Y_j$ are independent coordinates in the labeled ring $D_{\dd}$. The sign of $U_i$ is opposite to that of $U$ in Section~\ref{sec:square}. In particular the point factor for the pair $i,j$ is $U_i-Y_j$. Here $t$ is a polynomial variable. For any $H\in R[t]$ denote by $[H]$ the column of its remainder modulo $F$ in the basis $1,t$. Put $[P_i]=(a_{i0},a_{i1})^{\mathrm{tr}}$ for $i=1,3$, where $\mathrm{tr}$ denotes transpose, and set
\[
 \mathcal M=([P_1],[tP_1],[P_3],[tP_3],[D],[tD]),\qquad
 H_0=(a_{10},a_{11},a_{30},a_{31})\subset R.
\]
Let $I_{\rm test}$ be the ideal of symmetric polynomials passing the full dimension-$\delta$ image test on each choice of one root per color, with the remaining roots free. By the square calculation, in the labeled ring $D_{\dd}$ of Section~\ref{sec:jets} this means
\[
 I_{\rm test}=R\cap\bigcap_{\substack{1\le i\le m\\1\le j\le n}}
       (U_i-Y_j,F(Y_j),G(Y_j))D_{\dd}.
\]

By comparison, the ordinary face equations give the four choices
\begin{equation}\label{eq:four}
 U_i=Y_j=\pm v,\qquad w-Y_j=\pm u
\end{equation}
with independent signs. If $uv\ne0$, then $I_{\rm test}=\Wh_{\dd}(A)$. Indeed, after eliminating $U_i$ the two monic quadratic equations are in the independent variables $Y_j,w-Y_j$. Their quotient is free over $A$ with the remaining variables adjoined, and the four evaluations separate it over $\fr A$. If $uv=0$, the full dimension-$\delta$ test can be stronger. For instance, already for $m=n=1$ with $u=0$ and $v\ne0$, the linear form $X$ in Section~\ref{sec:square} vanishes on all four wheels but is nonzero modulo $(X^2,Y^2-v^2,q_*)$.

\begin{prop}\label{prop:square}
The full shuffle ideal $J_{\dd}$ is generated by all $2\times2$ minors of $\mathcal M$. If $b_{\rm sq}\ne0$ or $\min(m,n)=1$, then $I_{\rm test}=J_{\dd}$. For $b_{\rm sq}=0$ and $m,n\ge2$ put $f=w(w^2-4v^2)$. Then $I_{\rm test}$ and the $R$-module $I_{\rm test}/J_{\dd}$ satisfy
\begin{equation}\label{eq:extra}
 I_{\rm test}=J_{\dd}+(f),\qquad
 R/(H_0,w)\xrightarrow{\ \sim\ } I_{\rm test}/J_{\dd},\qquad \bar h\longmapsto \overline{hf} .
\end{equation}
In taking coefficients of $w$, hold $x_2$, the parameters and the coefficients of $P_1,P_3$ fixed. When $b_{\rm sq}=0$ and $m,n\ge2$, a polynomial passing the full dimension-$\delta$ image tests belongs to $J_{\dd}$ exactly when, modulo $H_0$, its coefficient of $w$ vanishes if $v\ne0$, or its coefficient of $w^3$ vanishes if $v=0$.
\end{prop}

\begin{proof}
By restriction to a block in~\eqref{eq:sandwich}, $J_{\dd}\subseteq I_{\rm test}$. Symmetry permits testing the pair $U_1,Y_1$ alone. The coefficients below the leading terms of $P_1,P_3$, together with $w,x_2$, are independent coordinates over $A$. Hence
\begin{equation}\label{eq:elim}
 I_{\rm test}=(P_1(t),P_3(t),D(t),F(t))R[t]\cap R .
\end{equation}
To see the contraction explicitly, use a second indeterminate $z$ and divide
\[
 P_i(z)=(z-t)\widetilde P_i(z)+P_i(t),\qquad i=1,3 .
\]
Modulo $P_1(t),P_3(t)$ the two monic polynomials $\widetilde P_i$ have freely varying coefficients by this invertible change of variables. On setting $t=U_1=Y_1$ they are the products over the remaining roots. Their coefficients describe the polynomials symmetric in each remaining set of roots. Inclusion into labeled polynomials stays injective modulo $F(t),D(t)$ by averaging over the remaining permutations.

In $R[t]/(F)$ the other three equations span over $R$ the six columns of $\mathcal M$. Writing $\mathcal M$ with rows $\rho_0,\rho_1$ gives
\[
 I_{\rm test}=\{\rho_0 a:a\in R^6,\ \rho_1 a=0\},\qquad
 \rho_1=(a_{11},a_{10},a_{31},a_{30},-2w,w^2-b_{\rm sq}).
\]
If one of $m,n$ is one, a lower entry $a_{i1}$ is one. Every relation on the row $\rho_1$ is then generated by pair relations involving that entry. Hence $I_{\rm test}$ is generated by the minors. If $m,n\ge2$, the four $a$'s can replace the constant and linear coefficients of the two monic polynomials by a triangular change. When $b_{\rm sq}\ne0$ the first five lower entries are independent coordinates up to units, and the last reduces to $-b_{\rm sq}$, a nonzero divisor in the resulting polynomial ring over $A$. Hence all row relations are again generated by pair relations. Indeed reduce a relation modulo the preceding entries, express the last coefficient in their ideal, and subtract pair relations to conclude by induction. This gives the same minors formula for $I_{\rm test}$.

Now take independent parameters $u,v$ over $\Q$. The closed walks along $a$ and back along $b$, and along $c$ and back along $d$, have independent periods $2u,2v$. By Theorem~\ref{thm:ordinary} and~\eqref{eq:four}, the full image is $I_{\rm test}$, hence is generated by the minors. Under any substitution of weights, both the full image and the minors ideal specialize to their respective ideals. For the former this follows from Theorem~\ref{thm:shuffle} and the formula for $q_*$ in~\eqref{eq:table}. This proves the minors formula for $J_{\dd}$ in all cases. We have specialized the generators of the image, without assuming that the contraction~\eqref{eq:elim} commutes with specialization.

It remains to compare the two ideals for $b_{\rm sq}=0$ and $m,n\ge2$. Adding $w/2$ times the fifth column to the sixth gives $(f/2,0)^{\mathrm{tr}}$. The first five lower entries still form a regular sequence. Thus~\eqref{eq:elim} gives $I_{\rm test}=J_{\dd}+(f)$, and the last-column minors give $(H_0,w)f\subseteq J_{\dd}$. Modulo $H_0$ the minors ideal becomes $(wf)$ in a polynomial ring. Canceling $f$ there proves~\eqref{eq:extra}. The stated coefficient test follows because $f$ has lowest term $-4v^2w$ for $v\ne0$ and equals $w^3$ otherwise.
\end{proof}

\paragraph{The derivative from two faces.}
Let $m,n\ge2$ and $u=v=z$ over $A=\Q[z]$. For $g$ satisfying the ordinary wheels the single remaining condition, up to color permutations, is
\begin{equation}\label{eq:squareder}
 \left.\partial_w g\right|_{w=0,\ U_1=Y_1=z,\ U_2=Y_2=-z}=0 .
\end{equation}
Hold all $U_i,Y_j$ and $x_2$ fixed, so this is the direction $\partial_{x_4}+\sum_i\partial_{x_{1i}}$. To see the two faces in Figure~\ref{fig:square}, deform to $u=z+\epsilon,\ v=z$. Keep both prescribed pairs fixed. The face $acfh$ on the negative pair requires $w=\epsilon$ and $bdeg$ on the positive pair requires $w=-\epsilon$. For a lift of a full image class $g$ to the independent parameters, subtracting these evaluations and dividing by $2\epsilon$ gives~\eqref{eq:squareder} at $\epsilon=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[qdiagram]
 \node[qroot] (A1) at (-1.21,0) {$x_{11}$};
 \node[qroot] (A2) at (-3.17,0) {$x_{12}$};
 \node[qroot] (B) at (0,1.82) {$x_2$};
 \node[qroot] (C1) at (1.21,0) {$x_{31}$};
 \node[qroot] (C2) at (3.17,0) {$x_{32}$};
 \node[qroot] (D) at (0,-1.82) {$x_4$};
 \draw[qblue] (A2) -- node[qtag] {$a$} (B);
 \draw[qblue] (B) -- node[qtag] {$c$} (C2);
 \draw[qblue] (C2) -- node[qtag] {$f$} (D);
 \draw[qblue] (D) -- node[qtag] {$h$} (A2);
 \draw[qarrow,dashed] (A1) -- node[qtag] {$b$} (B);
 \draw[qarrow,dashed] (B) -- node[qtag] {$d$} (C1);
 \draw[qarrow,dashed] (C1) -- node[qtag] {$e$} (D);
 \draw[qarrow,dashed] (D) -- node[qtag] {$g$} (A1);
 \node[qtitle] at (0,-2.60) {(a) Two faces sharing $x_2,x_4$};
 \begin{scope}[xshift=7.78cm]
  \draw[qaxis] (-2.6,0) -- (2.62,0) node[right] {$\epsilon$};
  \draw[qaxis] (0,-1.92) -- (0,2.03) node[above] {$w$};
  \draw[qaccent,line width=1.0pt] (-1.56,-1.56) -- (1.56,1.56) node[above,text=qaccent] {$w=\epsilon$};
  \draw[qink,line width=.78pt,dashed] (-1.56,1.56) -- (1.56,-1.56) node[below] {$w=-\epsilon$};
  \fill[qink] (0,0) circle (1.8pt);
  \node[qtitle] at (0,-2.60) {(b) The two restrictions on $w$};
 \end{scope}
\end{tikzpicture}
\caption{Two labeled faces on the square for $u=z+\epsilon$ and $v=z$. The solid face $acfh$ uses $U_2=Y_2=-z$. The dashed face $bdeg$ uses $U_1=Y_1=z$. The two equations for $w=x_4-x_2$ coincide at $\epsilon=0$. Line styles pair the two faces with their equations in (b).}\label{fig:square}
\end{figure}

Conversely, prescribing both pairs amounts to factoring $t^2-z^2$ out of each of $P_1,P_3$. The quotient by $H_0$ embeds into the polynomials in the remaining roots, since the two monic quotients have freely varying coefficients. Hence~\eqref{eq:squareder} detects the coefficient of $w$ modulo $H_0$. In the identification~\eqref{eq:extra} the derivative sends $\bar h$ to $-4z^2\bar h$, which detects every nonzero class without inverting $z$. This describes the obstruction in~\eqref{eq:defect} explicitly. Its square vanishes because $f\in(w)$. At $z=0$ even the dimension-$\delta$ tests change, and the extra test uses the cubic coefficient as in Proposition~\ref{prop:square}.

\paragraph{The connecting map.}
Still assuming $m,n\ge2$, we track the generator $f$ through the deformation. Write $B'=\Q[z,\epsilon]$, $R'=R_{\dd}(B')$ and use $u=z+\epsilon$, $v=z$ in
\[
 M=R'[t]/(P_1(t),P_3(t),F(t),D(t)),\qquad C'=\coker_{R'}(R'\to M).
\]
As in~\eqref{eq:elim}, division leaves free coefficients and independent monic quadratic equations for $t,w-t$. Thus $M$ is $B'$-free. The kernel of $R'\to M$ is the full image by independence, and after setting $\epsilon=0$ the kernel of the specialized map is the ordinary wheel ideal. The argument of~\eqref{eq:defect} identifies their discrepancy with $(0:_{C'}\epsilon)$. The row $\rho_1$ gives $C'=(R'/(H_0,w,b_{\rm sq}))\bar t$. Since $R'/(H_0,w)$ is polynomial over $B'$ and $b_{\rm sq}=\epsilon(\epsilon+2z)$, this annihilator is generated by $2(\epsilon+2z)\bar t$. Multiplying the representative by $\epsilon$ gives $2b_{\rm sq}t=w(w^2-b_{\rm sq}-4z^2)$ in $M$ by $2wt=w^2-b_{\rm sq}$ and $t^2=z^2$. Lifting the right side to $R'$ and setting $\epsilon=0$ gives precisely $f$.

\begin{ex}[First failure on the equal-weight square]\label{ex:counter}
For $u=v=z$ over $\Q[z]$, the least total dimension in which the ordinary wheels fail to characterize the image is six. In dimension $(2,1,2,1)$ the polynomial $f=w(w^2-4z^2)$ passes~\eqref{eq:four} but its derivative in~\eqref{eq:squareder} is $-4z^2$. In particular $f\notin J_{\dd}$ although $f^2\in J_{\dd}$.

For minimality, if a color is absent there are no available faces, so Theorem~\ref{thm:ordinary} gives the unit ideal. If the total dimension is at most five and all four colors occur, at most one color is repeated. After cyclic relabeling this is the case $\min(m,n)=1$ of Proposition~\ref{prop:square}. Indeed rotation permutes the face equations and interchanges $u,v$ for independent parameters, so it preserves the full image after setting $u=v$ by Theorem~\ref{thm:ordinary} and base change. Thus $f$ also passes the full tests on every proper block. Each single-pair test over $\Q(z)$ involves four distinct points, yet two such tests together give a derivative on a larger block. At $u=v=0$ the first failure is already in dimension $\delta$, since $X$ vanishes on every face but survives modulo $(X^2,Y^2,q_*)$.
\end{ex}

\section{Recovering the point class in the non-toric case}\label{sec:nt}
We first prove rigidity for all presentations in Theorem~\ref{th:rigid}. We then specialize to the five models of Section~\ref{sec:ntintro}. To prove Theorem~\ref{th:line}, we compute the dimensions of two spaces of vertex products and the rank of a single restriction map between polynomial spaces. The dimension calculation gives an upper bound on the rank. Explicit minors attain it.

\subsection{Diagonal scalings and the cycle lattice}
\begin{proof}[Proof of Theorem~\ref{th:rigid}]
Use the rotation fixed in~\eqref{eq:point}. Put $E_i=\cT_i^\vee$. The family $P$ with fibers $P_p$ has bundles $E_i$ at its vertices and arrow maps $P_a$ induced by precomposition.

Fix a diagonal scaling $z=(z_a)$ preserving $W$. It multiplies each cut relation $\partial_c W$ by $z_c^{-1}$ and preserves every submodule of a given representation as a collection of subspaces. It therefore acts on the stable point moduli by an automorphism $\sigma$ of the surface. The families $zP$ and $\sigma^*P$ are isomorphic on every fiber. Consider the map of bundles
\[
 \bigoplus_i\mathcal{H}om(E_i,\sigma^*E_i)
 \longrightarrow \bigoplus_{a:i\to j,\ a\notin C}\mathcal{H}om(E_i,\sigma^*E_j),
 \qquad
 (u_i)_i\longmapsto
 \big(u_j z_aP_a-(\sigma^*P_a)u_i\big)_a .
\]
Here $\mathcal{H}om$ denotes the sheaf of bundle maps. Stability and fiberwise isomorphism give a one-dimensional kernel on each fiber. Constant rank therefore makes the kernel a line bundle $L$. Each nonzero intertwiner is invertible. Evaluation gives
\[
 \sigma^*E_i\simeq E_i\otimes L\qquad\text{for all }i .
\]
By~\cite[(3.6) and the preceding discussion]{X} the $[E_i]$ form an integral basis of $K_0(S)$. Apply $\sigma^*$ to the expansion of $[\mathcal O_S]$ in this basis. It gives $[\mathcal O_S]=[L]$, whence $L$ is trivial by determinants. Thus $\sigma^*$ fixes $K_0(S)$ and hence $\Pic(S)$.

For degree at most five the action of $\Aut(S)$ on $\Pic(S)$ is faithful~\cite[\S2.2]{DD}. Indeed the classes of the exceptional curves of a plane blow-down determine those curves by negative self-intersection. Fixing the line class also preserves the blow-down map up to a projective transformation. The transformation fixes a projective frame among the blown-up points. It follows that $\sigma=1$.

Choose an isomorphism $P\to zP$. Its components are scalars $c_i\ne0$, since directedness gives $\End(E_i)=\C$. Every noncut arrow is a nonzero bundle map. Intertwining gives $z_a=c_j/c_i$ for $a:i\to j$. Each cut arrow occurs in a nonzero cyclic monomial with precisely one cut arrow. Multiplying the ratios along its complementary path and using invariance gives the same identity for the cut arrow. Conversely these ratios preserve every cycle.

The noncut graph is connected, since a disconnection would split a stable point module into nonzero summands. Normalize the scalar at one vertex to one and take signed products along a spanning tree. This constructs the $c_i$ as characters $\rho_i$ for a torus action, without having to choose a family of intertwiners. The group automorphism
\[
 (g,\tau)\longmapsto ((\rho_i(\tau)g_i)_i,\tau)
 \quad\text{of }G_{\dd}\times T
\]
pulls the action with trivial auxiliary torus back to the given action. It acts on every arrow, preserves flags, and respects the cut equations and trace. The equivariant groups with trivial auxiliary action are ordinary groups tensored with $H^*(BT)$, by the product with $BT$ and the rational K\"unneth formula in each degree. The comparison, defined by dimensional reduction and closed pushforward as in Section~\ref{sec:shuffle}, commutes with this isomorphism. On Chern roots the pullback is $x_{iu}\mapsto x_{iu}+s_i$, where $s_i=c_1(\rho_i)$. It changes $y-x$ to $y-x+w_a$ on an arrow and preserves the same-vertex differences, giving the asserted product. The same pullback carries the ordinary class of the point closure to $q$, and preserves the span of vertex words. This gives all three identities in~\eqref{eq:translate}.
\end{proof}

\begin{cor}\label{cor:lattice}
Assume~\eqref{eq:surface} and $K_S^2\le5$. For the quiver with potential of Section~\ref{sec:intro}, let $\partial:\Z^{Q_1}\to\Z^I$ send an arrow to head minus tail. For each cyclic word $p$ of nonzero coefficient in $W$, after collecting terms, let $m(p)$ be its vector of arrow counts. Then
\[
                  \sum_p\Z m(p)=\ker\partial .
\]
If instead of~\eqref{eq:weights} all words have common weight $\eta\in A_1$, then for any cut $C'$ there are vertex weights $s_i$ with
\[
 w_a=s_j-s_i+\eta\,\mathbf 1_{\{a\in C'\}}\qquad(a:i\to j).
\]
\end{cor}
\begin{proof}
The left side lies in the right side. A point $z\in(\C^\times)^{Q_1}$ annihilates the left side if and only if $\prod_a z_a^{m_a(p)}=1$ for each $p$. By Theorem~\ref{th:rigid} this means that $z_a=c_j/c_i$, which annihilates every integral cycle. Smith normal form separates a proper sublattice by a character, including a root of unity for a nontrivial finite quotient. Subtract the weight $\eta$ on the cut and apply the vertex formula. The last assertion concerns weights only.
\end{proof}

For the actions in Theorem~\ref{th:rigid} the induced action on $S$ is trivial. Hence $M=A\otimes_\Q H^*(S)$ and $\eK=1\otimes c_1(K_S)$. In particular $\Delta=b=0$ in Theorems~\ref{thm:rank} and~\ref{thm:power}. No field fiber is spherical, and the parameter annihilator in~\eqref{eq:ann} vanishes exactly when $\dd\ge\rr$ componentwise.

\begin{cor}\label{cor:three}
Under the hypotheses of Theorem~\ref{thm:shuffle}, suppose that $w_a=s_j-s_i$ for vertex weights $s_i$ and every arrow $a:i\to j$. In the smaller alphabet of Theorem~\ref{thm:present} there is a generating family of defining relations with at most three point letters in each word. This bound is sharp.
\end{cor}
\begin{proof}
For vertex differences the substitution $\mathsf T_s$ intertwines the two products in any surface degree by~\eqref{eq:shuffle}. Start with the homogeneous relations of~\cite[Theorem~20.1]{X} at zero parameters, using the filtration-preserving change of letters of Section~\ref{sec:relations}. It fixes the vertex letters. For a pure vertex relation the substitution
\[
 u_{i,k}\longmapsto\sum_{h=0}^k\binom{k}{h}s_i^{k-h}u_{i,h}
\]
is a pure vertex lift, by the translated shuffle formula. The other relations have dimensions $\rr+\evec_i,2\rr,3\rr$. Each has a homogeneous lift by surjectivity of reduction on relations in Section~\ref{sec:relations}. In these dimensions even an arbitrary word has at most three point letters.

These lifts generate. Indeed, modulo $A_+$ they generate $I_0$, and $\mathcal I\cap A_+\mathcal P=A_+\mathcal I$ by freeness of $\HH$. Subtracting lifted consequences reduces the assertion to smaller shuffle degrees in the same dimension, which are bounded below. Corollary~\ref{cor:width} gives sharpness.
\end{proof}
This is an existence statement. It does not impose a bound on the corrections obtained from every choice of pivots.
\subsection{Dimensions of centered vertex products}\label{sec:dimension}

Here we compute $h_j=\dim_\Q \Sc_{\rr,j}$ without doing linear algebra in the ambient polynomial ring. We give the recursion in detail because a lower rank bound alone cannot certify the dimension of the point line.

For dimension vectors $a,u,v\in\N^I$ set
\[
 H_a(t)=\sum_{j\ge0}\dim_\Q(\HH_a^0)_j\,t^j,\qquad
 \av(u,v)=\sum_{i,j\in I}a_{ij}u_i v_j
          =u\cdot v-\chi_Q(u,v).
\]
Here $a_{ij}$ counts the arrows $i\to j$, the grading is~\eqref{eq:comparison}, and $H_0=1$. Fix a nonzero vector $d\le\rr$. Use a finite algebra with basis $z^a$ for $0\le a\le d$ over $\Q((t))$, ordinary componentwise comparison of vectors, and multiplication
\[
 z^a z^v=t^{-\chi_Q(a,v)}z^{a+v}
\]
with terms outside the box set to zero. This is associative by bilinearity. Put $H=\sum_{a\le d}H_a z^a$ and $\vartheta_d(a)=\av(d,a)-\av(a,d)$. For $\vartheta_d(a)\ge0$, $a\ne0$, define
\begin{equation}\label{eq:rec}
 U_a=H_a-\sum_{\substack{0<u<a\\\vartheta_d(u)>0}}
   t^{-\chi_Q(u,a-u)}U_u H_{a-u},
 \qquad E=1+\sum_{\substack{a\ne0\\\vartheta_d(a)=0}}U_a z^a .
\end{equation}
All indices are in the current box. The notation $u<a$ allows equality in some coordinates. The $U_a$ here are series local to this recursion.

\begin{lem}\label{lem:hn}
If $d$ has at least two occupied vertices, then for $n=|I|$
\[
 [z^d]\log E=
 \begin{cases}
 0& d\ne\rr,\\
 t^{c-1}(1+(n-2)t+t^2)/(1-t)&d=\rr .
 \end{cases}
\]
\end{lem}
\begin{proof}
Choose a real linear form $\omega$ with $\ker\omega\cap\Z^I=\Q d\cap\Z^I$. This excludes only countably many proper hyperplanes in $d^\perp$. Put $\mu_\omega(a)=\omega(a)/|a|$ for nonzero dimension vectors. Equality of slopes for $a,v$ implies that $|v|a-|a|v$ is a multiple of $d$ with coordinate sum zero, hence vanishes. For the central charge $Z_\omega(a)=-\omega(a)+\sqrt{-1}\,|a|$ the ordered Poincar\'e--Birkhoff--Witt decomposition of~\cite[Definition~3.1 and Theorems~C and~D]{DM} in the form used in the proof of~\cite[Lemma 5.2]{X} factors $H$ in strictly decreasing order of slope. We truncate to $a\le d$ after taking this decomposition. The factor for each slope has constant one and the semistable Hilbert series in the dimensions of that slope. The semistable open in dimension $a$ consists of representations $V$ with $\mu_\omega(\dim N)\le\mu_\omega(a)$ for every nonzero submodule $N\subset V$. Its series uses~\eqref{eq:hall} with $T=1$ on this open, with the same grading shift as on $Y_a$. The cut identity in~\eqref{eq:cut} makes zero the only possible critical value. The virtual degree corresponding to component degree $j$ in dimension $a$ is $2j+\chi_Q(a,a)$. The virtual shift $\chi_Q(v,a)-\chi_Q(a,v)$ on an ordered product therefore gives the shift $-\chi_Q(a,v)$ in~\eqref{eq:degree}. We take graded dimensions without alternating signs. Only the vector space decomposition is needed here.

Choose $\omega$ sufficiently close to $\vartheta_d$ that the positive, zero and negative $\vartheta_d$-groups remain separated in slope. This requires only finitely many strict inequalities. If $d\ne\rr$, then $0<d\le\rr$ and primitivity imply $d\notin\Q\rr$. By~\cite[Theorems~7.1 and~10.1]{X} we may also require that there be no $\omega$-semistable module of dimension $d$ over the Jacobi algebra $\C Q/(\partial_a W:a\in Q_1)$. For $d=\rr$ the form $\vartheta_d$ is zero by rank balance, and we choose a generic stabilizing weight for the point modules.

Group the ordered factors as $H=H_+ E' H_-$ according to the three signs. Comparing coefficients in $H_+^{-1}H=E'H_-$ gives~\eqref{eq:rec}, with $U_a=-[z^a]H_+^{-1}$ for positive weight and $U_a=[z^a]E'$ for weight zero. Thus $E=E'$. This step uses the ordered decomposition at the perturbed weight only.

On the weight-zero subalgebra, $[z^d]$ is a trace. Indeed if $a+v=d$ and $\vartheta_d(a)=0$, then $\chi_Q(a,v)-\chi_Q(v,a)=\vartheta_d(a)=0$. All logarithms are finite in the nilpotent augmentation ideal. The trace kills commutators, so the Baker--Campbell--Hausdorff formula makes $[z^d]\log E$ the sum of the corresponding coefficients of the logarithms of the individual middle factors. Only the factor of $\omega$-slope zero can contribute.

A nonzero contribution for $d\ne\rr$ would give semistable Jacobi modules of slope zero whose dimensions sum to $d$, since vanishing cycles are supported on the critical locus. Indeed the trace pairing gives precisely the equations $\partial_a W=0$ for $a\in Q_1$. Their direct sum is semistable, a contradiction. At $\rr$, primitivity and genericity exclude any proper decomposition of slope zero. The semistable term is the cohomology of $S$ times the scalar polynomial variable, shifted by $c-1$, by~\cite[Theorem 5.1 and Proposition 5.3]{X}. The Betti numbers in even degrees are $1,n-2,1$. This proves the formula.
\end{proof}

The coefficient of $H_d$ in the lemma is one. For a single vertex start with $H_{k\evec_i}=\prod_{j=1}^k(1-t^j)^{-1}$. For all other dimensions in increasing size, temporarily set $H_d=0$ and write $L_d$ for the computed coefficient $[z^d]\log E$. Then $H_d=-L_d$ below $\rr$. At $\rr$ we need the spherical part. The series of $\HH_{\rr}^0/\ordS_{\rr}$ is $t^{c-1}(1+(n-3)t)/(1-t)$ by~\eqref{eq:rank} at zero parameters. Indeed $c_1(K_S)$ spans one line in $H^2(S)$ and its square generates $H^4(S)$ since $K_S^2>0$. Subtracting this series and removing the common translation variable gives
\begin{equation}\label{eq:hilb}
                 \sum_j h_jt^j=-(1-t)L_{\rr}+t^c(1+t).
\end{equation}
Here $\ordS_{\rr}=\Sc_{\rr}[\tau_{\Omega_{\rr}}]$ as graded spaces. Each decorated vertex product has a translation-invariant kernel, so expanding its decorations after translation preserves the spherical ideal coefficientwise.

\paragraph{An integer calculation.}
For each dimension $a$ multiply its series by $t^{B(a)}\Pi_a(t)$, where
\[
 B(a)=\sum_i\binom{a_i}{2},\qquad
 \Pi_a(t)=\prod_i\prod_{j=1}^{a_i}(1-t^j).
\]
In these coordinates multiplication of terms of dimensions $u,v$ carries the factor
\[
 t^{\av(u,v)}\prod_i\genfrac{[}{]}{0pt}{}{u_i+v_i}{u_i}_{t},
 \qquad \genfrac{[}{]}{0pt}{}{n}{j}_{t}=\frac{\prod_{k=1}^n(1-t^k)}
 {\prod_{k=1}^j(1-t^k)\prod_{k=1}^{n-j}(1-t^k)} .
\]
This follows from $B(u+v)-B(u)-B(v)=u\cdot v$. These are polynomials. For instance, when $u=v=\evec_i$ the factor is $1+t$, since the power $t^{-1}$ in the twisted multiplication cancels the shift $t^{B(2\evec_i)}$. The calculation retains all degrees of the polynomials. We keep only the number of occupied $Z$ vertices, which all have rank one. For $k$ such vertices there are $\binom{k}{l}$ choices of the $l$ on the left. The compression is valid by induction in~\eqref{eq:rec}, independently of any symmetry of the potential.

An ordered decomposition into $m'$ pieces contributes to $L_d$ only when each prefix has nonnegative $\vartheta_d$-weight. If $h$ prefixes have weight zero, counting the endpoint, the coefficient is $(-1)^{m'-1}/h$. Indeed the zero prefixes cut the word uniquely into $h$ factors of $E-1$. The internal strict prefixes contribute $(-1)^{m'-h}$ in~\eqref{eq:rec}, and the logarithm contributes $(-1)^{h-1}/h$. The term with only the endpoint and no split was suppressed by setting $H_d=0$. Summing over the remaining decompositions, undoing the normalization and applying~\eqref{eq:hilb} gives the required dimensions.
\subsection{Restriction to a hyperplane}\label{sec:cert}

\begin{proof}[Proof of Theorem~\ref{th:line}]
By~\cite[Theorem 5.1 and Corollary 6.1]{X}, $[q^0]$ is nonzero modulo the spherical ideal, in degree $c-1$, and is killed by the rows of the skew adjacency matrix acting on the first Chern classes. In fact, writing $\sigma_j(x)=\sum_{u=1}^{r_j}x_{ju}$ here, the row for $i\in Z$ gives
\[
 \sum_{j\in I}(a_{ij}-a_{ji})\sigma_j(x)
  =\beta\sum_{x\in X}x-\sum_{y\in Y}y=\ell .
\] Also $q^0$ is translation invariant by the scalar action used in Section~\ref{sec:power}. This proves $[q^0]\in \Uell/\Sc_{\rr,c-1}$.

Write $r_0$ for the rank of restriction of $\Sc_{\rr,c}$ to $\ell=0$. The centered ring is polynomial in the elementary symmetric functions after eliminating one first Chern class. The form $\ell$ is a nonzero linear combination of the remaining first Chern classes. Thus a centered polynomial vanishes on $\ell=0$ exactly when it is divisible by $\ell$ there, and multiplication by $\ell$ identifies $\Uell$ with the restriction kernel. Hence
\[
 \dim (\Uell/\Sc_{\rr,c-1})=h_c-r_0-h_{c-1}\ \ge 1.
\]
The first two numerical columns below follow from~\eqref{eq:hilb}. The last column is a lower bound for $r_0$ obtained by the evaluation procedure below. In each case it attains the upper bound $h_c-h_{c-1}-1$.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Surface & $h_{c-1}$ & $h_c$ & Evaluated polynomials & Rank modulo $8191$\\
\midrule
$\dP_4$ & 1 & 45 & 44 & 43\\
$\dP_5$ & 0 & 21 & 21 & 20\\
$\dP_6$ & 0 & 21 & 21 & 20\\
$\dP_7$ & 2 & 293 & 291 & 290\\
$\dP_8$ & 715 & 4066 & 3555 & 3350\\
\bottomrule
\end{tabular}
\end{center}

We construct the rank certificates as follows. Center by setting the sum of $X$ roots to zero. On $\ell=0$ the sum of $Y$ roots is zero as well. It suffices to exhibit independent restrictions of ordinary vertex products. Every decorated product used below gives a centered polynomial by replacing each root $x$ by $x-N_X^{-1}\sum_{a\in X}a$. This preserves the spherical ideal by the translation argument.

\begin{enumerate}
\item Take three to six successive nonempty groups of roots, each supported in one block, in reverse cyclic order starting at any block. Distribute the rank of each vertex among the groups of its block in all possible ways. Write $v_i$ for the dimension of group $i$. There are no arrows within a group. Hence every symmetric polynomial there is spherical. At a single vertex this follows by expanding the product of a symmetric polynomial and its Vandermonde into alternating monomials, then using~\eqref{eq:shuffle}.
\item Put $D=-\sum_{i<j}\chi_Q(v_i,v_j)$. Omit choices with $D>c$. Decorate by all monomials of degree $c-D$ in the elementary symmetric polynomials for each vertex within each group, omitting the first elementary polynomial in the first occupied group of the first $X$ vertex and likewise of the first $Y$ vertex. All individual $Z$ roots are available as factors. Shuffle the decorated groups. It suffices to find $h_c-h_{c-1}-1$ independent restrictions in this list.
\item Fix the row order as follows. Number vertices within each block and roots within each vertex. Use increasing lexicographic order on the following data, in succession.
\begin{enumerate}
\item The starting block in the order $X,Y,Z$, then the sequence of group vectors. Each vector records the multiplicities at the individual $X$ and $Y$ vertices in order, followed by the total number of $Z$ roots in that group.
\item The sequence of increasing lists of $Z$ indices assigned to the groups.
\item The nondecreasing list of factors in the decoration, with repetitions. Order the elementary functions for $X,Y$ by vertex, group and degree, followed by $z_1,\ldots,z_{N_Z}$ in index order.
\end{enumerate}
\item For $\dP_s$ with $4\le s\le8$ take $N=h_c-h_{c-1}-1$ points over $\mathbb F_{8191}$. Form the integer sequence
\[
 a_0=6100+s,\qquad a_{n+1}=16807\,a_n\bmod (2^{31}-1)
 \qquad(n\ge0),
\]
using least nonnegative residues. Starting at $a_1$, read successive batches of $|\rr|$ terms modulo $8191$ in block, vertex and root order. In each batch replace the first root of each of $X,Y$ by the negative sum of the others in that block. Discard the whole batch if two roots at the same vertex now agree. Take the first $N$ accepted batches in order. For $\dP_4$ the first point is $(0,7121,1070,6978,7136,4493,5011,6602)$.
\item With the $Z$ assignments fixed, sum over all allocations of the labeled roots at each $X,Y$ vertex to its groups of the prescribed sizes. For each allocation multiply the decoration by the factors in~\eqref{eq:shuffle} across groups at zero weights. Use one column per point. The candidate count includes the unique three-group product in order $X,Z,Y$. Omit that row before elimination. Its position, counting from one, is $1,3,7,18,2836$ in the five respective lists.
\end{enumerate}

Scan the remaining rows in order, retaining an original row when it increases the rank over $\mathbb F_{8191}$. The numbers retained are the last column of the table. Section~\ref{sec:det} gives the nonzero determinants of these square submatrices. For instance, the centered dimensions in degrees $28$ through $32$ for $\dP_8$ are $1,13,111,715,4066$. The restricted rank $3350$ leaves $4066-3350-715=1$ dimension in the quotient.

These ranks give exact lower bounds in characteristic zero. Lift the free coordinates to $\{0,\ldots,8190\}$ and enforce the two zero sums over $\Z$. All evaluated denominators are units at $8191$. A minor nonzero after reduction is therefore nonzero over $\Q$.

This proves the one-dimensional assertion. Any lift of a nonzero class on this line differs from a nonzero multiple of $q^0$ by a spherical polynomial. Multiplication by any element of $R_{\rr}^0$ preserves $\ordS_{\rr}$, so~\eqref{eq:image} at zero parameters proves recovery in every dimension. Theorem~\ref{th:rigid} transports this equality to the given weights.
\end{proof}

\subsection{A determinantal representative in all five cases}\label{sec:det}

There is a uniform way to choose a lift, including for the degree-one surface. Set $N=h_c-h_{c-1}-1$ and
\[
                F_0=\prod_{x\in X,\ y\in Y}(y-x)^m .
\]
This is the omitted product in the order $X,Z,Y$. Let $F_1,\ldots,F_N$ be the decorated shuffles corresponding, in order, to the rows retained in Section~\ref{sec:cert}. Use their original decorations and center at the mean of $X$. Let $p_1,\ldots,p_N$ be the integer lifts of the restricted points used above. Define over $\Q$
\begin{equation}\label{eq:det}
 Q_{\rm det}(x)=
 \frac{1}{\ell(x)\det M_{\ell}}
 \det\begin{pmatrix}
     M_{\ell} & (F_i(x))_{1\le i\le N}\\
     (F_0(p_j))_{1\le j\le N} & F_0(x)
 \end{pmatrix},
 \qquad M_{\ell}=(F_i(p_j))_{1\le i,j\le N}.
\end{equation}

\begin{prop}\label{prop:det}
The expression~\eqref{eq:det} is polynomial and represents a nonzero multiple of $[q^0]$ modulo the spherical ideal in each of the five rows.
\end{prop}
\begin{proof}
The restricted $F_i$, $1\le i\le N$, form a basis of the restricted spherical space over $\Q$, since $\det M_{\ell}$ is a unit at $8191$ and the dimension is $N$. Thus the interpolant from the $N$ samples agrees with $F_0$ on the entire hyperplane. Subtracting the corresponding row combination in~\eqref{eq:det} proves divisibility by $\ell$.

We must still exclude a spherical quotient. For this purpose take $h_c$ columns by restarting the sequence at $a_1$, this time imposing only $\sum_{x\in X}x=0$. Keep the same rejection rule. The square evaluation matrix has two groups of rows.
\begin{enumerate}
\item Use the same row order and all decorated products of degree $c-1$, now omitting the first elementary polynomial only for the first $X$ vertex in its first occupied group. Multiply these polynomials by $\ell$. The row counts are $1,0,0,2,715$ in surface order.
\item Append $F_1,\ldots,F_N$ followed by $F_0$. The lifted evaluations use the original decorations.
\end{enumerate}
Write $M_X$ for this second matrix. Reduction and elimination over $\mathbb F_{8191}$ give
\[
\begin{array}{c|rrrrr}
 &\dP_4&\dP_5&\dP_6&\dP_7&\dP_8\\ \hline
 \det M_{\ell} &27&4681&4619&4699&3660\\
 \det M_X &2745&2330&664&5201&1264
\end{array}
\]
The first group therefore spans $\ell \Sc_{\rr,c-1}$, by its dimension. The last row is independent of this group and the interpolating rows. This excludes $Q_{\rm det}\in \Sc_{\rr,c-1}$. Apply Theorem~\ref{th:line}.
\end{proof}

For $\dP_8$, the numerator uses a determinant of size $3351$. The interpolation in~\eqref{eq:det} uses rational values at the lifted points. Reduction modulo $8191$ serves only to certify independence.
\section{Diagonal conditions for the three-block quivers}\label{sec:tests}
Throughout this section we use the five rows of Section~\ref{sec:ntintro}. The recursion in~\cite[Corollary~24.7 and the subsequent labeled recursion]{X} uses the point polynomial in the last factor. We can instead use the subspace $\Uell$ itself. The first step computes it entirely from vertex words. The second step treats all dimensions by allowing parts of dimension $\rr$.

\subsection{Breaking cycles and alternating}
For a set of labels $L$ write $D_L^0=\Q[x_l:l\in L]$, and let $\Weyl_L$ be the subgroup of permutations of $L$ preserving colors. Use the original order within each color, so that
\[
 V_L=\prod_{i\in I}\prod_{\substack{(i,u),(i,v)\in L\\u<v}}
               (x_{iv}-x_{iu}),\qquad
 \operatorname{Alt}_L(a)=\sum_{\sigma\in\Weyl_L}\operatorname{sgn}(\sigma)\sigma(a).
\]
Write $V_D$ similarly on any subset $D$. We first set all weights to zero.
Start with the graph on the labels, with $a_{ij}$ arrows from each label at $i$ to each label at $j$. Call a set of directed edges a feedback set if its deletion leaves no directed cycle. Treat parallel edges as one bundle, with factor $(x_v-x_u)^{a_{ij}}$ on $u\to v$ of colors $i,j$. Denote the product for a feedback set $F$ by $p_F$.

\begin{lem}\label{lem:vertex}
For a polynomial $f\in(D_L^0)^{\Weyl_L}$, with $L$ of dimension $\bbV$,
\[
 f\in \ordS_{\bbV}\quad\Longleftrightarrow\quad
 V_L f\in(p_F:F\text{ a feedback set})D_L^0 .
\]
\end{lem}
\begin{proof}
For each total order of the labels take the product over forward arrows. These products generate the displayed ideal. The forward arrows meet every cycle, and ordering the remaining acyclic graph in reverse topological order gives a forward product dividing $p_F$. For an order $\prec$ let $p_\prec$ be its forward product and $w_\prec(a)$ the shuffle of the corresponding vertex letters decorated by $a\in D_L^0$, extended linearly from monomials. Clearing the denominators of~\eqref{eq:shuffle} gives
\[
 V_L w_\prec(a)=\epsilon_\prec\operatorname{Alt}_L(a p_\prec),\qquad
 \epsilon_\prec=(-1)^{\#\{(i,u,v):(i,u),(i,v)\in L,\,u<v,\ (i,v)\prec(i,u)\}}.
\]
The sign counts reversals of the chosen orders within colors. Conversely, if $V_Lf$ is in the ideal, alternate any expression in these generators and divide by $|\Weyl_L|$. Each monomial decoration gives a vertex word. This proves both directions.
\end{proof}

In dimension $\rr$, Lemma~\ref{lem:vertex} computes $\Uell$ by applying it to $\ell f$ in degree $c$. Use the full polynomial ring on the labels for this calculation, taking translation-invariant inputs. One can equivalently set the common mean equal to zero throughout, since all edge factors and Vandermondes are translation invariant.

Now partition $L$ into singletons and subsets $D$ of dimension $\rr$. Contract each part to a vertex, discard internal arrows and retain every crossing arrow with its original endpoints as labels on the factor. In this graph a feedback set may select individual crossing arrows. Write $p_F$ for the product of the corresponding original differences with multiplicities. For each such partition take the polynomials
\begin{equation}\label{eq:generation}
 p_F\prod_{D:\,\dim D=\rr}\big(V_D\,u_D(x_D)\big),
 \qquad u_D\in \Uell,
\end{equation}
using any basis of $\Uell$ independently on the different parts. Let $\fb_L\subset D_L^0$ be the ideal generated by these polynomials over all partitions and feedback sets. The partition into singletons is included.

\begin{prop}\label{prop:packets}
For a block $L$ of dimension $\bbV$ and $f\in(D_L^0)^{\Weyl_L}$,
\[
                    f\in J^0_{\bbV}\quad\Longleftrightarrow\quad
                    V_Lf\in \fb_L .
\]
\end{prop}
\begin{proof}
As in Lemma~\ref{lem:vertex}, it suffices to use the forward crossing arrows of all orders of the parts. Theorems~\ref{thm:shuffle} and~\ref{th:line} generate the full image by words on these parts, with a factor $u_D$ and arbitrary symmetric decorations on every rank part. In multiplying the shuffle by $V_L$, the denominators cancel precisely the cross differences of roots of the same color. The remaining factors are the $V_D$ in~\eqref{eq:generation}. Thus the result is the alternating sum of a decorated generator divided by the order of the subgroup of permutations internal to the parts, up to sign. Conversely, apply $\operatorname{Alt}_L/|\Weyl_L|$ to an expression for $V_L f$ in $\fb_L$. The internal alternating sums replace arbitrary decorations by their internal symmetrizations because the $V_D$ are already alternating and the forward products are internally symmetric. Expanding these decorations in tensors now gives the required shuffle words.
\end{proof}

The ideal $\fb_L$ records the numerator after clearing denominators. Thus Proposition~\ref{prop:packets} identifies $J_{\bbV}^0$ with
$(\fb_L:V_L)\cap (D_L^0)^{\Weyl_L}$. In particular the argument does not require $\fb_L$ itself to be the extended image ideal of Section~\ref{sec:jets}.

\begin{proof}[Proof of Theorem~\ref{th:jets}]
By Theorem~\ref{th:rigid} it suffices to test $g(x)=f(x-s)$ at zero weights, coefficientwise in $A$. For a nonempty block $L$ of dimension $\bbV$, define $g_{L,0,k}$ by
\[
 g\big|_{x_l=\tau_L+u y_l,\ l\in L}
    =\sum_{k\ge0}u^k g_{L,0,k}(\tau_L,x_{\rm out},y),\qquad \sum_{l\in L}y_l=0 .
\]
For each coefficient $h(y)$ of $g_{L,0,k}$ in the parameters, $\tau_L$ and the outside variables, impose
\begin{equation}\label{eq:test}
 V_L(y) h(y)\in\fb_L(y)
 \quad\bmod \textstyle\sum_{l\in L}y_l,\qquad
 0\le k\le\lfloor-\chi_Q(\bbV,\bbV)/2\rfloor .
\end{equation}
All generators in~\eqref{eq:generation} and $V_L$ are invariant under common translation. Consequently the quotient by the sum of the roots amounts to removing one free variable. Proposition~\ref{prop:packets} identifies~\eqref{eq:test} with membership in $\Jc_{\bbV}$ in degree $k$. By~\cite[Theorem~14.5]{X} these are exactly the tests for the ordinary image. Equivalently, in the original variables any tree in~\eqref{eq:centre} gives
\[
 \nu_l=|L|^{-1}\sum_{m\in L}s_{\operatorname{col}(m)}
       -s_{\operatorname{col}(l)} .
\]
Every arrow between occupied colors then survives in $Q_\nu$, and the bound in~\eqref{eq:orders} is $-\chi_Q(\bbV,\bbV)/2$ rounded down. Blocks with disconnected noncut graph are redundant in~\eqref{eq:test} by Theorem~\ref{thm:jets}.

For an explicit matrix, multiply the generators by all monomials bringing them to degree $k+\deg V_L$ and eliminate one $y_l$. A basis of the left nullspace of the resulting coefficient columns gives the linear conditions on $V_L h$. The coefficients of $h$ are linear combinations of the order-$k$ derivatives of $g$ on the diagonal. Applying the same calculation to Lemma~\ref{lem:vertex} with input $\ell f$, $f\in\Rc_{\rr,c-1}$, gives a basis of $\Uell$ by linear algebra. Every step uses only the prescribed data.
\end{proof}
For the five three-block models the radical alone has a shorter description. By~\cite[Proposition 14.3]{X} a common zero is a configuration sharing a root along a directed cycle. Every such configuration contains a triple of equal roots, one from each block, and every such triple supports a cycle. Hence ordinary triangle vanishing gives the radical by the Nullstellensatz, with descent to rational coefficients. Under the torus action the equality concerns $x_{iu}+s_i$. All weights preserving the potential are vertex differences, so this vanishing problem is constant up to translation. Perturbing within these weights cannot separate the coincident triangles.
\subsection{Short formulas for point representatives}\label{sec:forms}

In the next four examples we give smaller representatives of the line in~\eqref{eq:ntline}. We use zero weights and center at the mean of $X$. Thus $x,y,z$ denote the translated roots of $X,Y,Z$, respectively. The local variable $s$ below is a linear form in these roots. Each displayed representative equals a nonzero multiple of $q^0$ modulo $\Sc_{\rr,c-1}$.

\paragraph{The degree-five surface.}
For $\dP_4$ take $x=0$ at the sole $X$ vertex, $s=y_1+y_2$, $D=y_1y_2$. A representative is
\[
 Q_4=\frac{D^5-\prod_{i=1}^5(D-sz_i)}{s}.
\]
The numerator is divisible by $s=-\ell$. Its two terms are spherical. The first takes both $X\to Y$ bundles. For the second use $D-sz=(z-y_1)(z-y_2)-z^2$ and expand. Each choice breaks all directed cycles, since each simple cycle uses the unique $X$ root and is a triangle. Lemma~\ref{lem:vertex} applies. For nonsphericity put $s=0$ and $y_1=-y_2=r$. The centered spherical space of degree nine has dimension one by Section~\ref{sec:cert}. It contains
\[
 G=\frac{y_1^5\prod_i(z_i-y_2)-y_2^5\prod_i(z_i-y_1)}{y_1-y_2}
\]
by alternating the ordered product on $y_2,X,Z,y_1$ up to sign. At $s=0$ this has a nonzero term in $\prod_i z_i$, whereas $Q_4$ becomes $D^4\sum_i z_i$. Thus $Q_4$ represents the desired class.

\paragraph{Two rows with quadratic root polynomials.}
Put $A_0(t)=\prod_{x\in X}(t-x)$, $B_0(t)=\prod_{y\in Y}(t-y)$, $R=\prod_x B_0(x)$ and $s=\ell$. For $\dP_5$ and $\dP_7$, respectively, use $m=2,4$. Both have two roots in $X$ and two in $Y$. A representative is
\[
 Q^{*}=\frac{R^m-\prod_{z\in Z}(B_0(z)-A_0(z))}{s}.
\]
At $s=0$ the difference is a constant $d$ and $R=d^2$. Since $|Z|=2m$ the division is exact. The term $R^m$ takes all $X\to Y$ arrows. Choosing $A_0$ or $B_0$ at each $z$ cuts all outgoing or all incoming arrows there. Thus the numerator is spherical. It is nonzero by its term of highest total $Z$ degree. This suffices for $\dP_5$ since $h_{c-1}=0$.

For $\dP_7$ take $\sum x=0$ and write $A_0(t)=t^2-h$, $B_0(t)=t^2+st-k$. At $s=0$ the quotient becomes $-(h-k)^7\sum z_i$, since $R=(h-k)^2-s^2h$. Two spherical polynomials in degree 15 are
\[
 G_X=\frac{B_0(x_1)^4\prod_z(z-x_2)-B_0(x_2)^4\prod_z(z-x_1)}{x_1-x_2}
\]
and $G_Y$ obtained by exchanging $X,Y$ and $A_0,B_0$. Up to sign, the first comes from the ordered groups $x_1,Z,Y,x_2$, the second by reversing and exchanging. At $s=0$ their coefficients on the elementary symmetric polynomials $e_7(Z),e_5(Z)$ are $(h-k)^4(1,h)$ and $(h-k)^4(1,k)$, respectively. The determinant of these two coefficient vectors is $(h-k)^8(k-h)\ne0$. Since $h_{15}=2$ they span the centered spherical space. The quotient has both coefficients zero but is nonzero at $s=0$, so lies outside this span.

\paragraph{The cubic surface.}
For $\dP_6$ use $A_0,B_0,R$ with three roots in each block and put $D(t)=A_0(t)-B_0(t)$ and $P_Z(t)=\prod_z(t-z)$. A representative is
\[
 \frac{1}{\ell}\left(
 2R-\sum_x P_Z(x)\prod_{x'\ne x}B_0(x')
 +\sum_y P_Z(y)\prod_{y'\ne y}A_0(y')
 -\prod_z D(z)\right).
\]
Each product takes all incoming or all outgoing arrows at each vertex of a single block, so it is spherical. Only the last term of the numerator contributes to $\prod_z z^2$, with coefficient $-(-\ell)^3$, so the numerator is nonzero. To check divisibility set $\ell=0$. Generically on this hyperplane $D(t)=a(t-r)$ with $a\ne0$, and $R=\prod_x(-D(x))=a^3A_0(r)$. Dividing $P_Z$ by $D$, the quadratic quotient has leading coefficient $1/a$. Its sums on $X$ and $Y$ differ by $-2$ since $\sum x^2-\sum y^2=-2a$. The remainder term $P_Z(r)/D(t)$ contributes through the logarithmic derivatives, using $A_0(r)=B_0(r)$ and $A_0^\prime(r)-B_0^\prime(r)=a$. Hence
\[
 \sum_x\frac{P_Z(x)}{D(x)}-\sum_y\frac{P_Z(y)}{D(y)}
   =-2-\frac{P_Z(r)}{A_0(r)} .
\]
Since $D(x)=-B_0(x)$ and $D(y)=A_0(y)$, using $\prod_y A_0(y)=-R$ reduces the numerator to
\[
 R\left(2+\sum_x\frac{P_Z(x)}{D(x)}-\sum_y\frac{P_Z(y)}{D(y)}\right)-\prod_zD(z)
 =-a^3P_Z(r)+a^3P_Z(r)=0 .
\]
This proves divisibility on the whole hyperplane by density. Again $h_{c-1}=0$.

For $\dP_8$, equation~\eqref{eq:ntline} is a linear-algebra construction. One can use~\eqref{eq:det} directly or use $\Uell$ in~\eqref{eq:test}. The dimension $715$ measures the ambiguity of a centered lift after its scalar has been fixed.
\subsection{Why separate triangle tests fail}\label{sec:triangles}

By a complete triangle test we mean membership in the image ideal on any three selected labels, one in each of the vertex blocks $X,Y,Z$, with all parallel arrows and with all other roots free. This can already require derivatives. The test is necessary by restriction to a block, as in~\cite[\S14.4, proof of Lemma 14.7]{X}.

\begin{prop}\label{prop:triangles}
For the initial quivers of $\dP_4,\dP_5,\dP_7,\dP_8$ the least total dimension in which the complete triangle tests are insufficient is four. For $\dP_6$ it is six. In each case there is a witness passing the full image tests on every proper subblock.
\end{prop}

Figure~\ref{fig:triangles} shows the configurations at the two minimal dimensions. For $\dP_4$, panel~(a) selects one $Y$ label and two $Z$ vertices, whereas Figure~\ref{fig:ranklabels}(b) selected both $Y$ labels and a single $Z$ vertex.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[qdiagram]
 \node[qroot] (X) at (-2.62,0) {$x$};
 \node[qroot] (Y) at (2.62,0) {$y$};
 \node[qroot] (P) at (0,1.98) {$z_1$};
 \node[qroot] (R) at (0,-1.98) {$z_2$};
 \draw[qblue] (X) -- node[qtag] {$m$} (Y);
 \draw[qarrow] (Y) -- (P);
 \draw[qarrow] (Y) -- (R);
 \draw[qarrow] (P) -- node[qtag] {$\beta$} (X);
 \draw[qarrow] (R) -- node[qtag] {$\beta$} (X);
 \node[qtitle] at (0,-2.81) {(a) Two triangles with $m>\beta$};
 \begin{scope}[xshift=7.6cm]
  \node[qroot] (X1) at (-3,-1.98) {$x_1$};
  \node[qroot] (X2) at (1.25,.04) {$x_2$};
  \node[qroot] (Y1) at (3,-1.98) {$y_1$};
  \node[qroot] (Y2) at (-1.25,.04) {$y_2$};
  \node[qroot] (Z1) at (0,1.98) {$z_1$};
  \node[qroot] (Z2) at (0,-1.03) {$z_2$};
  \draw[qblue] (X1) -- (Y1);
  \draw[qblue] (X1) -- (Y2);
  \draw[qblue] (X2) -- (Y1);
  \draw[qblue] (X2) -- (Y2);
  \draw[qarrow] (Y1) to[bend right=29] (Z1);
  \draw[qarrow] (Y1) -- (Z2);
  \draw[qarrow] (Y2) -- (Z1);
  \draw[qarrow] (Y2) -- (Z2);
  \draw[qarrow] (Z1) to[bend right=29] (X1);
  \draw[qarrow] (Z1) -- (X2);
  \draw[qarrow] (Z2) -- (X1);
  \draw[qarrow] (Z2) -- (X2);
  \node[qtitle] at (0,-2.81) {(b) Eight triangles on $\dP_6$};
 \end{scope}
\end{tikzpicture}
\caption{The two counterexamples of Proposition~\ref{prop:triangles}. Each node is one selected root. In (a) both triangles use the same bundle of $m$ arrows. Unmarked edges are single arrows. In (b) each block contributes two distinct vertices of rank one. Each arrow in (b) has multiplicity one and belongs to two directed triangles.}\label{fig:triangles}
\end{figure}

\begin{proof}
We work at zero weights, which suffices by Theorem~\ref{th:rigid}. In all the dimensions used below the vector does not dominate $\rr$, so $J^0_{\dd}=\ordS_{\dd}$ by generation. Missing a block makes the support acyclic, which gives the unit by Lemma~\ref{lem:vertex}.

In the four rows with $m>\beta$, take $1\le k\le N_Z$ and select one $X$ root, one $Y$ root and $k$ distinct $Z$ vertices with one root each. Center at $x=0$ and put $t_i=z_i-y$. Let $J$ denote the centered image ideal on these labels and $T_\triangle$ the ideal passing the complete triangle tests. Every simple cycle is a triangle, so a feedback set either contains the $X\to Y$ bundle or must select one of the two other bundles at each $z_i$. Hence
\begin{equation}\label{eq:star}
 J=(y^m)+\prod_{i=1}^k(t_i,y^\beta),\qquad
 T_\triangle=\bigcap_i(t_i,y^\beta)=(y^\beta,\textstyle\prod_i t_i).
\end{equation}
Indeed the ideal of one triangle is $(y^m,t_i,z_i^\beta)=(t_i,y^\beta)$, and the last equality follows by reduction modulo $y^\beta$. Thus the individual test for $\dP_4$ already includes a first derivative at fixed $t_i$. For $k=2$ the element $y^\beta$ passes all proper tests but fails membership because $\beta<\min(m,2\beta)$. In smaller total dimension the only cyclic support to check is a single triangle itself.

For $\dP_6$ every bundle has multiplicity one, so the complete individual tests reduce to vanishing when the three roots agree. If the total dimension is below six and all blocks occur, one block contains a single root. Rotate the blocks to make this root $z$ and set it to zero. The intersection of the triangle ideals is
\[
 \bigcap_{i,j}(x_i,y_j)=(\textstyle\prod_i x_i,\prod_j y_j)
\]
in labeled coordinates. Both products are forward products of whole blocks. Even with repeated colors, multiplication by the within-color Vandermonde and Lemma~\ref{lem:vertex} give sufficiency for symmetric inputs.

Now take two different vertices of each block, one root per vertex. For $B=X,Y,Z$ put $P_B(t)=\prod_{r\in B}(t-r)=t^2-\sigma_B t+\pi_B$ using the two selected roots. Set
\[
 f=\det\begin{pmatrix}
 \pi_X&-\sigma_X&1\\
 \pi_Y&-\sigma_Y&1\\
 \pi_Z&-\sigma_Z&1
 \end{pmatrix}.
\]
This is a nonzero homogeneous cubic, as the monic coefficients in the three blocks are independent. A common root $r$ makes $(1,r,r^2)^{\rm tr}$ a null vector. Thus $f$ passes the triangle tests, and the lower-dimensional result gives all proper tests. Each edge belongs to two of the eight triangles. Every feedback set has at least four edges, so the image contains no nonzero cubic by Lemma~\ref{lem:vertex}. The two claims follow.
\end{proof}

Formula~\eqref{eq:star} also describes the extra orders on these blocks. For $a\in\N$ and $\gamma\in\N^k$, a monomial $y^a t^\gamma=y^a\prod_i t_i^{\gamma_i}$ lies in $J$ precisely when
\[
 a\ \ge\ \min\left(m,\ \beta\,\#\{i:\gamma_i=0\}\right).
\]
If some $\gamma_i>0$, deleting that $z_i$ gives the same bound. For $k\ge2$ the quotient of the ideal passing all proper tests by $J$ therefore has centered basis
\[
             [y^a],\qquad \beta(k-1)\le a<\min(m,\beta k).
\]
In particular for $\dP_4$ the missing powers are $y^2,y^3$ at $k=2$, and $y^4$ at $k=3$. Once all proper tests hold, the additional conditions are exactly the vanishing of the corresponding Taylor coefficients at $y=t_1=\cdots=t_k=0$, holding the $t_i$ fixed in differentiation. For $\dP_4$ and $k\ge4$, proper tests suffice on this family. Thus even the first non-toric example requires conditions on overlaps of triangles.

\subsection{A tenth-order test at the rank vector}\label{sec:tenth}
\begin{prop}\label{prop:tenth}
For the initial $\dP_4$ presentation at zero weights the optimal full-block order at $\rr$ is ten. More precisely, let $\mathcal V$ be the centered ideal passing all proper-block tests. With $x=0$, $s=y_1+y_2$ and $D=y_1y_2$ as in Section~\ref{sec:forms}, one has
\[
                \mathcal V/\Jc_{\rr}=\Q\cdot[D^3 z_2z_3z_4z_5] .
\]
Here a proper block means a nonempty proper subset of the eight labeled roots.
\end{prop}
\begin{proof}

By~\cite[Lemma 14.7]{X} and the common translation splitting,
$\mathcal V=(\Jc_{\rr}:\mathfrak m^\infty)=\bigcup_{a\ge1}(\Jc_{\rr}:\mathfrak m^a)$ for $\mathfrak m=(s,D,z_1,\ldots,z_5)$. The order bound in~\cite[Theorem 14.5]{X} gives $\mathcal V_j=\Jc_{\rr,j}$ for $j>10$, since a centered homogeneous element of degree $j$ passes the lower full-block orders automatically. Also $\Jc_{\rr,j}=\Sc_{\rr,j}$ for $j>10$ by the rank quotient series in Section~\ref{sec:dimension} after multiplication by $1-t$. Since saturation by $\mathfrak m$ is idempotent, $\mathcal V=(\mathcal V:\mathfrak m)$. Taking homogeneous parts gives
\[
 \mathcal V_j=\{f\in \Rc_{\rr,j}:af\in \mathcal V_{j+\deg a}
                         \text{ for }a=s,D,z_1,\ldots,z_5\}.
\]
For $H\subseteq\{1,\ldots,5\}$ and $p=5,6$ put $\partial_y g=(g(y_1,y_2)-g(y_2,y_1))/(y_1-y_2)$. The spherical ideal is generated by
\[
 D^5,\qquad
 \prod_{i\in H}(D-s z_i)\prod_{i\notin H} z_i^2,\qquad
 \partial_y\left(y_1^p\prod_{i\in H}(z_i-y_2)\right)\prod_{i\notin H}z_i^2.
\]
Indeed the two $X\to Y$ bundles may both be selected, neither selected, or just one selected. Every remaining triangle must be cut at its $Z$ vertex. In the second case replace $(z_i-y_1)(z_i-y_2)$ by its difference with $z_i^2$. In the last case use the free basis $1,y_1$ over the symmetric ring for the decorations before alternating. This exhausts the generators by Lemma~\ref{lem:vertex}.

Put $w=D^3z_2z_3z_4z_5$ and $\mathcal N=\Jc_{\rr}+(w)$. We give the matrices for the calculation over $\Q$. Use the monomials in $s,D,z_1,\ldots,z_5$ of weighted degree $j$, with $D$ of weight two and the other variables of weight one. For each displayed generator of degree $e$ take the coefficient columns of its products with all monomials of degree $j-e$. To expand the divided differences use $y_i^2=sy_i-D$ before alternating. Adjoin the columns for $Q_4$ to obtain $\Jc_{\rr,j}$, then those for $w$ to obtain $\mathcal N_j$. Row reduction gives
\[
\begin{array}{c|rrrrr}
 j&8&9&10&11&12\\ \hline
 \dim \Sc_{\rr,j}&0&1&45&261&753\\
 \dim \Jc_{\rr,j}&0&2&49&261&753\\
 \dim \mathcal N_j&0&2&50&261&753
\end{array}
\]
Let the columns of $B_j$ be a basis of $\mathcal N_j$. For $a\in\{s,z_1,\ldots,z_5,D\}$ let $M_{a,j}$ be the matrix of multiplication by $a$ on the degree-$j$ monomials. For a degree-$j$ coefficient vector $u$ and vectors $v_a$ of length $\dim\mathcal N_{j+\deg a}$, form the map
\[
 T_j(u,(v_a)_a)=\big(M_{a,j}u+B_{j+\deg a}v_a\big)_a,
 \qquad
 \begin{array}{c|rrr}
 j &10&9&8\\ \hline
 \#\text{ columns of }T_j&7219&3669&1959\\
 \operatorname{rank} T_j&7169&3667&1959
 \end{array}
\]
where the last row is obtained by elimination over $\Q$.

In degrees $11,12$ the first table gives $\mathcal N_j=\mathcal V_j$. Descend through $j=10,9,8$. By the recursion, projection to the first block of coordinates identifies $\ker T_j$ with $\mathcal V_j$, since the auxiliary coordinates are unique in each column basis. Also $\mathcal N_j\subseteq\mathcal V_j$ by the induction hypothesis and the ideal property of $\mathcal N$. The nullities $50,2,0$ give equality. Lower degrees vanish by multiplication into $\mathcal V_8$. Thus $w$ spans the one-dimensional difference in degree ten and passes all proper tests and all full-block orders below ten.
\end{proof}

\paragraph{Scope and further questions.}
Theorem~\ref{th:rigid} applies also to the reduced mutation presentations of~\cite[Theorem~10.1]{X} in surface degrees one through five. Whether one linear form still recovers the point line after arbitrary mutations remains open. For the toric tilings, a minimal system of differential conditions in Theorem~\ref{thm:collision} might be obtained from the resonant walks of Section~\ref{sec:res}. For weights that are not vertex differences, the bound of three point letters per word in Corollary~\ref{cor:three} remains open. It would suffice to lift the ordinary pure vertex relations with this bound. Formula~\eqref{eq:examplelift} shows why lifting with no point letters can fail. Finally, Corollary~\ref{cor:lattice} describes weights when $W$ has a nonzero character. Our Hall comparison uses invariance of $W$ both for vanishing cycles over $BT$ and for the dual weights of the relations.

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\clearpage
\begingroup\raggedright
\pdfbookmark[1]{References}{refs}

\endgroup
\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}